\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,left=25mm,right=25mm,top=25mm,bottom=27mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,calc}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks[2]
\makeatletter
\def\ps@licensed{\let\@oddhead\@empty\let\@evenhead\@empty
\def\@oddfoot{\normalfont\rlap{\footnotesize\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\hypersetup{pdftitle={Multilayer Common Realization on Mixed-Characteristic Curves: Exact Lifting and Unbounded Joint-Diagram Obstructions},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={CC BY 4.0},pdfkeywords={Common realization, mixed characteristic, bounded poles, marked integral quotients, filtered lifting, joint diagrams}}
\title{Multilayer Common Realization on\\Mixed-Characteristic Curves:\\Exact Lifting and Unbounded Joint-Diagram Obstructions}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle\thispagestyle{licensed}
\begin{abstract}
We study the problem of simultaneously realizing prescribed quotient kernels, output markings and joins at several torsion levels of a single bounded-pole root presentation over \(\mathbf Z_2\). On a specified genuine two-layer source we compute the entire even two-torsion signal module, its multiplication carry, a necessary and sufficient lifting equation, and every integral lift. A genus-nine curve gives a pair of individually realizable and transition-compatible layer quotients that remain incompatible even after divided-square tests; every named pole bound has degree at most 27. We determine an independent obstruction to lifting an integral output, and construct arbitrarily long deletion-minimal odd-cycle constraints on actual integral joins while keeping the curve and marked basic source fixed. For arbitrary finite height we obtain an exact lifting criterion for a geometrically readable submodule, and an explicit saturation and classification for a column-generated family. We give uniform bounds for the geometric construction and sharp capacities in these families. At height two the constructed readable submodule is all even two-torsion, while at greater height it is strictly smaller in the principal moving-label construction. Thus the higher-height criterion does not claim unrestricted geometric generation.
\end{abstract}
\medskip
\clearpage\tableofcontents
\clearpage
\section*{Introduction}\addcontentsline{toc}{section}{Introduction}
A collection of local quotient data may be realizable one layer at a time without admitting an integral comparison on a common source. We make this distinction precise for a geometric model of normalized roots of unity with bounded poles on a smooth proper curve. The basic operation is not an arbitrary presentation of a finite algebra: the same labelled roots, curve, normalization point, and relative pole bounds must be used in all comparisons. In the mixed-characteristic setting, multiplication of one torsion level can carry a relation into the next, and cancelling different representatives of a lower relation can create a higher relation that is invisible in either layer separately.

The bounded-pole framework of \cite{LLRoots} supplies the coordinate algebras of individual roots, their torsion quotients, and a method for treating actual moving divisors. The simultaneous construction in \cite{LLMarked} realizes marked ideal cosets at one specified height, with a common source and nonempty finite joins. In particular, its comparison kernels lie in the top slice. Here the integral source is retained across \emph{all} positive layers. The new problem is to decide which prescribed layer ideals and outputs come from the same integral ideal, and which families of such lifts have the specified integral joins.

There are three distinct effects. First, a concrete multiplication carry can make two individually realizable layer quotients incompatible. Second, a realized quotient can acquire even two-torsion output classes which have no integral lift from the original source. Third, choices of individually realizable integral kernels can fail to satisfy a whole diagram of joint requirements. We give an exact classification for a specified genuine two-layer source and exhibit these obstructions in explicit members of the geometric construction. One explicit counterexample uses the genus-nine curve itself, with every named pole bound of degree at most~27; the nonlocal diagram obstruction has unbounded size on one fixed curve and source. At arbitrary finite height we give a lifting criterion for an explicitly readable signal module and a closed characterization for a column-generated class.

The extension and filtration methods underlying the algebraic arguments are classical \cite{StacksExt,StacksFil}; they do not alone identify the module generated by actual bounded-pole roots. Likewise the chromatic polynomial and the generator and coset capacity principles are classical. The point of the joint obstruction is the realization of its exact constraints in this specific geometric model, with the same integral source, not a new graph-colouring algorithm. Ganz has realized arbitrary projective correspondences as incidence conditions expressed by inclusion of kernels \cite[Corollary 14.3]{Ganz}. This supplies a closely related geometric encoding of binary relations. Our graph result asks for a different equality: the actual sum of two integral ideals must be the specified high-layer joint in a fixed marked bounded-pole root model over \(\mathbf Z_2\). We also require entire separate layer diagrams to have genuine witnesses. Neither abstract colouring nor geometric encoding of arbitrary binary relations is claimed as new here. We distinguish the finite Helly problem for already fixed integral cosets from the problem of choosing compatible quotient lifts. The former has the classical module-theoretic framework of \cite{BW,Wat,Chains} and was realized at one height in \cite{LLMarked}.

Our full two-layer classification applies to the specified family of independent moving labels and to a common short-output presentation. For higher height, the principal readable module constructed here is a proper submodule of all even two-torsion. We do not assert that arbitrary additional geometric presentations, or all smooth proper curves, have been classified. Appendices A--Q establish the algebraic, geometric and capacity assertions in detail; Appendix R supplies the inherited moving-source and readout construction needed for a self-contained application of these proofs. In the proof appendices, equations of the common algebraic sequence carry a P prefix; the separate local computations carry their appendix letter. The geometric input in Appendix R retains its own R-prefixed equation numbers.

\section{Source and filtration}
Let \(R=\mathbf Z_2\), \(k=\mathbf F_2\). A presentation consists of normalized square roots on a smooth proper pointed \(R\)-curve, relative effective pole bounds disjoint from the normalization point, and named multiplicative word equations. Each named bounded product counts as a label. Raw arms have the identical augmented basic algebra \(A=R\oplus N\), finite as an \(R\)-module, with \(2^{r+1}N=0\) and local special fibre of residue \(k\). Common basic labels are fixed integrally. We write
\[
 S_j=J_j(A)=A/(2A+A[2^j]),\quad D_j=2^jN,\quad
 E_j=D_j[2],\quad E=E_1,
\]
and \(\pi_j:S_j\to S_{j+1}\) for the transition. Multiplication by \(2^j\) identifies \(D_j/D_{j+1}\) with the augmentation ideal of \(S_j\) as an \(A\)-module; this is not multiplication inherited from a subring of \(A\). For an augmented ideal \(K\), write \(X=A/K\), \(N_X=N/K\) and \(E(X)=2N_X\cap X[2]\). The comparison kernel at level \(j\) is
\begin{equation*}
 L_j(K)=\operatorname{in}_j(K\cap D_j).\tag{1}
\end{equation*}
Indeed, an element of \(2^jN\) vanishes after quotienting and passing modulo \(2^{j+1}\) exactly when it differs from a member of \(K\) by a multiple of \(2^{j+1}\). Also \(E_j/E_{j+1}=\ker\pi_j\): if \(2^{j+1}x=2^{j+2}y\), replace \(x\) by \(x-2y\). Every \(E_j\) is an \(S_1\)-module, and \(E^2=0\).

\begin{lemma}[Universal matching bound]\label{lem:matching}
For genuine raw arms fixing the common basic algebra and agreeing modulo two on every common root label, the actual matching ideal is contained in \(E\), even when the shared labels have arbitrary allowed pole bounds.
\end{lemma}
\begin{proof}
Enlarge a bound to a nonspecial divisor of degree \(d\). Jets through degree \(d\) at the normalization point give a split injection, because a section cannot vanish to order \(d+1\). This injection persists after every coefficient base change. Two normalized root jets \(U,V\) satisfy \(U-V=2\eta\) with zero constant term for \(\eta\). Thus
\[
 0=U^2-V^2=4\eta(V+\eta).
\]
Since \(V+\eta\) is a unit, \(2(U-V)=0\). The finitely many coefficient differences generate the matching ideal in the already identified algebra \(A\). No division by two in a test ring is used. Appendix~A gives the general-prime argument and the base-change details.
\end{proof}

\section{The exact marked category on a readable module}
Let \(M\subset E\) be an \(S_1\)-submodule such that each tuple in \(M^b\), \(b\ge1\), is produced by actual bounded-root arms on the given curve, with all private labels uniquely solvable on every coefficient algebra. Use the common short-output presentation
\[
 \mathcal C=A[y_1,\ldots,y_b]/(2y_\nu,y_\nu^2:1\le\nu\le b).
\]
The output roots are \(1+y_\nu G\), where \(G\) has a unit simple principal coefficient. Their two leading pole rows give exactly the displayed equations. The raw retractions fix \(A\) and send \(y\) to the reported tuple.

\begin{theorem}[Complete marked category]\label{thm:category}
Every nonempty finite joint is uniquely represented by
\begin{equation*}
 (K,\eta+K^b),\qquad K\le_{S_1}M,\quad \eta\in M^b,\tag{2}
\end{equation*}
meaning \(A/K\) with the specified output classes. An arrow to \((K',\eta'+(K')^b)\) exists exactly when \(K\subset K'\) and \(\eta-\eta'\in(K')^b\), where inclusions may be equalities. For any nonempty list \(Q\), its actual joint kernel is
\begin{equation*}
 K_Q=\sum_{i\in Q}K_i+\sum_{i\in Q,\nu}S_1(\eta_{i,\nu}-\eta_{i_0,\nu}),\tag{3}
\end{equation*}
with \(i_0\in Q\) arbitrary; its mark is \(\eta_{i_0}\) modulo \(K_Q\). The minimum number of raw arms for \((K,\eta+K^b)\) is exactly \(1+\lceil\mu_{S_1}(K)/b\rceil\), where \(\mu\) is the minimal generator number.
\end{theorem}
\begin{proof}
Matching the common basic labels identifies all copies of \(A\). Matching outputs imposes their coefficient differences, proving the formulas integrally. Conversely use an anchor \(\eta\) and a minimal generating list of \(K\) in blocks of \(b\) differences. All objects and arrows are simultaneously represented by the finite menu \(M^b\), with an object represented by its entire coset. Joins are unions followed by generating the direction. Any presentation with \(m\) arms supplies at most \(b(m-1)\) generators of \(K\), proving optimality. The proof and the actual geometric template are given in Appendices B and C.
\end{proof}

For the main constructions at height \(r\ge2\), set \(q=2^{r-1}\), \(L=2q\), \(M_0=q+1\), \(N_0=2M_0+4\). Start with
\begin{equation*}
 C_r:w^{M_0}=u^{N_0}+u^6+u,\qquad
 \mathcal D=(u^L-2w^q)_x+\ell,\quad x=(0,0),\quad y=\infty.\tag{4}
\end{equation*}
The subscript denotes an actual horizontal Cartier component. A single auxiliary cover \(X_r\to C_r\), fixed independently of the number of basic labels, supplies the principal-part inverses. Appendix R constructs it. Independent main labels on this curve give chains
\begin{equation*}
 \begin{gathered}\sigma_i=2X_{1,i},\quad X_{j,i}^2=2X_{j+1,i}\ (1\le j<r),\\2^{j+1}X_{j,i}=0\ (1\le j\le r).\end{gathered}\tag{5}
\end{equation*}
The readable module is \(M=\sum_i A\sigma_i\). A simple-pole trace produces \(\sigma_i\); principal-part inverses transfer it; bounded product equations multiply it by a generating family of \(S_1\). Products of short signal roots add coefficients because \(E^2=0\). Unit matrices solve all private labels. Nilpotence terminates the multiplier inverse, and the bound includes the final multiplication, so no higher pole row is discarded. An on/off choice of two private bounds gives a common finite list of word equations for every tuple. We need no additional binding to a short root that could destroy a higher level. Tensor products describe independent labels on the same actual \(X_r\).

\section{The complete adjacent two-layer criterion}
At \(r=2\), take \(n\) independent main labels on the fixed covering curve. Write \(X_i=X_{1,i}\) and \(Y_i=X_{2,i}\). The relations are \(4X_i=0\), \(X_i^2=2Y_i\), \(8Y_i=0\), and \(4Y_i\ne0\). Put
\begin{equation*}
 \begin{gathered}
 S=k\langle a_1,\ldots,a_n,d_1,\ldots,d_n\rangle,\quad
 T=k\langle d_1,\ldots,d_n\rangle,\\
 \pi(a_i)=0,\quad \pi(d_i)=d_i,
 \end{gathered}\tag{6}
\end{equation*}
where angle brackets denote a commutative polynomial algebra modulo the individual squares. These are \(J_1(A),J_2(A)\), and \(d_i\) in both rings comes from the same actual \(Y_i\). Put \(U=(a_i)\subset S\) and \(V=\mathfrak m_T\). Then
\begin{equation*}
 0\to V\xrightarrow{h\mapsto4\widehat h}E\to U\to0,
 \qquad M=E,\qquad \dim_k E=4^n-1.\tag{7}
\end{equation*}
Here \(\widehat h\in N\). The \(T\)-linear vector splitting \(E=U\oplus V\) uses the lifts \(2X^B Y^D\) of \(a^B d^D\) for \(B\ne\varnothing\), and \(4Y^D\) of nonconstant \(d^D\). All are actual readings. In the one-label case the first-layer ring has dimension four and its two cotangent generators are independent; the squarefree basis from the actual layer theorem establishes the indicated algebra, not merely a surjection from it. With
\(\partial_i^0f=(\partial f/\partial a_i)|_{a=0}\), the exact \(S\)-action is
\begin{equation*}
 r(l,h)=\left(rl,\pi(r)h+\sum_i d_i\partial_i^0(r)\partial_i^0(l)\right).\tag{8}
\end{equation*}
The correction comes from \(2X_i^2=4Y_i\); a remaining \(X\)-factor kills this high term. This proves (8) on the squarefree basis.

\begin{theorem}[Exact carry criterion and all lifts]\label{thm:carry}
Prescribed ideals \(L\triangleleft S\), \(H\triangleleft T\) occur as the comparison kernels of a joint on this source if and only if \(L\subset U\), \(H\subset V\) and a \(T\)-linear map \(t:L\to V/H\) exists satisfying
\begin{equation*}
 \boxed{t(a_i l)=d_i\partial_i^0(l)\pmod H\qquad\text{for every }i,l.}\tag{9}
\end{equation*}
Every kernel is a graph
\begin{equation*}
 K_t=\{(l,h): l\in L,\ h\bmod H=t(l)\}.\tag{10}
\end{equation*}
The nonempty solution set is a torsor under \(\operatorname{Hom}_T(L/UL,V/H)\). Each kernel has exactly \(|E/K_t|^b\) liftable integral markings in the common short-output presentation.
\end{theorem}
\begin{proof}
The projection of \(K\) onto \(U\) and its intersection with \(V\) give the two layers. A graph is stable under the \(d_i\) precisely when \(t\) is \(T\)-linear, and under the \(a_i\) precisely when (9) holds. These generators suffice. The difference of any two solutions annihilates \(UL\). Equation (7) and Theorem~\ref{thm:category} give actual geometric sufficiency. Appendices D and E establish the full statements.
\end{proof}
For monomial \(L\), the criterion reduces to \(d_i d^D\in H\) whenever \(a_i d^D\in L\). Then the zero correction suffices. This monomial membership test remains necessary for general \(L\). The coordinatewise condition \(d_i\partial_i^0(l)\in H\) for all \(i,l\) is sufficient but may be stronger than needed. For \(L=(a_1+a_2)\), \(H=(d_1+d_2)\), take \(t(a_1+a_2)=0\), \(t(a_1a_2)=d_1\bmod H\), extended \(T\)-linearly.

Equation (9) computes the class obtained by pulling the extension (7) back along \(L\subset U\) and pushing its kernel out along \(V\to V/H\). Its vanishing in \(\operatorname{Ext}^1_S(L,V/H)\) is equivalent to splitting \cite{StacksExt}. The concrete geometric module, its exact lift fibre, and its obstruction examples are the additional content.

\subsection{Two distinct lifting obstructions}
For \(\alpha,l\in U\), let \(\alpha_i,l_i\) be their singleton \(a_i\) coefficients, and set \(\beta(\alpha,l)=\sum_i d_i\alpha_i l_i\). Write \(\mu:U\otimes_S L\to UL\) for multiplication. Equation (9) requires first that \(\beta(\ker\mu)\subset H\), and second that the resulting \(\delta:UL\to V/H\) extend \(T\)-linearly to \(L\). The second does not follow from the first. To see this set \(n=3\), and take
\begin{equation*}
 y=a_1d_2+a_2d_3,\quad v=a_1a_2,\quad
 L=(y,v),\quad H=(d_1d_2d_3).\tag{11}
\end{equation*}
Transitions and divided squares of \(L\) vanish. A relation represented by \(\alpha\otimes y+\alpha'\otimes v\) gives \(d_3\alpha_1+d_2\alpha_2=0\), so \(\alpha_1,\alpha_2\in(d_2,d_3)\); its \(\beta\)-value lies in \(H\). The first obstruction vanishes for every relation. Nevertheless \(a_1y=d_3v\) forces \(d_3t(v)=d_1d_2\pmod H\), which is impossible. At the integral level the same contradiction is the residual \(4Y_1Y_2-4Y_3w\), with \(w\) a high correction representative. Both separate targets have genuine same-source arm witnesses. Appendix F proves the relation calculation and these witnesses.

\section{A small-bound geometric obstruction and the marking boundary}
\begin{theorem}[Genus-nine obstruction]\label{thm:genus}
On the smooth proper model of \(w^3=u^{10}+u^6+u\) there are common basic roots \(U,V\) and genuine arms with target layer kernels \((a\delta),0\). These kernels are separately realizable, transition-compatible, marking-compatible and divided-square-compatible, but have no common quotient of the fixed marked basic algebra. Every individual label and named bounded product has pole-bound degree at most~27.
\end{theorem}
\begin{proof}[Outline of construction and obstruction]
The moving bound of \(U\) is \((u^4-2w^2)_x+\ell\) of degree 14. The fixed bound of \(V\) is \(4\Delta'\), degree 12, with \(\Delta'=(u-1)_0\). The layers are \(k\langle a,d',z,\delta\rangle\) and \(k\langle d,\delta\rangle\). An actual simple-pole trace supplies \(\sigma=2X\) with \([X]_1=a(1+d')\), \(4X=0\), \(X^2=2D_*\), and \([D_*]_2=d\). The principal coefficient of pole order four of \(V\), denoted \(\widehat\delta\), has square zero and class \(\delta\). The active output ideal \((\sigma\widehat\delta)\) has layers \((a\delta),(d\delta)\), and the neutral output ideal is zero. If a common quotient killed \(a\delta\) in \(J_1\), it would satisfy \(2X\widehat\delta\in4A'\). Multiplying by \(X\) forces \(4D_*\widehat\delta=0\), contradicting the retention of \(d\delta\ne0\) in \(J_2\).

Appendix G constructs the low divisors \(b+P_8\) and \(4b+P_5\), both degree nine and nonspecial with only constant sections, supplies explicit closed points and differential evaluation certificates, and proves \(d\ne0\) by all-slot moments. All higher pole rows and arbitrary base change are checked there and in Appendix Q. The largest named words \(UK\) and \(KVZ\) have degrees at most 23 and 27 respectively. This construction uses the genus-nine base curve itself, not the auxiliary cover.
\end{proof}

\begin{proposition}[Marked leading-jet transport]\label{prop:jet}
Let \(Q\) be any commutative \(\mathbf Z_2\)-algebra, and let \(U=1+\sum_{i\ge1}c_it^i\) satisfy \(U^2=1\). If its increment in \(J_{j+1}(Q)[[t]]\) has finite positive leading order, that order is even, say \(2n\), and
\begin{equation*}
 \pi\!\left(\operatorname{Ann}_{J_j(Q)}([c_n]_j)\right)
 \subseteq\operatorname{Ann}_{J_{j+1}(Q)}([c_{2n}]_{j+1}).\tag{11a}
\end{equation*}
\end{proposition}
\begin{proof}
An odd leading order \(m\) is impossible: its coefficient equation says that \(c_m\) plus a sum of products of lower coefficients is killed by two, contradicting its nonzero upper class. At order \(2n\) put \(D=c_{2n}+\sum_{0<i<n}c_ic_{2n-i}\). Then \(c_n^2=-2D\) and \([D]_{j+1}=[c_{2n}]_{j+1}\). Lift an annihilator element to \(B\in Q\), so \(c_nB=2L+C\) with \(2^jC=0\). Multiply by \(c_n\), then by \(2^j\), to obtain \(2^{j+1}(DB+c_nL)=0\). Since \([c_n]_{j+1}=0\), this gives (11a) without division. See Appendix Q.
\end{proof}
At the genus-nine normalization point the prescribed leading terms are \(at^6\) and \(dt^{12}\), and \(\pi(\delta)=\delta\). Thus \(a\delta=0\) forces \(d\delta=0\) by (11a). Theorem~\ref{thm:genus} therefore excludes any other integral source preserving these normalized-root leading terms and their transition, not merely quotients of the original source. It makes no assertion about the unmarked abstract rings with the leading terms forgotten.

\begin{theorem}[Exact marking obstruction]\label{thm:mark}
For \(K\subset E\) an ideal and \(X=A/K\), there is an exact sequence
\begin{equation*}
 \boxed{0\to E/K\to E(X)\xrightarrow{\partial_K}K\cap4N\to0,
 \qquad\partial_K(\bar z)=2z\quad(z\in2N).}\tag{12}
\end{equation*}
In the full readable module \(E\), an even two-killed output of \(X\) lifts from the original raw source precisely when its boundary vanishes. For a smaller readable \(M\) with \(K\subset M\), membership of its lift class in \(M/K\) is additionally required.
\end{theorem}
\begin{proof}
The map is well-defined since \(2K=0\), onto because every element of the target is twice some element of \(2N\), and its kernel consists precisely of classes represented by \(E\). The lifting conclusions follow from the common short-output presentation. See Appendix B.
\end{proof}
A genuine geometric example on the same genus-nine curve uses a fixed root \(V\) of bound \(4\Delta'\) with principal coefficient \(D\), \(4D\ne0\). The common short presentation is \(A[\xi]/(2\xi,\xi^2)\). Moving a single rational section, with local parameter \(s=u-1\), yields the following data.
\begin{center}
\begin{tabular}{ccl}\toprule
Section \(s=\epsilon\)&Actual basic quotient&Short output\\\midrule
0&\(A\)&\(0\)\\
4&\(A\)&\(4D\)\\
2&\(X=A/(4D)\)&\(2D\) times a unit\\\bottomrule
\end{tabular}
\end{center}
The first two raw arms have joint \(X\) with zero output. The third genuine quotient arm has the same basic quotient and maps modulo two and on every positive layer, but boundary \(4D\ne0\). It cannot lift through a raw retraction fixing \(A\). The largest named bound is 20. Appendix H proves the exact equations, low-divisor certificates and all remaining rows. The quotient arm itself remains legitimate.

\section{Exact finite diagrams and their global obstruction}
For each vertex \(v\) in a prescribed two-layer quotient diagram, select \(t_v\) satisfying (9). The arrow \(u\to v\) requires \(L_u\subset L_v\), \(H_u\subset H_v\) and congruence \(t_u(l)=t_v(l)\pmod{H_v}\) for \(l\in L_u\). Integral output cosets must agree in the target. After fixing low output representatives these are simultaneous affine linear equations. A declared join additionally requires equality in (3). For neutral integral outputs its low ideal is \(\sum_iL_i\); its high ideal is
\begin{equation*}
 \sum_i H_i+\left\{\sum_i\widetilde t_i(l_i):l_i\in L_i,\ \sum_i l_i=0\right\}.\tag{13}
\end{equation*}
The braces are read modulo \(\sum_i H_i\). With nonzero output offsets include the \(S\)-multiples of the coordinate differences \(\eta_{i,\nu}-\eta_{i_0,\nu}\) before cancellation. Containment from arrows does not replace the residual equality test. Appendices I and J prove the exact criterion and simultaneous counting formulas.

\paragraph{Convention.} The joint of raw \(A\)-arms after taking \(J_j\) is \(S_j\), because their retained maps coincide. For quotiented vertices the direct layer pushout is \(S_j/\sum_iL_{i,j}\). Taking the true integral join first and then \(J_j\) can give a smaller algebra. A separately realizable layer diagram in the following theorem means the projection of an actual integral joint diagram, retaining this comparison information.

\begin{theorem}[Whole-diagram obstruction on a fixed genuine source]\label{thm:graph}
For \(n\ge2\) set \(H=(d_2,\ldots,d_n)\subset V\). Choose \(s\) distinct degree-\(n\) squarefree monomials containing an \(a\)-variable, and let \(L\) be their ideal. Then \(V/H=k d_1\), the carries with second argument in \(L\) vanish modulo \(H\), and the kernels over \((L,H)\) are indexed by \(t\in k^s\). If \(K_*=L\oplus V\), then
\begin{equation*}
 K_t+K_{t'}=K_*\quad\Longleftrightarrow\quad t\ne t'.\tag{14}
\end{equation*}
For a finite simple graph \(G\), place \((L,H)\) at every vertex, \((L,V)\) at every edge, require each edge object to be the actual joint of its endpoints, and fix all integral outputs to zero. The diagram lifts on the given curve exactly when \(G\) admits a proper \(2^s\)-colouring. The number of distinctly indexed marked integral kernels at the given vertices and arrows is \(P_G(2^s)\), where \(P_G\) is the chromatic polynomial. Repeated arm presentations of the same marked quotient are not counted separately, nor are the labels identified modulo automorphisms.
\end{theorem}
\begin{proof}
Equation (14) follows by subtracting two graph lifts of an element on which \(t,t'\) differ; this produces the one missing high direction. The exact count and geometric implementation follow from the lift classification and Theorem~\ref{thm:category}. Appendix K gives the detailed arm lists and all marking variants.
\end{proof}
For \(n=2\), take \(L=(a_1d_1)\), \(H=(d_2)\). There are two choices, so every odd cycle fails globally, but deleting any one edge-join requirement permits a lift. The entire first-layer diagram is realizable by repeating one kernel. The entire second-layer diagram is realizable on the very same \(A\) by changing only the hidden low ideal to \((a_1d_1,a_2d_2)\), supplying four choices and using three around the cycle. Each vertex and each individual edge has a two-layer lift. Thus there is no finite bound on the number of necessary edge-join conditions even on this fixed curve and source. The deletion-minimality refers to these specified edge-join constraints.

There is a version with every nonempty subfamily: use \(2^s+1\) vertices, assign \((L,H)\) on singletons and \((L,V)\) on all larger subsets, and require all unions to be actual joins. Each whole layer is realizable separately, and deleting any vertex permits a two-layer realization, whereas the full family fails. Choose \(n\) so that at least \(s+1\) such degree-\(n\) monomials exist. If \(b\ge s+n\), a permanent zero anchor and one additional raw arm per vertex suffice, including the separate upper-layer witnesses.

Allowing \(b\) short outputs to vary while remaining neutral modulo two changes the exact number of distinguishable choices to \(2^{s+b}\). Each connected component has a common low output class and each vertex has \(b\) additional residual bits. Even two-killed outputs newly created on the quotient change the number of common offsets, not this choice bound. The corresponding all-subfamily obstruction begins at \(2^{s+b}+1\) vertices. Fixed zero marks and freely varying invisible marks are genuinely different specifications.

\section{Arbitrary finite depth: an exact lifting criterion}
Let \(M\subset E\) be the specified readable \(S_1\)-module and \(F_j=M\cap D_j\). Given a finite diagram of comparison ideals \(L_{v,j}\) and canonical arrows, first reject any class outside \(\operatorname{in}_jF_j\). Descend from \(K_{v,r+1}=0\). For a chosen higher tail define
\[
 P_{v,j}=\{x\in F_j:\operatorname{in}_jx\in L_{v,j}\}/K_{v,j+1},
\]
so there is an exact sequence
\begin{equation*}
 0\to F_{j+1}/K_{v,j+1}\to P_{v,j}\to L_{v,j}\to0.\tag{15}
\end{equation*}
Choose a \(k\)-linear section \(s_v^0\). The corrections making \(s_v^0+h_v\) \(S_1\)-linear are precisely the \(k\)-linear maps \(h_v:L_{v,j}\to F_{j+1}/K_{v,j+1}\) satisfying, for the algebra generators \(x\) and all \(l\),
\begin{equation*}
 h_v(xl)-x h_v(l)=x s_v^0(l)-s_v^0(xl).\tag{16}
\end{equation*}
For each arrow impose equality of these sections in the larger higher-tail quotient. Retain every solution: the next extension may depend on the previous choice. The inverse image of a section determines \(K_{v,j}\). At the final stage choose integral mark cosets and impose (2), (3), including actual join equality.

\begin{theorem}[Finite-height exact lifting]\label{thm:finite}
The prescribed diagram is realizable in the given geometric raw-arm template if and only if this finite system has a successful full branch. Every integral kernel, liftable marking and arrow is then obtained exactly as specified.
\end{theorem}
\begin{proof}
An actual kernel determines the unique filtered intersections \(K_v\cap F_j\); their successive quotients are sections of (15) obeying (16) and the arrows. Conversely each selected section is \(S_1\)-stable, meets the previous tail trivially modulo that tail, and has precisely the required leading image. Induction reconstructs the kernel and its full filtration. Mark and join conditions are exactly those of Theorem~\ref{thm:category}, which also provides the actual bounded-root arms. At each step the obstruction is the classical extension class; upon vanishing, its splittings form a Hom-torsor. See Appendix L.
\end{proof}
For arbitrary ideals contained in \(2N\), a separate algebraic version uses \(D_j\) and the two-torsion submodule \(P_{v,j}[2]\), whose image onto \(L_{v,j}\) must first be verified surjective. It makes no claim of geometric readability. Intersecting an arbitrary augmented ideal with \(2N\) preserves its positive-layer losses, but need not preserve joins; the operation cannot be applied independently to the vertices of a joint diagram.

\section{Exact finite-height geometry and column saturation}
For the moving root of (4), write \(T_0=u^{-1}\), \(\rho=w/u^2\) and
\[
 B_j=\{w^i/u^l:0\le i<M_0,\ 1\le l\le2^{r-j},\ N_0i<M_0l\}.
\]
Writing \(w^i/u^l=T_0^a\rho^i\), \(a=l-2i\), set \(G_1=B_1\); for \(j\ge2\) retain \(a\ge2\) and the exceptional root \(T_0\). The exact layer theorem in Appendix M asserts
\begin{equation*}
 J_j(P)=k\langle a_{j,f}:f\in G_j\rangle,\qquad
 |G_j|=1+\lfloor 2^{2(r-j)}/4\rfloor\quad(j\ge2).\tag{17}
\end{equation*}
The omitted coefficients vanish in the algebra itself. At precision eight the actual moving pole bound excludes them; divided-square relations propagate the exclusion. The all-slot moment correction proves independence of every surviving squarefree product, annihilating every monomial multiple of the root equations. The final correction uses \(I\cap2A_E=2I\) for the small-bound ideal in a large-bound presentation. This is not inferred solely from cotangent dimensions. Each \(a_j=[X_j]_j\) is a free square-zero factor, so \(J_j(P)=R_j\oplus a_jR_j\); no compatibility of the complements \(R_j\) is assumed.

Take a distinguished moving root \(P\) and independent coefficient labels \(B\) among the main and fixed labels of Appendix C on \(X_r\). Put \(A=P\otimes_R B\), \(F_j=J_j(B)\), \(\tau_j:F_j\to F_{j+1}\), and \(D_j'=2^j X_j\). Define
\[
 V_{\mathrm{col}}=\bigoplus_{j=1}^r e_jF_j,\qquad
 \eta(v)=\sum_j D_j'\widehat v_j .
\]
Here \(\widehat v_j\) is any coefficient representative in \(B\), and \(F_1\) acts on \(F_j\) via the composite transitions. Every column is an actual reading. Put \(V_{\ge j}=\bigoplus_{i\ge j}e_iF_i\), \(V_{>j}=V_{\ge j+1}\). For an \(F_1\)-submodule \(W\subset V_{\mathrm{col}}\), set
\begin{equation*}
 W_1=W,\quad H_j=\operatorname{pr}_jW_j,\quad
 W_{j+1}=(W_j\cap V_{\ge j+1})+e_{j+1}\tau_jH_j\quad(j<r).\tag{18}
\end{equation*}
\begin{theorem}[Exact saturation and all column lifts]\label{thm:column}
For \(K=A\eta(W)\),
\begin{equation*}
 \begin{gathered}
 K\cap2^jN=A\eta(W_j),\qquad L_j(K)=a_jR_j\otimes H_j,\\
 \eta^{-1}(K)=W+\sum_{j<r}e_{j+1}\tau_jH_j.
 \end{gathered}\tag{19}
\end{equation*}
In particular a prescribed list of these pure layer ideals with ideals \(H_j\triangleleft F_j\) is attainable precisely when
\begin{equation*}
 \boxed{\tau_jH_j\subseteq H_{j+1}\qquad(1\le j<r).}\tag{20}
\end{equation*}
\end{theorem}
Necessity of (20) holds even for an arbitrary augmented quotient of the fixed algebra \(A\): multiply the kernel representative \(D_j'h+2^{j+1}z\) by \(X_j\). The tail dies and the forced term is \(D_{j+1}'h\). Ordinary transition compatibility misses (20), since \(a_j\) maps to zero.

For sufficiency use pure columns \(\bigoplus_j e_jH_j\). All saturated \(W\) with these leading ideals are recursively graphs of
\begin{equation*}
 \varphi_j\in\operatorname{Hom}_{F_1}
 (H_j/\tau_{j-1}H_{j-1},\ V_{>j}/W_{>j}),\tag{21}
\end{equation*}
from \(r\) down to 1, with \(\tau_0H_0=0\) and \(W_{>j}=W\cap V_{>j}\) the already chosen strictly higher tail. Marks are cosets \(V_{\mathrm{col}}^b/W^b\); joins add full column differences and then saturate by (18). Appendix N expands an ambient multiplier into the free \(a_j\)-factor. A vanishing leading row is a coefficient syzygy, retained with its entire higher tail; multiplication by \(X_j\) gives exactly the pure propagated column. Since \(2A+A[2^j]\) kills all remaining tail columns, arbitrary lifts of complementary basis elements introduce no error. This proves (19) without requiring compatible complements.

\section{Resource bounds, capacities and remaining scope}
Let \(D=2^r(2^{r-1}+1)\), \(\delta=\deg\ell\le4\), \(s=|G_1|\), and let \(G\) denote the genus of the one cover \(X_r\). With \(m\) main labels, \(c\) optional fixed labels, \(b\) output labels and \(t\le(m+c)s\) first-layer variables, Appendix C gives the uniform bounds
\begin{equation*}
 \deg(\text{each label or named word})\le
  3\max\{2(D+\delta),G+sD+\delta\},\tag{22}
\end{equation*}
\begin{equation*}
 \#\text{labels per raw arm}\le m+c+b+bm2^t(7+6t).\tag{23}
\end{equation*}
The cover genus follows from a finite degree-selection rule depending only on \(r\). These are constructive upper bounds, not claims of optimal pole degrees. The exact arm count is given by Theorem~\ref{thm:category}; the degree bound is independent of the diagram size and the number of labels for fixed \(r\).

For \(n\) main labels let \(d_j=n|G_j|\). Appendix O gives a basis of the readable \(M\) indexed by squarefree monomials in \(S_j\) containing at least one current principal \(a_{j,i}\), lifted by \(2^j\) times the corresponding integral monomial. Repeated principal factors carry via (5) to the next height; repeated other factors act by zero. Thus
\begin{equation*}
 \dim M=\sum_{j=1}^r(2^{d_j}-2^{d_j-n}).\tag{24}
\end{equation*}
At \(r=2\) this is \(\dim E\). At \(r\ge3\), \(d_2\ge2n\) and \(d_1\ge2d_2\), so \(d_1-n>d_2\). The first-layer image of \(E\) has dimension \(2^{d_1}-2^{d_2}\), whereas that of \(M\) has dimension \(2^{d_1}-2^{d_1-n}\). Hence \(M\subsetneq E\). Additional allowed output shapes might reach these missing directions; this argument does not rule them out.

For completeness the sharp minimal-generator capacity of \(M\) is
\[
 \delta(M)=\sum_{j=1}^r\left[\binom{d_j}{\ell_j}-\binom{d_j-n}{\ell_j}\right],
\]
where \(\ell_j=\lceil d_j/2\rceil\) for \(n\ge2\), and \(\ell_j=\lfloor d_j/2\rfloor+1\) for \(n=1\). The sharp Helly number for a common raw witness to already fixed marked objects is \(\delta(M)+1\), and the worst minimum arm count is \(1+\lceil\delta(M)/b\rceil\). In two layers this gives
\[
 \delta(E)=\binom{2n}{n}-1+\binom{n}{\lfloor n/2\rfloor}.
\]
For the persistent-coefficient column family \(F=k\langle z_1,\ldots,z_n\rangle\) at every height, the capacity is the middle coefficient of \((1+z+\cdots+z^{r-1})(1+z)^n\). Appendices E, N and P give the proofs. The Sperner and Dilworth arguments for generator bounds are used in their classical sense \cite{Wat,Chains}; the precise simultaneous attainment here uses the carry structure of the actual module. The finite Helly number concerns intersections of already specified integral cosets, whereas the unbounded odd-cycle obstruction concerns choosing compatible lifts of quotient vertices with imposed joins. These statements have different quantifiers.

We have determined the lifting constraints, integral marks and global join obstructions for these specified geometric sources. The remaining geometric generation problem is to decide which directions in \(E\setminus M\) at \(r\ge3\) have actual bounded-pole readings while retaining the same basic algebra and prescribed common outputs. The exact finite-height criterion applies when a readable module and its genuine words have been identified. It does not solve that additional problem by definition.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\clearpage
\appendix
\section{Universal root differences and recognition}\label{universal-root-differences-and-recognition}

\subsection{Universal root-label difference and recovering a marked multilayer quotient}\label{universal-root-label-difference-and-recovering-a-marked-multilayer-quotient}

The public framework is \cite{LLMarked}, especially Theorems 1.2 and 1.3 and the recognition results of Section 6. That result assumes one distinguished height \(s\) with \(p^{s+1}N_A=0\) and kernels in \(p^sN_A\). Here we retain the full integral markings, replace the one top slice by a specified readable submodule \(M\subset pN_A\cap A[p]\), and require the outputs to lift from this same \(M\).

\subsubsection{Universal upper bound on a comparison kernel}\label{universal-upper-bound-on-a-comparison-kernel}

Let \(p\) be any prime and \(R=\mathbf Z_p\). Consider raw arms with the very same augmented basic algebra \(A=R\oplus N\), agreeing identically on their shared basic presentation \(A\) and agreeing modulo \(p\) on every common label of a prescribed genuine presentation. Then the joint kernel in \(A\) is generated by the differences of finitely many common-label jet coefficients and satisfies \[
                 K\subset pN\cap A[p].
\] The shared outputs may have arbitrary allowed pole bounds and word constraints. This upper bound does not assume that the outputs are the particular linear labels \(1+yG_1\).

Fix a base parameter \(t\) along the normalization section and a common sufficiently large effective bound \(H\) dominating the bounds of the compared label, disjoint from that section. Such a bound can be obtained by adding sufficiently many copies of the given bound if its degree is positive. A zero-degree bound gives constant labels and needs no test. For \(\deg H>2g-2\), sections of \(\mathcal O(H)\) are finite free over \(R\) and compatible with arbitrary base change, by the vanishing of special-fibre \(H^1\). Their jets through order \(d=\deg H\) give a split injection into \(R[t]/t^{d+1}\). Indeed after reduction a section in its kernel would have a zero of multiplicity \(d+1\) and degree \(d\), and the resulting injectivity gives a full-rank unit minor. Smaller-bound sections inject into the large bound after every coefficient-ring base change, since the intervening effective relative Cartier divisor is flat and the defining inclusion stays injective. Consequently equality of the labelled sections over \emph{any} test algebra is equivalent to equality of these finitely many jets. This does not tensor an unverified small-bound space of sections.

Take the two actual jets \(U,V\) in \(A[t]/t^{d+1}\). They have constant term one. They agree modulo \(p\), so \(U-V=p\eta\) with \(\eta\in t A[t]/t^{d+1}\), chosen by taking any halves or \(p\)-preimages of the positive coefficients in the universal algebra. Then \[
 0=U^p-V^p=p^2\eta
 \left(V^{p-1}+\sum_{i=2}^p\binom pi p^{i-2}\eta^{i-1}V^{p-i}\right).
\] The second factor has constant term one and is a unit. Thus \(p(U-V)=0\). Augmentation sends both sections to the constant-one solution, hence their coefficient differences are in \(N\cap pA=pN\) and killed by \(p\). No element of a test ring was divided by \(p\).

Over any test algebra, equality on the common basic labels identifies all copies of its \(A\)-point. The remaining matching conditions are equality of the finitely many displayed jets relative to a reference arm. Therefore their differences generate precisely the joint kernel, including when relations among the common labels are present. This proves the assertion. It does not cover an identification that changes the basic algebra from arm to arm.

For \(p=2\) and the genuine source (P7)--(P9) it follows that every kernel of such a comparison is classified by (P11)--(P12), even for other types of common output. Conversely every such kernel has a geometric presentation with the simple labels of (P3). The classification of \emph{marked} objects in (P3) refers to that specified common presentation. Arbitrarily prescribed other output shapes or fixed auxiliary words may impose further conditions. An upper bound on those differences is not an assertion that they may be varied freely.

\subsubsection{Two recognition tests and complete dual reconstruction}\label{two-recognition-tests-and-complete-dual-reconstruction}

Let \(A=R\oplus N\) with \(p^{r+1}N=0\), \(S=J_1(A)\) local with residue field \(k=\mathbf F_p\), and \(M\subset pN\cap A[p]\) an \(S\)-submodule. Use \(C=A[y_\nu]/(py_\nu,y_\nu^p)\). Let \(C\to X\) be a given augmented map with \(X\) finite over \(R\) and local special fibre of residue field \(k\). Its restriction to \(A\) is \(u\). Membership in the marked quotient category with direction \(K\subset M\) and liftable offsets in \(M^b\) is equivalent to the following two finite-ring tests.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Restriction \(\operatorname{Hom}_{R\text{-alg}}(X,k[\epsilon]/\epsilon^2)\to\operatorname{Hom}_{R\text{-alg}}(A,k[\epsilon]/\epsilon^2)\) is injective.
\item
  The universal basic map \(A\to D_*=A/(M+p^{r+1}A)\) has an extension \(X\to D_*\) taking all the given outputs to zero.
\end{enumerate}

The first test, as in the public recognition proposition, gives a surjection of cotangent spaces. The image of the source special algebra generates the target maximal ideal modulo its square. Repeated multiplication and nilpotence show that the image contains that maximal ideal, and the residue fields coincide. Nakayama on the finite \(R\)-module cokernel then makes \(u\) surjective. The kernel is augmented. The second test therefore requires \(K\subset(M+p^{r+1}A)\cap N=M\), since \(p^{r+1}A=p^{r+1}R\) by the exponent assumption. The same intersection applied to augmented lifts of the outputs puts them in \(M\). Conversely a quotient with these lifts supplies both tests.

For a \(k\)-linear functional \(\lambda\in M^\vee\), include zero among the allowed probes and set \[
 H_\lambda=\{x\in M:\lambda(sx)=0\text{ for every }s\in S\},\qquad
 D_\lambda=A/(H_\lambda+p^{r+1}A).
\] This is the largest \(S\)-submodule inside \(\ker\lambda\). After recognition, the universal basic map to \(D_\lambda\) extends to \(X\) exactly when \(K\subset H_\lambda\), equivalently \(\lambda(K)=0\) by \(S\)-stability. The extension is unique, and its outputs record exactly the offset classes modulo \(H_\lambda\), by the same scalar-intersection argument. Intersecting the successful \(H_\lambda\) recovers \(K\) by vector-space duality, and intersecting the corresponding reported cosets recovers the full marking. These are genuine probes built from the same integral source. If \(M\) is geometrically readable, then all their quotient directions are geometrically attainable.

Let \(K^\perp\subset M^\vee\) denote the dual annihilator and give the dual the action \((s\lambda)(x)=\lambda(sx)\). A set of successful probes has intersection exactly \(K\) if and only if it spans \(K^\perp\) over \(S\), by perfect finite-dimensional duality. The smallest nonempty number of such probes for a known object is \[
             \max(1,\mu_S(K^\perp)).
\] The zero functional handles \(K=M\). The maximum for nonzero \(M\) is exactly \(\delta(M)\) because \(\delta(M^\vee)=\delta(M)\). Indeed \(\delta(M)=\max_{J\le M}\dim_k\operatorname{Soc}(M/J)\). Choosing \(J=\mathfrak m_S K\) gives one inequality since \(K/J\) lies in the socle, and taking the inverse image of a socle gives the reverse. Duality turns those socle dimensions into generator numbers of submodules of \(M^\vee\), proving the equality. This representation length concerns an already identified object. It does not count the oracle queries needed to discover an unknown object.

\section{Fixed sources and the complete marked category}\label{fixed-sources-and-the-complete-marked-category}

\subsection{Fixed integral sources and exact lifting}\label{fixed-integral-sources-and-exact-lifting}

The actual curve and the divided-square chain used here are established in Appendix R, especially (R.13), (R.15), (R.19), (R.20), (R.21), and (R.23). The target is the full even two-torsion on the specified two-layer source, and the lifting obstruction for arbitrary ideals, arrows and joins in its marked category.

Let \(R=\mathbf Z_2\), \(k=\mathbf F_2\). Let \(A=R\oplus N\) be a finite augmented \(R\)-algebra, \(2^{r+1}N=0\), with local special fibre and residue field \(k\). Set \[
 D_j=2^jN,\quad E_j=D_j[2],\quad E=E_1,\quad
 S_j=J_j(A)=A/(2A+A[2^j]),\quad S=S_1,\qquad 1\le j\le r.
\] Put \(D_{r+1}=E_{r+1}=0\), \(S_{r+1}=k\), and let \(\mathfrak m_j\) denote the augmentation ideal of \(S_j\). The additive identification \(D_j/D_{j+1}\simeq\mathfrak m_j\) sends \(2^jx\) to \([x]_j\) for \(x\in N\). It is a map of \(A\)-modules.

For any ideal \(K\subset D_1\), the actual comparison kernel of \(A\to A/K\) at \(j\) is \begin{equation*}
 L_j(K)=\mathrm{im}(K\cap D_j\longrightarrow D_j/D_{j+1}).
 \tag{P1}
\end{equation*} Indeed \(2^jx\) is zero modulo \(2^{j+1}(A/K)\) precisely when \(2^jx\) differs from an element of \(K\) by a multiple of \(2^{j+1}\). Augmentation removes the scalar summand. In particular \(\log_2 |K|=\sum_{j=1}^r\dim_kL_j(K)\). Multiplication by 2 sends an initial term to its transition in the next layer, so \(\pi_jL_j\subset L_{j+1}\) is necessary. Moreover \begin{equation*}
 E_j/E_{j+1}\simeq U_j:=\ker(\pi_j:S_j\to S_{j+1}). \tag{P2}
\end{equation*} If \(2^{j+1}x=2^{j+2}y\), replace \(x\) by \(x-2y\). This gives a representative in \(E_j\) of the same initial term and proves surjectivity in (P2). Every \(E_j\) is killed by \(2A+A[2]\), so all \(E_j\) are \(S\)-modules. Also \(E^2=0\), directly from \(E\subset2N\) and \(2E=0\).

Consider the specified common algebra of the marked-output type of \cite{LLMarked} \[
 C=A[y_1,\ldots,y_b]/(2y_\nu,y_\nu^2),\qquad b\ge1.
\] An augmented retraction of \(C\) onto the given \(A\), fixing the basic labels and having neutral outputs modulo 2, is exactly a tuple \(\sigma\in E^b\). The relation \(\sigma_\nu^2=0\) is automatic. If a submodule \(M\subset E\) is geometrically readable and every \(\sigma\in M^b\) can be reported on this very same basic source, then all finite nonempty joins of the corresponding retractions are classified by \begin{equation*}
 K\subset M\ \text{an }S\text{-submodule},\qquad
 \eta+K^b\subset M^b.
 \tag{P3}
\end{equation*} Here \(K^b\) means a Cartesian product. The object is \(A/K\) with \(y_\nu\mapsto\eta_\nu\bmod K\). Given two objects, the unique possible arrow exists exactly when \(K\subset K'\) and \(\eta-\eta'\in (K')^b\). A nonempty join has kernel \begin{equation*}
 K_*=\sum_i K_i+\sum_{i,\nu}S(\eta_{i,\nu}-\eta_{i_0,\nu})
 \tag{P4}
\end{equation*} for any chosen reference \(i_0\), with offset \(\eta_{i_0}\bmod K_*\). The common basic labels identify the copies of \(A\), after which equality of the output images imposes exactly their coordinate differences. Every \(S\)-submodule here is an ideal of \(A\) because its action factors through \(S\). Conversely, one anchor \(\eta\) and blocks of \(b\) generators as differences give every object. Its exact minimum number of raw arms equals \begin{equation*}
 1+\left\lceil\frac{\mu_S(K)}b\right\rceil,\qquad
 \mu_S(K)=\dim_kK/\mathfrak m_1K. \tag{P5}
\end{equation*} The lower bound follows from the differences of any list. The upper bound uses a minimal generating list, padded by zero. Place a raw arm at each point of \(M^b\) and use the whole coset for each object to realize all objects and arrows simultaneously. Inclusion realizes compositions. Joins are generated by the corresponding unions and have the distinguished coset obtained from (P4).

There is a marking issue even when \(M=E\). For \(X=A/K\), \(K\subset E\), let \(E(X)=2N_X\cap X[2]\). There is a natural exact sequence \begin{equation*}
 0\longrightarrow E/K\longrightarrow E(X)
 \xrightarrow{\partial_K} K\cap4N\longrightarrow0,\qquad
 \partial_K(\bar z)=2z,\quad z\in2N.
 \tag{P6}
\end{equation*} Changing \(z\) by \(K\) does not change \(2z\), and every \(w\in K\cap4N\) is twice some \(z\in2N\). The kernel is exactly the image of \(E\). Hence a neutral, square-zero, 2-killed output on \(X\) admits a retraction lift from \(A\) if and only if its boundary vanishes. If \(M\) is smaller, each lift must also be in \(M\) modulo \(K\). For every layer \(j\ge1\) the \(y_\nu\) disappear in \(J_j(C)\). Recording their offsets as integral data or as successive initial terms adds information missing from the positive-layer arrows alone.

\section{One-curve geometric template and resource bounds}\label{one-curve-geometric-template-and-resource-bounds}

\subsection{A uniform geometric construction for every signal generated by the main readings}\label{a-uniform-geometric-construction-for-every-signal-generated-by-the-main-readings}

We use the moving main label (R.12), the simple-pole trace (R.19), and the simultaneous cover and multiplication gates (R.21)--(R.23), with all geometric details in Appendix R. This construction of a readable module does not require the more precise intermediate-layer formula. All labels are bounded-pole normalized square roots on one smooth proper curve over \(\mathbf Z_2\).

\subsubsection{One curve, one joint source}\label{one-curve-one-joint-source}

Fix \(r\ge2\), put \(q=2^{r-1}, L=2q, M=q+1, N=2M+4\). Start on the smooth proper curve \(C\) of Appendix R with \(w^M=u^N+u^6+u\), \(x=(0,0), y=\infty, \Delta=Mx\). Its genus is \(g=q(N-1)/2\). Write \(D=LM,\ \delta=\deg\ell\le4\). The main label \(U\) has bound \(\mathcal D=(u^L-2w^q)_x+\ell\), degree \(D+\delta\), and basepoint \(y\). The subscript means the horizontal component given in the completed chart at \(x\). Write \(P\) for its augmented coordinate algebra. The inherited formulas of Appendix R give \[
 2^{r+1}N_P=0,\quad S=2X_1,\quad X_j^2=2X_{j+1}\ (1\le j<r),\quad
  2^{j+1}X_j=0,\qquad [X_j]_j\ne0\quad(1\le j\le r).
\] They use the all-slot moment construction for the top variable and the divided-square chain. For \(j=1\), Appendix R gives the full truncated polynomial algebra on \(s\) variables indexed by \(w^i/u^l\) with \(0\le i<M,\ 1\le l\le q,\ Ni<Ml\). At \(j=r\), the algebra has one square-zero variable.

Use the single cover \(X\to C\) of Appendix R for this \(r\), with genus \(G\), split branches \(x_+,b_+,\ell_+\) and one basepoint over \(y\). An effective degree selection for that cover is given in Section C.1.6. On the special fibre the low divisors \(F_e+ex_+\) and \(F_e+(e-1)x_++b_+\) for \(1\le e\le D+1\) have degree \(G\), only constant sections, and vanishing first cohomology. Thus \(\deg F_e=G-e\). Increasing a low divisor gives free principal-part coordinates, including for nonflat base change. The unique section \(G_e\) vanishing at the basepoint with poles bounded by \(Q_e=F_e+ex_++b_+\) and highest \(w^{-e}\)-coefficient one at \(x_+\) has odd simple-pole reading at \(b_+\). The same statement follows from the two low spaces by reducing the two possible leading coefficients.

Take \(m\ge1\) independent copies \(U_i\) of the main label and \(c\ge0\) further independent fixed labels of any heights \(h\in[1,r]\) with bound \(2^h\Delta\), all pulled back to this same \(X\). Their coordinate algebra \(A\) is the tensor product over \(R=\mathbf Z_2\) of their coordinate algebras. This follows from actual independent choices of normalized labels in the same pole spaces. The cover construction ensures that the pulled-back basic sections are exactly the original ones over every coefficient ring. All degrees of individual basic bounds are at most \(2(D+\delta)\).

Write \[
 E(A)=2N_A\cap A[2],\qquad
 \mathcal M=\sum_{i=1}^{m} A S_i,\qquad
 T=J_1(A).
\] Then \(\mathcal M\subseteq E(A)\), \(E(A)^2=0\), and the \(A\)-module law on \(E(A)\) factors through \(T\) since the elements are both even and killed by two. These are actual subgroups of \(A\). Independent tensor products over \(R\) take the minimum of two cyclic summand lengths, so \(J_j\) of these independent factors is the tensor product of their \(J_j\)'s over \(k=\mathbf F_2\). In particular \(T\) is a truncated polynomial algebra in \(t\le(m+c)s\) variables.

\subsubsection{Producing the complete module by genuine words}\label{producing-the-complete-module-by-genuine-words}

Every \(\sigma\in\mathcal M\) can be reported by a single output \(1+\sigma G_1\). Further labels except the output are private to its arm.

For each \(U_i\), the trace gate of Appendix R requires \(U_i Y'\) to be regular at \(\ell_+\) with \(Y'\) bounded by \(F_1+b_++\ell_+\). In local coordinates the principal part \(p\) of \(Y'-1\) obeys \[
 c_\ell+U_0p+c_\ell\Gamma(p)=0 ,
\] where \(\Gamma\) is the integral readout of the regular coefficient given the principal part, and \(U_0\) is the local constant coefficient of \(U_i\). The matrix specializes to the identity at augmentation and is invertible. Since \(c_\ell\) is even and killed by two, the solution \(p=-c_\ell/U_0\) has components in \(E(A)\), and its double-pole row and root equation vanish. The trace readout in Appendix R (R.19),(R.22) is exactly \(S_i\), using the fixed weight \(\lambda\) of Appendix R (R.14). No separate short-label binding is required.

Given any solved reading \(\sigma\in E(A)\) on a label whose increment coefficients lie in \(E(A)\) and whose pole at \(b_+\) is at most simple, require its product with a new \(Q_e\)-label \(1+tG_e\) to be regular at \(b_+\). The simple row is \(\sigma+(c+\eta)t=0\), where \(c\in\mathbf Z_2^\times\) is the fixed simple-pole coefficient of \(G_e\) and \(\eta\in E(A)\) comes from the known increment. Since \(2E(A)=E(A)^2=0\), the scalar \(c\) acts as one and \(\eta\) acts as zero on \(E(A)\). Thus \(c+\eta\) is a unit and the unique solution is \(t=\sigma\). All higher cross products vanish. This gives the transfer \(K_e=1+\sigma G_e\) for \(e=1\) and all the other required \(e\)'s.

For completeness, multiplication by generators of \(T\) follows from the actual word gate of Appendix R (R.23). For a basic label \(Y\) set \(D_Y=D\) for a moving main label, and \(D_Y=2^h M\) for a fixed label of height \(h\). Put \(P_Y=Y|_T-1\). Its coordinate functions have distinct \(x_+\)-pole orders \(l'\le D_Y\). For any such \(l'\) set \[
 e=D_Y+1-l',\quad d_*=D_Y+1,\qquad H_*=e+sD_Y.
\] Require \(K_eYY''\) to have at \(x_+\) the actual allowed local divisor of \(Y\), with \(Y''\) a new root label bounded by \(F_{d_*}+H_*x_++b_+\). At the other points use the sum bound. The principal coordinates of \(Y''-1\) in rows \(d_*,\ldots,H_*\) are free on every base change. In testing the moving bound one multiplies by \(\psi=1-2(w/u^2)^q\), because the actual denominator is \(u^L\psi\) and \(u^L\) has order \(D\). The chosen matrix is the identity at augmentation modulo two, hence invertible in the finite augmented algebra. Its solution is given by the special row inverse \(\mathcal L_*\) acting on the square-zero coefficients, \[
 Y''-1=\sigma\sum_{\nu=1}^{s}\mathcal A_Y^\nu(\overline G_e),
 \qquad \mathcal A_Y(f)=\mathcal L_*(P_Y f).
\] This means the integral principal-part lift followed by the \(T\)-action on \(\sigma\). In terms containing \(\sigma\) the even error in \(\psi\) disappears. The non-signal term already has the true bound. The inverse does not increase the highest pole order. Each iteration adds at most \(D_Y\) to that order, and contributes at least one more augmentation variable of this single basic label. Terms of degree \(>s\) vanish. This includes the last multiplication by \(Y\), so the rows above \(H_*\) disappear, and each increment here satisfies the root equation. This checks every pole of the named word.

The \(b_+\)-reading is \(\sigma m_e\) for \(m_e\in T\). Its linear part has coefficient zero for a basic order below \(l'\) and one at \(l'\). Indeed the latter contributes only to the lowest selected row and the initial basis function there has odd reading. These triangular linear parts give a cotangent basis. As \(T\) is a finite truncated algebra they generate \(T\), and their squarefree monomials span it. Repetition realizes \(S_i\) times every such monomial. The formula \(K_1(\sigma)K_1(\sigma')=K_1(\sigma+\sigma')\) is an equality of root labels with the stated bound, since all cross products of increments vanish. It gives every sum in \(\mathcal M\). All solutions are first obtained in the integral universal basic algebra by unit matrices, and their defining equations hold there. Base change preserves the units and identities. Exactly one choice of private auxiliary labels accompanies every basic point on every test algebra. A named word with reduced bound specifies a further label uniquely because it is equal to the word. Equality can be checked off the relative Cartier divisors since their denominators remain nonzerodivisors after base change. Hence the arm is isomorphic as represented functor, with the basic marks, to the actual basic algebra \(A\).

\subsubsection{Fixed equations and one optional binary choice of bounds}\label{fixed-equations-and-one-optional-binary-choice-of-bounds}

One can use the same finite list of multiplicative word equations in every arm. Given a normalized reading \(K=1+\sigma G_1\) of bound \(Q_1\), introduce \(\widehat K\) and the named product \(W=K\widehat K\). For the on choice give \(\widehat K\) the bound \(Q_1\) and \(W\) the bound \(2(Q_1-b_+)\). The simple row at \(b_+\) forces \(\widehat K=K\), and then \(W=1\). For the off choice give \(\widehat K\) the low bound \(Q_1-b_+\) and \(W\) the bound \(2Q_1\). Then \(\widehat K=1\) uniquely and \(W=K\). Thus this change of two private bounds selects the reading or zero with all words fixed, without an additional binding to a short output root. Such a binding could kill \(4X_2\). These choices may change special pole degrees. No claim of varying only congruent lifts of a single special divisor is needed or made in this template.

For each output allocate all \(m2^t\) potential seed-monomial terms and use these binary choices. The common independent output has the fixed type \(Q_1\). Since for \(1+yG_1\) the highest two polar equations at \(b_+\) give \(y^2=2y=0\), the genuine common view and raw arm maps are \[
 C_0=A[y_1,\ldots,y_b]/(2y_\nu,y_\nu^2),\qquad
 \pi_f:C_0\twoheadrightarrow A,\quad
 \pi_f|_A=\mathrm{id},\quad y_\nu\longmapsto f_\nu,
 \quad f\in\mathcal M^{\times b}.
\] All maps agree modulo two, including the entire common basic algebra, hence induce identical local layer maps in every layer. The output width \(b\) is unrelated to the point \(b_+\).

\subsubsection{The marked category and exact integral joint diagrams}\label{the-marked-category-and-exact-integral-joint-diagrams}

The markable differences in this template are precisely \(\mathcal M\). For any nonempty family of raw tuples \(f_i\), choose \(i_0\) and put \(K=(f_{i,\nu}-f_{i_0,\nu}:i,\nu)_A\). The common basic labels identify all copies of \(A\). Equality of the output functions identifies their coefficients, because the simple leading coefficient is a unit. Consequently the actual joint algebra and complete common mark are \[
       (A/K,\quad f_{i_0}+K^{\times b}).
\] For all subfamilies at once the arrows are the actual further quotients, with the indicated common labels. All nonempty advances are computed by composing quotients. A zero anchor can be included to model an empty choice of additional arms.

Conversely every \(T\)-submodule \(K\subseteq\mathcal M\) is an \(A\)-ideal, and every tuple \(f\in\mathcal M^{\times b}\) modulo \(K^{\times b}\) is realized by the family anchored at \(f\) with difference columns any generators of \(K\). For two pairs \((K,f)\) and \((L,g)\) the unique marked arrow exists precisely when \(K\subseteq L,\ f-g\in L^{\times b}\). Their actual join uses \[
                  K+L+(f_\nu-g_\nu:\nu)_A
\] and mark \(f\) modulo that ideal. Using every tuple of \(\mathcal M^{\times b}\) as a raw arm and mapping each pair to its full coset gives a simultaneous model of every object and inclusion arrow. To realize an actual join one takes the union of presenting arms and then its induced coset. The minimum number of raw arms representing a pair is \[
             1+\left\lceil\mu_T(K)/b\right\rceil,\qquad
 \mu_T(K)=\dim_k K/\mathfrak m_T K ,
\] because each further tuple supplies at most \(b\) generators relative to the first, and a minimal generating list can be partitioned into such blocks.

At every \(j\ge1\) the pushout of the marked layer diagrams is \(J_j(A)\). The actual comparison kernel is \[
 I_j=\operatorname{im}\big(K\cap 2^jA\longrightarrow
                          2^jA/2^{j+1}A\big),
\] under multiplication by \(2^j\) identifying the additive layer with \(J_j(A)\). This is the exact filtered module on which the finite extension test acts. Given layer vectors, one may always choose at each step all sections satisfying linear equations for the action of \(T\), retaining every possible section until the complete diagram is tested. An unattainable leading vector outside the image of \(\mathcal M\cap2^jA\) is rejected immediately. No claim is made that the entire elementary two-torsion of every unrelated curve has this geometric description.

\subsubsection{All elementary signals in the two-layer main-label case and resource counts}\label{all-elementary-signals-in-the-two-layer-main-label-case-and-resource-counts}

If \(r=2,c=0\), then \(\mathcal M=E(A)\). Indeed the original main label has \(J_1(P)=k\langle a_1,v\rangle\) with \(v=[X_2]_1\) and \(J_2(P)=k\langle d\rangle\) with \(d=[X_2]_2\). This follows already from Appendix R. The first-layer basis has two roots and the indicated classes are independent by their nonzero cotangent classes and their different transitions. The elements \[
 S,\qquad SX_2,\qquad SX_1=4X_2
\] span three independent elementary signals. Their first-layer leading terms are \(a_1,a_1v,0\), and the last has second-layer leading term \(d\). The dimension of \(E(P)\) is \(\dim J_1(P)-1=3\), by cyclic decomposition. Hence \(PS=E(P)\). In any tensor product of such independent copies, each cyclic basis tensor contributing to \(E(A)\) has shortest finite length \(l\ge2\) among its nonconstant factors. Its elementary element is \(2^{l-1}\) times that tensor. On a factor of length \(l\), this is in \(E(P)=PS\). Therefore the tensor lies in the ideal generated by the corresponding \(S_i\). This proves the equality for all \(m\). Fixed short factors of height one can also be included if their separate top readings are added, and are omitted here.

In all heights the label \(Y'\) has bound of degree \(G+\delta\). A transfer label has degree \(G+1\). A multiplication auxiliary has degree \(G-D_Y+H_*\le G+sD\). The basic bound has degree at most \(2(D+\delta)\). Every named product has at most three factors, and its imposed divisor is no larger than the sum of their bounds. Thus an explicit maximum individual label degree is \[
             \boxed{3\max\{2(D+\delta),G+sD+\delta\}} .
\] An upper bound for the number of labels per arm, counting the basic and public labels, is \[
           \boxed{m+c+b+b\,m\,2^t(7+6t)} .
\] One potential term uses at most four labels for seed and normalized transfer, six per multiplier (two transfers and their words, multiplier auxiliary and its word), two for the binary switch and one for summation in a binary tree. The final output can be assigned a further independent public label as counted above. The total pole degree is bounded by multiplying these two displayed quantities. No optimality is claimed.

\subsubsection{Effective degree rule for the inherited cover}\label{effective-degree-rule-for-the-inherited-cover}

Here is a finite choice of \(G\) depending only on \(r\), with generous bounds. Follow Appendix R, writing \(K_C=(\omega)\) as there.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Choose \(B_0\) with \(2M2^{-B_0}<1/8\). For each \(e=1,\ldots,D+1\), let \(c_0\) be the total degree of the union of \(x,b,y,\ell\), all points of degree at most \(B_0\), and the previously chosen \(P_i,L_i\). It is bounded by \[
   3+\delta+\sum_{a=1}^{B_0}aM(2^a+1)+\sum_{i<e}(\deg P_i+\deg L_i).
  \] Choose an integer \(h>\max(c_0,4g,B_0)\), with \(d_-=h+e-1-(2g-2)\), increasing \(h\) until \[
   d_- -c_0>2g-2,\quad
   2M\,2^{c_0+g}\!\!\sum_{\substack{a\ge1\\2a\ge d_- -c_0-2g+2}}\!\!2^{-a}<1/8,\quad
   2^{\max(0,e-2g+2)-d_-+c_0+g-1}<1/8 .
  \] Take any closed point \(P_e\) above an irreducible degree-\(h\) place of the \(u\)-line. Its degree is between \(h\) and \(Mh\).
\item
  Put \(D'=P_e+(e-1)x-K_C\). Prescribe nonzero fibre values of \(\mathcal O(D')\) at the points counted in \(c_0\), including \(p_e(b)=1\) and \(p_1(\ell)=(\omega/d\nu)(\ell)/\lambda\), as in Appendix R. Riemann--Roch gives the affine interpolation space of dimension \(\deg D'-c_0-g+1\). Outside the prescribed points, a double zero at degree \(a\) has probability \(2^{-2a}\) if \(2a<\deg D'-c_0-2g+2\), by the same argument. In the remaining range the bound is \(2^{-2a+c_0+g}\) when \(2a\le\deg D'\), using \(h^0(D'-2P)\le\deg D'-2a+1\). For \(2a>\deg D'\) a nonzero section has no such zero. Count at most \(M(2^a+1)\) points of degree \(a\) via the map to the line. The first range has total probability below \(1/8\). In the second range the same follows by the displayed geometric tail. The probability of vanishing at \(P_e\) itself is bounded by the third displayed quantity. Thus there is a section \(p_e\) such that \(L_e=\operatorname{div}(p_e)+D'\) is reduced, has support disjoint from earlier data and \(P_e\), and has degree at most \(Mh+e-1-(2g-2)\).
\item
  Let \(\mathcal B'=\sum_eL_e\), and put \(c_*=\deg\mathcal B'+D+2+2+\delta+\sum_e\deg P_e\). Take a closed point \(P_\infty\) over a degree-\(h'\) place with \(h'>\max(c_*+2g,D+\delta)\). Then \(\mathcal B_0=\mathcal B'+P_\infty\) has degree at most \(\deg\mathcal B'+Mh'\). The prescriptions for \(f_*\) in Appendix R, including nonzero simple principal parts on \(\mathcal B'\), jets of length \(D+2\) at \(x\), zero values at \(b,y,\ell\), and values \((v_e^*)^2+v_e^*\) at \(P_e\), have total length \(c_*\). They are jointly interpolable in \(\mathcal O(\mathcal B_0)\). The affine dimension exceeds \(h^0(\mathcal B')\), so a pole at the extra point can be required. The choices of \(v_e^*\) exist by the trace construction (R.22) in Appendix R, since \(\deg P_e>4g-4\).
\end{enumerate}

The cover is \(z'^2+z'=\widehat f_*\), where \(\widehat f_*\) lifts \(f_*\) to the corresponding étale horizontal divisor. At its simple poles, with parameter \(v\), the integral chart \(\zeta=vz'\) has equation \(\zeta^2+v\zeta=v^2\widehat f_*\) and is smooth on the special fibre by the simple zero on the right. Elsewhere the derivative in \(z'\) on the special fibre is one. The charts give a finite flat cover with direct image \(\mathcal O_C\oplus\mathcal O_C(-\mathcal B_0)\), geometrically integral fibres by local Eisenstein, and \[
 G=2g-1+\deg\mathcal B_0\le 2g-1+\deg\mathcal B'+Mh'.
\] The strict inequality \(\deg\mathcal B_0>D+\delta\) gives negative special degree for the second summand after twisting by each basic bound. Its free two-term cohomology differential is split injective over \(R\) by injectivity modulo two. Hence this summand has no sections after any base change, proving the required unchanged basic labels. The divisors \(F_e=P_e^++R_{\mathcal B_0-L_e}\) and the two vanishing statements in Section C.1.1 are exactly Appendix R (R.21), with its nondegenerate pairing (R.22) and its specified split branches. Thus the degree rule keeps the trace and principal-part gates of that construction.

\section{The genuine complete two-layer source}\label{the-genuine-complete-two-layer-source}

\subsection{Genuine complete two-layer source}\label{genuine-complete-two-layer-source}

Use the moving source of Appendix R at \(r=2\). Its main curve before the single auxiliary cover is \[
 C_0:\quad w^3=u^{10}+u^6+u,\quad
 \mathcal D=(u^4-2w^2)_x+\ell,\quad x=(0,0).
\] The horizontal part at \(x\), the degree-two point \(\ell\) from (R.14), the base point over \(y=\infty\) and the one covering curve \(X\to C_0\) are exactly those of that proof. All basic labels below have bound \(\pi^*\mathcal D\). No fresh curve is used when their number varies.

For one label write its actual marked algebra as \(A^{(1)}\). Equations (R.13), (R.15), (R.19), (R.20) yield \[
 8N^{(1)}=0,\quad S_1^{(1)}=k\langle a,d'\rangle,\quad S_2^{(1)}=k\langle d\rangle,
 \quad a=[X]_1,\quad d'=[Y]_1,\quad d=[Y]_2,
\] \begin{equation*}
 4X=0,\qquad X^2=2Y,\qquad 4Y\ne0,\qquad S_{\rm read}=2X. \tag{P7}
\end{equation*} Here \(k\langle t_i\rangle\) denotes the commutative polynomial algebra modulo the individual squares. At \(l=2\) the inequality \(10i<3j\) with \(1\le j\le2\) leaves only \(i=0\). Thus the first-layer cotangent dimension is exactly two. The two classes in (P7) are independent by their different transition images and the nonzero first cotangent class in the source proof. By the full first-layer truncatedness in (R.13) and (R.15), the dimension of \(S_1^{(1)}\) is four. The two independent cotangent generators generate it, and every augmentation element squares to zero. The resulting surjection from the four-dimensional truncated polynomial algebra is therefore an isomorphism. In particular \(\pi_1(a)=0\) and \(\pi_1(d')=d\).

Now \(E^{(1)}\) is three-dimensional by (P2). The three elements \(2X,\ 2XY,\ 4Y=(2X)X\) belong to \(E^{(1)}\). Their initial terms are \(a,ad'\) in height one and \(d\) in height two. They form a basis, giving \(E^{(1)}=A^{(1)}(2X)\).

For \(n\ge1\) take \(n\) independent copies of the main label on the same curve. Then \(A_n=(A^{(1)})^{\otimes_R n}\) with all labelled copies independent, and \begin{equation*}
 \begin{gathered}S=J_1(A_n)=k\langle a_1,\ldots,a_n,d_1,\ldots,d_n\rangle,\quad
 T=J_2(A_n)=k\langle d_1,\ldots,d_n\rangle,\\
 \pi(a_i)=0,\quad \pi(d_i)=d_i.\end{gathered}\tag{P8}
\end{equation*} The symbol \(d_i\) in \(S\) denotes \([Y_i]_1\), and the same letter in \(T\) denotes its prescribed image. Put \(U=(a_1,\ldots,a_n)\subset S\) and \(V=\mathfrak m_T\). Every squarefree monomial \(a^B d^D\) with \(B\ne\varnothing\) in \(U\) has the height-one lift \(2X^B Y^D\in E\). Every nonempty \(d^D\) in \(V\) has height-two lift \(4Y^D\). These form a basis of \(E\) by (P2), and each is a multiple of some \(2X_i\), using \((2X_i)X_i=4Y_i\). Thus \begin{equation*}
 E=\sum_i A_n(2X_i),\qquad \dim E=4^n-1. \tag{P9}
\end{equation*} The tensor over \(R\) is for genuinely independent labels. Formula (P4) in Appendix B uses the actual common algebra and does not assume independence over \(C\).

The source proof supplies \(2X_i\) as the simple-pole readout (R.19) from each basic label using its own private auxiliaries, with the same covering curve and allowed low bounds (R.21). Its verified multiplication procedure (R.23) multiplies a readout in \(E\) by any generator of the first-layer algebra of any selected basic label, including the one used to create the readout. Applying different labels successively and adding signals therefore gives every element of (P9). In the addition, solved increments have coefficients in \(E\), so cross terms vanish. A last transfer by regularity at \(b_+\) gives the common output \(1+\sigma G_1\). The one-dimensional normalized section space for \(F_1+x_++b_+\) has a simple pole at \(b_+\) with unit coefficient. Hence an arbitrary independent output \(1+yG_1\) has actual equations \(y^2=2y=0\), read from the double and simple pole rows. All transfers are over arbitrary test rings by the unit-row calculations (R.19), (R.21), (R.23). No binding by a short label is needed because the readout is reported directly. The complete set of readings in (P9) requires no additional short-root binding; imposing one could destroy a higher layer. The present template may choose different private words for different tuple entries. A fixed collection of words with only moving-bound switches is a separate requirement.

One conservative resource count follows directly from the notation of Appendix R. Set \(D=12,\ s_1=2\). Then \(1\le e\le12,\ d_*=13,\ H_*=e+2D\le36\). The genus \(g_X\) of the covering curve is fixed. Each basic label has degree \(2(12+2)=28\), the seed auxiliary has degree at most \(g_X+2\), the transfer type has degree \(g_X+1\), and the long multiplication label has degree \(\deg F_{13}+H_*+1\le g_X+24\). A multiplier uses at most three bounds, with sum at most \(2g_X+53\). The conservative uniform degree \(3(g_X+28)\) suffices for all actual labels by implementing arbitrary sums through binary transfer or direct word equalities on the reported \(G_1\)-type labels. In particular this bound is independent of \(n,b\) and the number of arms. With the triangular multiplier coordinates from (R.23), the ring \(S\) is generated by \(2n\) square-zero elements. Expanding one multiplier polynomial per input \(2X_i\) takes at most \(n4^n\) monomials of length at most \(2n\) per output, with a bounded number of operations per multiplication, transfer and addition. This gives \(O(b n^2 4^n)\) labels per arm, without optimizing the count.

\section{Carry criterion and sharp two-layer capacity}\label{carry-criterion-and-sharp-two-layer-capacity}

\subsection{Exact carry criterion, fibre counts and sharp width}\label{exact-carry-criterion-fibre-counts-and-sharp-width}

Use the actual source and notation of (P7)--(P9). Identify \(E=U\oplus V\) as a vector space by the monomial lifts there. The \(S\)-action is \begin{equation*}
 r(l,h)=\left(rl,\ \pi(r)h+
       \sum_{i=1}^{n} d_i\,\partial_i^0(r)\partial_i^0(l)\right),
 \qquad
 \partial_i^0(f)=
 \left.\frac{\partial f}{\partial a_i}\right|_{a_1=\cdots=a_n=0}.
 \tag{P10}
\end{equation*} Indeed \(d_i\) acts diagonally. A repeated \(Y_i\) in a height-one lift produces \(2X^B Y_i^2\) times the other factors, zero since \(Y_i^2\in2A_n+A_n[2]\) and \(4X^B=0\). Only one repeated \(X_i\), with all other \(X\)-factors absent, can leave a carry into the high part. It replaces \(2X_i^2\) by \(4Y_i\). Any extra \(X\)-factor is killed by 4, and any repetition among high \(Y\)-variables is killed by \(8N=0\) and \(Y_i^2\in2N+A_n[2]\). This proves (P10), including nonhomogeneous polynomials.

Let prescribed quotient ideals be \(L\triangleleft S\) and \(H\triangleleft T\). A quotient from raw marked arms (P3) on this source has these comparison kernels if and only if \[
 L\subset U,\qquad H\subset V,
\] and there exists a \(T\)-linear map \(t:L\to V/H\) satisfying \begin{equation*}
 \boxed{\quad t(a_i l)=d_i\partial_i^0(l)\pmod H
   \quad (1\le i\le n,\ l\in L).\quad} \tag{P11}
\end{equation*} In that event every distinct integral kernel is \begin{equation*}
 K_t=\{(l,h)\in U\oplus V:l\in L,\ h\bmod H=t(l)\}. \tag{P12}
\end{equation*} Project \(K\subset E\) onto \(U\). Its image is \(L\) by (P1), and its high intersection is \(H\). The resulting graph modulo \(H\) gives exactly one linear map \(t\). Stability under the \(d_i\) makes the map \(T\)-linear. Stability under the \(a_i\) is exactly (P11). Conversely those generators generate all of \(S\), so (P11) suffices for (P12) to be an \(S\)-submodule. Equations (P3)--(P5) and (P9) provide the actual curve realization and its arm count.

Equivalently, pull back \(0\to V\to E\to U\to0\) to \(L\) and push it out by \(V\to V/H\). Its class in \(\operatorname{Ext}^1_S(L,V/H)\) must vanish. The splitting equations (P11) test this class. If one solution exists the solutions form a torsor under \[
 \operatorname{Hom}_S(L,V/H)=
 \operatorname{Hom}_T(L/UL,V/H).
\] Consequently the exact kernel count is zero or \(2^{\dim_k\operatorname{Hom}_T(L/UL,V/H)}\), and each kernel has \(2^{b(4^n-1-\dim L-\dim H)}\) distinct integral output markings. With a prescribed marking, (P6) tests lifting to raw arms. With a selected vector-space section of \(U/L\), a marking in \(E/K_t\) has unique coordinates in \((U/L)\oplus(V/H)\) after reducing by (P12). Its high coordinate depends on the section and on \(t\). It is not canonically an independent layer marking.

For monomial \(L\) the criterion simplifies to \begin{equation*}
 \boxed{d_i d^D\in H\quad\text{whenever }a_i d^D\in L.}\tag{P13}
\end{equation*} Indeed for such a monomial \(l\), \(a_i l=0\), so (P11) forces (P13). All other basis monomials have zero derivative in that coordinate. Hence \(t=0\) suffices when (P13) holds. For arbitrary \(L\), requiring the full coordinatewise derivative image in \(H\) is only sufficient and can be too strong. Take \(n=2\), \(L=(a_1+a_2)\), \(H=(d_1+d_2)\). Then \(t(a_1+a_2)=0\), \(t(a_1a_2)=d_1\bmod H\), extended \(T\)-linearly, satisfies (P11). Both individual derivative outputs are nonzero modulo \(H\).

Take \(n=1\), \(L=(a)\), \(H=0\). The quotient maps commute with the transition because \(\pi L=0\), and neutral output markings commute. The raw pair with difference \(2X\) realizes \(L\) at level one and the equal pair realizes \(H\) at level two, on the identical curve and source. But (P11) forces \(0=t(a^2)=d\), a contradiction. More strongly, for any augmented quotient \(A\to B\) carrying the same integral marks and satisfying the first-layer request, \(2X\in4B\) forces \(2X^2=0\) by \(4X=0\), giving \(4Y=0\). Its second layer must kill \(d\). This argument does not presuppose that the unknown kernel is contained in \(E\). The failure already holds for any quotient preserving these marks.

There is a second test at \(n=2\). For \(L=(a_1d_2)\), \(H=0\), every low element has no linear part and its divided square in the high layer is zero, yet \(t(a_1^2d_2)=d_1d_2\ne0\) is impossible. This uses a mixed product with a fixed annihilating multiplier. The divided-square check by itself does not distinguish all primary obstructions.

\subsubsection{Sharp width}\label{sharp-width}

For a nonzero finite \(S\)-module \(M\) put \(\delta(M)=\max_{K\le M}\mu_S(K)\). For the module (P9), \begin{equation*}
 \boxed{\delta(E)=\binom{2n}{n}-1+\binom{n}{\lfloor n/2\rfloor}.}\tag{P14}
\end{equation*} For the upper bound use \(0\to H\to K\to L\to0\), with \(H\subset V\) and \(L\subset U\). A generating set of \(H\) and lifts of generators of \(L\) generate \(K\). The \(T\)-ideal \(H\) needs at most \(\binom{n}{\lfloor n/2\rfloor}\) generators. For \(L\) take an initial monomial ideal. Its minimal monomials form an antichain in the Boolean lattice of \(2n\) variables that misses the middle monomial \(d_1\cdots d_n\), since all monomials have an \(a\)-factor. An antichain of size \(\binom{2n}n\) would have to consist of the entire middle level. Count each set on the maximal chains through it. Dividing by \((2n)!\) gives \(\sum_B 1/\binom{2n}{|B|}\le1\), with strict excess over one at that size unless all sizes equal \(n\). This proves the improvement by one. The initial-ideal comparison follows from \(\mathrm{in}(\mathfrak m_1L)\supset\mathfrak m_1\mathrm{in}(L)\) in the squarefree monomial box and preservation of dimension. The same reasoning on \(n\) variables gives the bound for \(H\).

For \(n\ge2\) put \(L=U\cap\mathfrak m_1^n\), \(H=\mathfrak m_T^{\lceil n/2\rceil}\) and choose \(t=0\). Every extra term of (P10) belongs to \(\mathfrak m_T^n\subset\mathfrak m_TH\). Then \(\mathfrak m_1K=\mathfrak m_1L\oplus\mathfrak m_TH\) under the vector splitting. Indeed multiplication of the high submodule already supplies all of \(\mathfrak m_TH\), so the possible cross contributions may be subtracted. Thus the lower bound is the number of degree-\(n\) monomials other than the missing one, plus the middle binomial count on \(n\) variables. For \(n=1\) choose \(L=(ad)\), \(H=(d)\), \(t=0\). Its graph (P12) is two-dimensional and killed by the maximal ideal. This proves (P14) for all \(n\).

As in \cite{LLMarked}, the sharp Helly number of the cosets (P3) at every width \(b\ge1\) is \(\delta(E)+1\). A deletion-minimal empty family of size \(s\) gives \(s-1\) irredundant generators by choosing a witness with each one constraint omitted, subtracting the last witness, and taking one coordinate distinguishing each of the other constraints. Conversely a submodule \(K\) attaining \(\delta\) has \(\delta\) coordinate hyperplanes in \(K/\mathfrak m_1K\), and one sum-of-coordinates affine hyperplane equal to one. Pull back to \(K\) and use the first coordinate for the translate. All these cosets are actual by (P9) and their proper deletion witnesses are actual raw arms. The same \(\delta(E)\) is the worst minimal number of generators for an anchored construction, and (P5) gives the exact worst minimal arm count.

\section{Two separate lifting obstructions}\label{two-separate-lifting-obstructions}

\subsection{Two distinct obstructions to an integral joint quotient}\label{two-distinct-obstructions-to-an-integral-joint-quotient}

The underlying one-label chain and its geometric readings are established in Appendix R. We treat unrestricted ideals in the specified module of output values, rather than restricting them to a given column family.

\subsubsection{The fixed geometric source}\label{the-fixed-geometric-source}

Use the main moving label at height two and the single auxiliary double cover constructed in Appendix R. Only (R.19) and (R.23) are needed as readout operations. Additional binding operations and short labels are unnecessary here. Write \(R_0=\mathbf Z_2,\ k=\mathbf F_2\). For each of \(n\ge1\) independent copies of the main label there are elements \(X_i,D_i\) in the augmentation ideal of its actual integral coordinate algebra, with \[
 4X_i=0,\qquad X_i^2=2D_i,\qquad 8D_i=0 .
\] Its first layer is a truncated polynomial ring on the two variables \([X_i]_1,[D_i]_1\), and its second layer has the one generator \([D_i]_2\). To check the first statement about generators, the first-layer normalized basis in (R.13) at \(q=2,M=3,N=10\) consists of \(u^{-1},u^{-2}\). The first element in (R.19) maps to zero at height two and has nonzero linear term at height one. The second maps to the nonzero cotangent generator of height two by (R.20). The two first-layer classes are therefore independent modulo the square of the maximal ideal. The dimension is four and all augmentation elements have square zero, which identifies the ring.

All \(n\) labels are on the \textbf{same} pointed curve over \(R_0\), with the same main pole bound, independently variable as functions. The algebra \(A\) representing their simultaneous functor is the tensor product over \(R_0\) because the labelled functions are independent. Cyclic summands tensor with length equal to the shorter of the two lengths. Consequently \(8N_A=0\) and \[
 R=J_1(A)=k[a_1,\ldots,a_n,d_1,\ldots,d_n]/(a_i^2,d_i^2),\qquad
 T=J_2(A)=k[d_1,\ldots,d_n]/(d_i^2).
\] We use \(a_i=[X_i]_1\) and \(d_i=[D_i]_1\) or its image \([D_i]_2\) as determined by the layer. The transition \(\tau:R\to T\) has kernel \(B=(a_i)\). Write \(T\hookrightarrow R\) for the section given by these \(d_i\). This section concerns characteristic two only.

The actual common view consists of these same basic labels and \(b\) independent short output labels \(1+y_\nu G_1\) of bound \(F_1+x_++b_+\) in (R.21). The independent output has equations \(2y_\nu=y_\nu^2=0\) by reading its order-two and order-one poles at \(x_+\). Define \[
 E=2N_A\cap A[2].
\] It is a square-zero ideal acted on by \(R\). In particular \(A[2]\) kills \(2N_A\) and \(2A\) kills \(E\). The map \[
 w:\mathfrak m_T\longrightarrow E,\qquad h\longmapsto 4\widehat h
\] is an injection with image \(4N_A\). All lifts of positive classes are taken in the augmentation ideal. A second map \(\gamma:E\to B\), \(2z\mapsto[z]_1\), gives an exact sequence of \(R\)-modules \begin{equation*}
 0\longrightarrow \mathfrak m_T\ \xrightarrow{w}\ E\
 \xrightarrow{\gamma}\ B\longrightarrow 0.                    \tag{F.1}
\end{equation*} Indeed \(4z=0\) gives \([z]_2=0\), and every class in \(B\) has a representative killed by four. The kernel is \(4N_A\) by direct calculation. On the kernel the action is through \(\tau\).

The signals \(S_i=2X_i\) generate \textbf{all} \(E\) as an ideal. Their low classes generate \(B\) and \(S_iX_i=4D_i=w(d_i)\) generate the whole kernel. The published framework of normalized roots and the geometric construction in Appendix R give every tuple \(e\in E^{\times b}\) by an actual right arm reporting \(y_\nu=e_\nu\). More precisely, (R.19) gives the signals \(S_i\), (R.21) transfers any existing signal to an independent short output, and (R.23) gives multiplication by a generating family of the first-layer algebra of each single label. It can be applied repeatedly, including across labels and to the same label. Losing higher principal parts is excluded in the proof of (R.23). The product of two short signal labels adds their coefficients since \(E^2=0\). The neutral output can be prescribed by equality with the constant-one word. All private auxiliaries are uniquely solved on every coefficient algebra, including nonflat ones. Thus each arm really is \(A\) with its basic marking. Equations can vary with the chosen output circuit. No claim of an exclusively moving-pole switch for the entire tuple set is required.

An anchored tuple of such arms gives the actual joint algebra \(A/K\) for the ideal generated by all reported coordinates. The unanchored version uses the coordinate differences from a chosen arm. Conversely every ideal \(K\subseteq E\) is achieved by this geometry. Passing to any individual layer before taking the joint leaves \(J_j(A)\), since the arms are surjective and identical modulo two. This is a common marked geometric source, not a pair of unrelated realizations.

\subsubsection{An exact two-step criterion and the full fibre of lifts}\label{an-exact-two-step-criterion-and-the-full-fibre-of-lifts}

Specify an ideal \(I\subseteq B\) on the first layer and an ideal \(H\subseteq\mathfrak m_T\) on the second. Let \(M=\mathfrak m_T/H\). Write any \(y\in B\) uniquely as \[
 y=\sum_{\emptyset\ne S\subseteq[n]}a_S y_S(d),\qquad
 a_S=\prod_{i\in S}a_i,\qquad y_i=y_{\{i\}}\in T .
\] Use the \(T\)-linear splitting of vector spaces and \(T\)-modules \[
 s(y)=\sum_S 2\prod_{i\in S}X_i\,\widehat y_S(D)\quad\in E .
\] Here \(\widehat y_S(D)\) is the squarefree polynomial in the \(D_i\) with coefficients zero or one. Terms with an extra factor two vanish and \(D_i^2\in2A\), proving \(T\)-linearity. This is generally not \(R\)-linear. If \(\alpha\in B\), the defect is \begin{equation*}
 \alpha\,s(y)=s(\alpha y)+w\big(\beta(\alpha,y)\big),\qquad
 \beta(\alpha,y)=\sum_i d_i\alpha_i y_i.                    \tag{F.2}
\end{equation*} In a product of two squarefree \(a\)-monomials a repeated \(X_i\) produces \(4D_i\). With any other \(X_j\) the term then vanishes by \(4X_j=0\), and two repetitions give a multiple of eight in the augmentation ideal. The surviving exceptional case is the same singleton \(i\) on both sides. This proves (F.2) on a basis, hence in general.

Both multiplication and \(\beta\) factor through \(B\otimes_R I\), with \(\beta\) taking values in \(\mathfrak m_T\) via \(\tau\). Indeed \((r\alpha)_i=\tau(r)\alpha_i\) and \((ry)_i=\tau(r)y_i\) for \(\alpha,y\in B\). Write \(\overline\beta\) for its reduction to \(M\) and \(\mu:B\otimes_R I\twoheadrightarrow BI\) for ordinary multiplication.

\textbf{Theorem.} There is an actual anchored joint quotient of the common geometric source with the two prescribed ideals precisely when both of the following tests pass.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\overline\beta(\ker\mu)=0\). Thus (F.2) defines a \(T\)-linear map \(\delta:BI\to M\) with \(\delta(\alpha y)=\overline\beta(\alpha,y)\).
\item
  \(\delta\) lies in the image of the restriction \[
   \operatorname{Hom}_T(I,M)\longrightarrow\operatorname{Hom}_T(BI,M).
  \]
\end{enumerate}

Equivalently one solves the single finite binary linear system in \(\phi\in\operatorname{Hom}_T(I,M)\) \begin{equation*}
 \phi(a_i y)=d_i y_i\bmod H \qquad(i=1,\ldots,n,\ y\in I).   \tag{F.3}
\end{equation*} It suffices to test (F.3) on a \(k\)-basis of \(I\). For arbitrary \(\alpha\), components with at least two \(a\)'s give zero on the right and on the left by iterating (F.3). When solvable, the set of possible \textbf{integral kernels} \(K\subseteq E\) is an affine space over \(\operatorname{Hom}_T(I/BI,M)\). Its size is exactly \[
 2^{\dim_k \operatorname{Hom}_T(I/BI,M)} .
\]

\textbf{Proof.} For an ideal \(K\subseteq E\), formation of the first and second comparison kernels gives \(\gamma(K)\) and \(w^{-1}(K\cap4N_A)\). This follows by the additive identification \(J_j(A)\simeq2^jA/2^{j+1}A\) and the quotient identity \[
 \ker(J_j(A)\to J_j(A/K))
 \ \simeq\ (K\cap2^j A)/(K\cap2^{j+1} A)
\] inside the indicated graded piece. The image of \(K\) in \(E/w(H)\) must be a graph over \(I\), uniquely specified by \(s(y)+w(\phi(y))\) modulo \(w(H)\). It is stable under \(T\) exactly when \(\phi\) is \(T\)-linear. The action of \(B\) on \(w(M)\) is zero. Thus (F.2) makes the graph stable under \(B\) exactly when (F.3) holds. This proves the two necessity and sufficiency statements, the parametrization and the count. The preceding geometric realization of \(E\) produces the quotient and the given markings.

The necessity extends to \textbf{any} augmented integral quotient of this fixed \(A\) having first-layer kernel \(I\subseteq B\), even if one did not assume \(K\subseteq E\). Replace its kernel by \(K\cap2N_A\), preserving both positive-layer kernels. For \(2z\) in this intersection the first-layer kernel contains \([z]_1\in B\), so \(4z\in8A\cap N_A=0\). The replacement is already inside \(E\). The counting assertion concerns the kernels inside \(E\), with the mod-two basic algebra retained. It need not count all integral kernels having an additional special-fibre loss.

\subsubsection{An obstruction that passes every short-multiplier relation}\label{an-obstruction-that-passes-every-short-multiplier-relation}

Take three independent main labels as in Section F.1.1. In \(R,T\) choose \[
 y=a_1d_2+a_2d_3,\qquad v=a_1a_2,\qquad
 I=(y,v),\qquad H=(d_1d_2d_3).
\] The transition sends \(I\) to zero. The divided-square operation \(\Theta_1([Z]_1)=[Z^2/2]_2\) vanishes on the whole \(I\). Indeed products of two augmentation elements have divided square zero and the additive correction on summing two classes is the product of their transitions. Both displayed generators, and all their multiples, have transition zero and are sums of such products.

The first obstruction test also passes. Any relation in \(B\otimes_R I\) can be represented using the two \(R\)-generators as \(\alpha\otimes y+\alpha'\otimes v\) with \(\alpha,\alpha'\in B\). The coefficient of \(a_1a_2\) in the zero product requires \[
 d_3\alpha_1+d_2\alpha_2=0.
\] Reducing modulo \(d_2\), the annihilator of \(d_3\) in the remaining square-zero polynomial ring is \((d_3)\). Thus \(\alpha_1\in(d_2,d_3)\), and likewise \(\alpha_2\in(d_2,d_3)\). The forced upper correction is \[
 d_1d_2\alpha_1+d_2d_3\alpha_2\in(d_1d_2d_3)=H
\] and \(\beta(\alpha',v)=0\). This proves the test for every relation, not just on a sample.

The second test fails. The equality \(a_1 y=d_3v\) forces \[
 d_3\phi(v)=d_1d_2\bmod H,
\] which has no solution even in \(T/H\), because \(d_1d_2\notin(d_3)+H\). This contradiction comes from the requirement to use the same integral lift of \(v\) for the entire low ideal.

For a direct integral verification, a quotient with the prescribed low ideal must admit kernel representatives \[
 L=2X_1D_2+2X_2D_3+4t,\qquad
 V=2X_1X_2+4u .
\] Here \(t,u\in N_A\). Then \[
 X_1L-D_3V=4D_1D_2-4D_3u
\] lies in the top intersection. Its class modulo \(H\) cannot vanish. This proof uses the full original multiplication and rules out every marked quotient of the fixed \(A\).

\textbf{Individual geometric realizability.} With two output slots over this very same source, the neutral arm and the arm reporting \((S_1D_2+S_2D_3,S_1X_2)\) give exactly \(I\) at the first layer. The neutral arm and the arm reporting \((S_1X_1D_2D_3,0)\) give exactly \(H\) at the second, since \(S_1X_1D_2D_3=4D_1D_2D_3\). Both are bounded-word constructions from the same main labels by (R.19), (R.21) and (R.23). The common source and the map from the neutral arm are fixed. The varying arm has the same integral algebra and the same layer maps in both cases. The specified joint diagrams on the two layers commute with transition and multiplication, yet cannot be lifted together.

There is also a simpler separation. For two labels let \(I=(a_1d_2),H=0\). Every divided square on \(I\) vanishes. The single relation \(a_1(a_1d_2)=0\) forces \(d_1d_2=0\) by (F.2), contradicting \(H=0\). Appendix G realizes this simpler case with explicit small pole bounds on a genus-nine curve without the auxiliary cover.

\subsubsection{Joint diagrams within this model}\label{joint-diagrams-within-this-model}

For each requested node \(j\), let \((I_j,H_j)\) be the two ideals. Its integral kernels are the solutions \(\phi_j\) of (F.3) in the corresponding target \(M_j\). Inclusions \(K_j\subseteq K_l\) are exactly the component inclusions together with \[
 \phi_j|_{I_j}\equiv\phi_l|_{I_j}\pmod{H_l}.
\] In particular a finite diagram of prescribed quotient arrows on this fixed source is decided by one simultaneous binary linear system. All nodes are realized on one curve, using neutral arms and output tuples for generating sets. A prescribed join requires more than these arrow conditions. For \(K_\ast=\sum_j K_j\), the first ideal is \(\sum I_j\) and the top ideal is \[
 H_\ast=\sum_j H_j+
 \left\{\sum_j \widetilde\phi_j(y_j): y_j\in I_j,\ \sum_j y_j=0\right\}.
\] The expression on the right is understood modulo \(\sum H_j\), so choices of lifts have no effect. It follows by summing elements of the graphs and using additivity of \(s\). Thus an explicitly prescribed top ideal at a join amounts to equality of this image with the requested residual subspace. Containment gives linear equations, while surjectivity is an additional rank requirement. Counting lift spaces by a single power of two without checking the rank requirement would be unjustified.

If integral output offsets are specified they must themselves satisfy the marked congruences, not just their images on \(J_1,J_2\). In the present model, a node with kernel \(K_j\) and offset tuple \(e_j\in E^{\times b}\) receives the outputs from \(C\) via their classes modulo \(K_j\). A prescribed arrow additionally requires \(e_j-e_l\in K_l^{\times b}\). For each unanchored join add all coordinate difference generators from one chosen reference tuple before computing the above sum of kernels. The anchored counterexample in Section F.1.3 requires no offset ambiguity.

\subsubsection{Attribution and limitations}\label{attribution-and-limitations}

The two-step test evaluates a module splitting problem in this particular geometric source. We use the classical homological language of extensions and restrictions \cite{StacksExt}. The result is the separation of the tests and their occurrence on the same pointed curve. It does not assert a classification for unrestricted replacements of the marked basic source by unrelated algebras, or for arbitrary integral kernels outside the stated class.

\section{The explicit genus-nine quotient obstruction}\label{the-explicit-genus-nine-quotient-obstruction}

\subsection{A two-layer joint obstruction on the genus-nine main curve}\label{a-two-layer-joint-obstruction-on-the-genus-nine-main-curve}

The moving main label specializes Appendix R, (R.12)--(R.20), to height two. We give a short moment proof at that height and construct the example directly on the base curve, without the later auxiliary cover or additional binding operations. The fixed-bound theorem, moving upper bound, and congruence for nonspecial divisors are from \cite[Theorem 1.1, Corollary 1.3 and Lemma 7.2]{LLRoots}.

\subsubsection{Statement}\label{statement}

There is a smooth proper geometrically integral-fibre curve of genus nine over \(\mathbf Z_2\), with one common geometric view and three marked arms (one anchor and two choices of right arm), giving a pair of specified joint comparison ideals \[
 I_1=(a\delta),\qquad I_2=0
\] in \[
 J_1(A)=k[a,d',z,\delta]/(a^2,(d')^2,z^2,\delta^2),\qquad
 J_2(A)=k[d,\delta]/(d^2,\delta^2),\quad k=\mathbf F_2.
\] The transition kills \(a,z\) and sends \(d'\) to \(d\), \(\delta\) to itself. Each layer is individually realized on that one source. All arms have the very same integral algebra \(A\) and their maps agree modulo two. The specified diagrams commute with the adjacent transition and the layer products. Even the natural divided square \(\Theta_1\) sends the entire prescribed first ideal to zero, as required by the prescribed second ideal.

There is no common lift by \textbf{any} quotient of this marked \(A\), even an abstract augmented quotient without a geometric requirement. The actual individual witnesses have maximum pole degree at most 27 per label or named bounded product. This is an upper bound, with no claim of optimality.

\subsubsection{The curve and the main label}\label{the-curve-and-the-main-label}

Write \(R_0=\mathbf Z_2\). Take \[
 C:\ w^3=u^{10}+u^6+u,\qquad x=(0,0),\quad y=\infty,
 \qquad T_0=u^{-1},\quad \rho=w/u^2.
\] The base point is \(y\). The affine chart is smooth in characteristic two by the derivative with respect to \(u\). For the infinity chart set \(v=1/u,\ h=1+v^4+v^9,\ \xi=w^2/u^7\). Then \(\xi^3=vh^2\) and \(w\) is recovered off \(v=0\) where \(h\) is a unit. This gives a finite flat covering of the projective line with a single smooth point over infinity. Properness and smoothness of the special fibre give relative smoothness, and the simple zero at \(u=0\) gives geometric integrality on both fibres by Eisenstein. The orders of \(u,w\) at \(y\) are \(-3,-10\), and their orders at \(x\) are \(3,1\). In characteristic two the differential \(\omega=du/w^2\) is regular and nonzero on the affine curve, including the ramification points by \(du=w^2dw\). Its divisor is \(16y\). In particular the genus is nine, and its regular differentials are \(G\omega\) with \(G\) in the span of \[
 \mathcal G=(1,u,u^2,u^3,u^4,u^5,w,uw,u^2w).
\] The pole orders at \(y\) are distinct. Similarly the functions of bound \(3l x\) vanishing at \(y\) have basis \(w^i/u^j\) with \(0\le i<3,\ 1\le j\le l,\ 10i<3j\).

Let \(\ell\) be the unramified degree-two lift of the closed point with \(u=\zeta,w=1\), where \(\zeta^2+\zeta+1=0\). Put \[
 \mathcal D=(u^4-2w^2)_x+\ell,\qquad \psi=1-2\rho^2 .
\] The first part means the horizontal divisor in the completed neighbourhood of \(x\). The parameter there is \(w\), and the reduction of the equation has order twelve. Weierstrass preparation gives a finite free quotient of rank twelve over \(R_0\). The affine coordinate ring surjects onto this quotient since powers of \(w\) generate it modulo two. The resulting closed subscheme of the affine curve is proper and hence closed in \(C\), and the Cartier assertion can be checked after faithfully flat completion at its special support. Thus \(\deg\mathcal D=14\).

The differentials vanishing at \(12x\) have basis \(u^4\omega,u^5\omega\) by the displayed orders. Their evaluations at \(\ell\) are independent over \(k\). Consequently \(H^1(\overline{\mathcal D})=0\), and \(H^0(\overline{\mathcal D})=H^0(12x)\) on the special fibre by Riemann--Roch.

Let \(U\) be a root with \(U(y)=1,\ U^2=1\) and bound \(\mathcal D\). Write \(A_U\) for its augmented coordinate algebra. The congruence of nonspecial lifts modulo four with the fixed bound \(12x+\ell\) and the fixed-support theorem in \cite{LLRoots} give \[
 U_1=1+aT_0^2+d'T_0^4,\qquad
 J_1(A_U)=k[a,d']/(a^2,(d')^2).
\] Here \(U_j\) denotes the universal function on layer \(j\). The moving upper bound gives \(U_2=1+dT_0^4\), \(d^2=0\), \(J_3(A_U)=k\) and \(8N_{A_U}=0\). It gives only an upper bound on the second layer. We next prove that \(d\ne0\).

\subsubsection{\texorpdfstring{A short all-slot certificate for \(d\ne0\)}{A short all-slot certificate for d nonzero}}\label{a-short-all-slot-certificate-for-dne0}

Work modulo eight. Put \(h=T_0^2\rho=w/u^4\), which vanishes at \(y\) and has pole order eleven at \(x\). For every number \(m\ge0\) of slots set \[
 M_m=\left(\sum_{\nu=1}^m T_{0,\nu}\right)^4
       +2\left(\sum_{\nu=1}^m h_\nu\right)^2 .
\] These expressions are symmetric in the slots. Substitution of \(y\) deletes a slot and identification of two slots deletes both, since \((X+2t)^4\equiv X^4\) and \(2(Y+2s)^2\equiv2Y^2\pmod8\). Every slot has pole order at most 22 at \(x\). Take the large bound \(E_0=\mathcal D+22x\), so its spaces of sections and doubled sections have base change.

The expressions define an \(R_0/8\)-linear functional \(\Lambda\) on the root algebra of \(E_0\) modulo eight by extracting coefficients of the chosen normalized section basis in each slot. Indeed slots with the constant coordinate are deleted by evaluation at \(y\), and a coincidence of two slots kills \(U^2-1\) together with every monomial multiple of every coefficient equation.

Modulo four we have \[
 M_m=\sum_\nu T_{0,\nu}^4+
 2\sum_{\nu<\nu'} T_{0,\nu}^2 T_{0,\nu'}^2+
 2\sum_\nu h_\nu^2.
\] In a fixed slot, multiply by \(\psi\). The term \(2h^2\) cancels the excess \(-2\rho^2T_0^4\). All remaining terms have pole order at most twelve at \(x\), including the terms contributed by constants in that slot since \(\rho^2\) has order ten there. The functions already have no other poles. This verifies the actual small bound in each slot through precision four.

Let \(I\) be the ideal in the large-bound root algebra modulo eight generated by the complement coordinates in a splitting of normalized sections of \(\mathcal D\) inside those of \(E_0\). The preceding calculation shows \(\Lambda(I)\subseteq4(R_0/8)\). There is an exact equality \[
 I\cap2A_{E_0}=2I
\] in this precision. To see it, the squares of the complementary sections on the special fibre are independent modulo the smaller doubled bound. Otherwise the square root of a relation over \(k\), by comparing pole orders, would belong to the smaller space. Extract each such complementary square by a lifted linear row vanishing on the smaller doubled space and the other complementary squares. Nonspeciality of the bounds gives the required free splittings. In the root equation every other term surviving such a row contains both a complementary variable and a factor of two. Hence each complementary variable squares into \(2I\). All variables square into twice the large algebra. It follows that \(I/2I\) is spanned by squarefree monomials containing a complementary coordinate, which are independent modulo two by the special root presentation. This proves the equality.

Consequently \(\Lambda|_I/4\bmod2\) is a linear functional on the image of \(I\) in the special algebra and extends to the whole special algebra. Subtract four times that extension from \(\Lambda\). This preserves all moments modulo two and kills \(I\) modulo eight. The resulting functional descends to \(A_U/8\), and its reduction kills \(A_U[4]\) since the image of a four-torsion element in \(R_0/8\) is even. Its first moment modulo two is \(T_0^4\). Therefore \(d\ne0\) in \(J_2(A_U)\), as claimed.

\subsubsection{Two explicit low bounds and a simple-pole readout}\label{two-explicit-low-bounds-and-a-simple-pole-readout}

Let \(b\) be the lift with \(u=1,\ w\equiv1\bmod2\), and \(s=u-1\) its parameter. Use the following closed points on the special curve, with finite étale lifts obtained by lifting \(u\) and Hensel lifting \(w\). Field elements are encoded by their binary coefficient mask in the displayed polynomial basis.

\begin{longtable}[]{@{}llrr@{}}
\toprule\noalign{}
Point & Field polynomial & \(u\) & \(w\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(P_8\) & \(T^8+T^4+T^3+T^2+1\) & 2 & 187 \\
\(P_5\) & \(T^5+T^2+1\) & 6 & 16 \\
\end{longtable}

The coordinates satisfy the curve equation, with \(u\) of full degree in each field and \(w\ne0\). Define \[
 F=b+P_8,\qquad E=4b+P_5 .
\] Both degree-nine bounds have only constants and vanishing \(H^1\). Here are explicit certificates. In the basis \(\mathcal G\), evaluation at \(P_8\) gives the list \((1,2,4,8,16,32,187,107,214)\). The unique nonzero relation has binary mask 454. If \(\eta\) denotes the resulting combination of \(\mathcal G\), then \(\eta(b)=\eta(\ell)=1\). Thus no nonzero differential vanishes on \(F\). For \(P_5\) the list is \((1,6,20,23,29,4,16,15,7)\). At \(b\) we have \(w=1+s+s^2+s^3\bmod s^4\) by the cubic equation. The corresponding list of jet masks modulo \(s^4\) is \((1,3,5,15,1,3,15,1,3)\). The nine columns obtained by combining the two lists have binary rank nine. This verifies the claim for \(E\). The accompanying check uses only polynomial arithmetic and binary elimination.

At the point \(\ell\), take the parameter \(\nu=u-\widehat\zeta\) and expand \(U=c/\nu+U_0+\cdots\), with coefficients in the unramified quadratic extension of \(A_U\). Then \(2c=0\) by \(2dU=0\), and \(c\) is even since \(\ell\) adds no special section. The coefficient \(U_0\) has augmentation one. In \(2A_U/4A_U\simeq J_1(A_U)\) we have \begin{equation*}
 [c/2]_1=\zeta^2a.                                            \tag{G.1}
\end{equation*} For completeness, on the open complement of \(x,\ell\) modulo four lift the special expansion of \(U\) by the fixed \(12x\) basis and write the difference as \(2H\) with coefficients in \(J_1(A_U)\). Flatness of the open curve over the base suffices for this coefficient interpretation. The bound at \(x\) says \(H-\rho^2U_1\) has pole order at most twelve. Apply the residue theorem to \(H u^4 G\omega\) for \(G=1,u\). The residue at \(x\) equals that of \(U_1G\,du\), respectively zero and \(a\), using \(u=z_0^3\) in a local parameter \(z_0\). At \(\ell\) the contributions are \(\operatorname{Tr}(\zeta G(\ell)[c/2]_1)\). The trace pairing gives (G.1).

Take the normalized root \(K\) of bound \(F+\ell\) and impose that \(UK\) have bound \(\mathcal D-\ell+F\), that is, be regular at \(\ell\). The principal part \(p\) at \(\ell\) is a system of two free coordinates on \(K-1\) by the low bound \(F\). Write \(\Gamma(p)\) for the regular constant term of this increment there. The simple-pole equation \[
 c+U_0p+c\Gamma(p)=0
\] has an invertible matrix since it reduces to the identity at augmentation. It has solution \(p=-c/U_0\), whose coefficients are in \(2N_{A_U}\cap A_U[2]\). Products of any two such coefficients vanish. This proves both the order-two pole equation and \(K^2=1\). These identities and the inverse matrix give the same unique solution on every coefficient algebra.

Let \(\sigma\) be the simple pole of \(K-1\) at \(b\). The inverse principal-part map acts on these coefficients through reduction modulo two. Using the differential \(\eta\omega\) above and the residue theorem gives \(\sigma=\operatorname{Tr}(p)\), with that reduced row acting on the two-torsion coefficients. In fact \(\eta\omega\) vanishes on \(P_8\), and its differential coefficients in the parameters \(s,\nu\) at \(b,\ell\) are both one. Write \(\sigma=2X\) in the augmentation ideal, so \(4X=0\). Formula (G.1) gives \begin{equation*}
 [X]_1=a\operatorname{Tr}(\zeta^2 U_1(\ell))=a(1+d').
                                                               \tag{G.2}
\end{equation*} The term involving \(a^2\) vanishes. In characteristic two the inverse of \(U_1(\ell)\) equals itself.

To check the next divided square, for any augmented \(Z\) define \(\Theta_1([Z]_1)=[Z^2/2]_2\). Its square is even by the special-fibre root presentation. Changing \(Z\) by an even element changes its square by a multiple of four, and changing \(Z\) by a two-torsion element changes its square by a two-torsion element. The resulting half differences vanish in \(J_2\). The choice of a half differs by two-torsion. A unit of augmentation one multiplies the input without changing the result.

In the parameter \(z_0\) with \(u=z_0^3\), expand \(U=\sum h_j z_0^j\) modulo eight. The negative tail is finite by the finite expansion of \(\psi^{-1}\). All nonconstant coefficient increments lie in the augmentation ideal, where reduction modulo eight is injective. The coefficient of \(z_0^{-12}\) in \(U^2=1\) therefore gives the actual identity \[
 h_{-6}^2=-2\sum_{j<l,\ j+l=-12}h_jh_l .
\] Here \([h_{-6}]_1=a\), and at the second layer only the pair \((-12,0)\) on the right contributes after removal of the factor two. Thus \(\Theta_1(a)=d\), and (G.2) implies \begin{equation*}
 X^2=2D_*,\qquad [D_*]_2=d\ne0 .                               \tag{G.3}
\end{equation*} This recovers the marked chain on the base curve directly.

\subsubsection{A genuine second factor and a bounded multiplication on the same curve}\label{a-genuine-second-factor-and-a-bounded-multiplication-on-the-same-curve}

Set \(\Delta'=(u-1)_0\), an étale divisor of degree three containing \(b\). Take an independent normalized root \(V\) with bound \(4\Delta'\). The spaces of functions of bounds \(\Delta'\) and \(2\Delta'\) vanishing at \(y\) have bases \(s^{-1}\) and \(s^{-1},s^{-2}\), respectively. Their dimensions agree with those for \(3x,6x\) by linear equivalence, including normalization. The fixed-support theorem gives \[
 V_1=1+zs^{-2}+\delta s^{-4},\qquad V_2=1+\delta s^{-4}
\] with the respective freely truncated generators and \(8N_{A_V}=0\). Write \(\widehat\delta\) for the actual order-four principal coefficient at \(b\). Its square vanishes by the order-eight row of \(V^2=1\). The common basic algebra is \(A=A_U\otimes_{R_0}A_V\), the representing algebra of the two individually labelled roots on this curve. The layers in Section G.1.1 now follow by the cyclic-length tensor calculation over \(R_0\).

The common view takes \(U,V\) and a further independent normalized root \(Z\) of bound \(P_5+9b\). On the active arm use the previously solved private \(K\) and impose \[
 KVZ\ \text{of bound}\quad
 4\Delta' + P_8 +\ell + P_5 .
\] This requires order at most four at \(b\), with the sum bound elsewhere. On the neutral arm take \(K\) of bound \(F\) only, hence \(K=1\), give \(UK\) the bound \(\mathcal D+F\), and keep the identical bound on \(KVZ\). These are the same named products with two choices of private bounds.

Since \(E=4b+P_5\) is nonspecial with only constants, the rows of orders \(5,\ldots,9\) at \(b\) give free coordinates for \(Z-1\). Denote their inverse basis by \(G_5,\ldots,G_9\). Each \(G_j\) has order at most \(j\). In the equation for \(KVZ\) the matrix of these rows reduces to the identity at augmentation. Its inhomogeneous vector is precisely \(\sigma\widehat\delta\,e_5\) on the active arm, and zero on the neutral one. Thus the latter gives \(Z=1\). In the active case the solved coordinates generate the ideal \((\sigma\widehat\delta)\) and belong to \(2N_A\cap A[2]\).

To verify all higher rows, coefficients in this ideal only see the first layer, and multiplying them by the increment of \(K\) gives zero. Let \(P=zs^{-2}+\delta s^{-4}\). In the five principal rows, multiplication by \(P\) and reconstruction in the \(G_j\) basis defines a matrix \(M\) with entries of positive degree in \(z,\delta\). The inverted matrix on \(\sigma\widehat\delta\,e_5\) is \(1+M\) in this action, because every entry of \(M^2\) times \(\delta\) vanishes. The \(e_5\) term has pole order at most five before multiplication by \(V\), hence at most nine afterwards. The \(Me_5\) term already has coefficients of degree at least two in \(z,\delta\) after including the external \(\delta\), so another factor of \(P\) kills it. Its order is at most nine. The term \(KV\) alone has order at most five. This proves all higher rows, including those omitted from the invertible square system. The solved increment is killed by two and has square zero, proving \(Z^2=1\).

The calculations took place in the universal basic algebra and use matrices invertible there, so they provide unique solutions functorially over every test algebra. Normalized sections used as coordinates are valid after arbitrary base change by the low-bound vanishings. The anchor and either choice of right arm therefore have integral algebra \(A\). Their common-view maps are surjective since the basic labels are reported, and they coincide modulo two.

\subsubsection{The individual realizations and the contradiction}\label{the-individual-realizations-and-the-contradiction}

The joint with the neutral arm is \(A\). With the active arm the joint is \(A/(\sigma\widehat\delta)\), since agreeing with \(Z=1\) is precisely the vanishing of the solved coordinate ideal. The pre-joint layer pushouts are \(J_j(A)\) by equality of the local layer maps. At layer one the active kernel is exactly \[
 ([X]_1\delta)=(a\delta).
\] Its top kernel is exactly \((d\delta)\). Indeed the annihilator of \(a\delta\) in the first layer is \((a,\delta)\), which also equals \(([X]_1,\delta)\). A multiple of \(\sigma\widehat\delta\) with vanishing first class can therefore be computed using a multiplier in \((X,\widehat\delta)\), since the action factors through the first layer. Multiplication by \(\widehat\delta\) gives zero, while multiplication by \(X\) gives \(4D_*\widehat\delta\), representing \(d\delta\).

Now prescribe the active first-layer quotient and the neutral second-layer quotient. These two maps are compatible with the adjacent transition. The whole first ideal has zero divided square since the divided square of a product of two augmentation elements is zero. Every element of this principal ideal can be written as one such product. Nevertheless in any common quotient \(A'\) of the fixed marked \(A\), killing \(a\delta\) on layer one forces \[
 2X\widehat\delta\in4A'.
\] Multiply by \(X\) and use \(4X=0\). By (G.3) we obtain \(4D_*\widehat\delta=0\) in \(A'\), hence \(d\delta\) must vanish on its second layer. In \(J_2(A)\) this product is nonzero because its two factors belong to independent labelled roots. This contradicts the prescribed second kernel zero.

\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Label or bounded product & Degree at most \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(U\) & 14 \\
\(K\) & 11 \\
\(V\) & 12 \\
\(Z\) & 14 \\
\(UK\), active or neutral & 21 or 23 \\
\(KVZ\) & 27 \\
\end{longtable}

The construction realizes a \textbf{failure of joint lifting} on a fixed actual source with compatible quotient data, including the same raw local maps on every layer. It does not assert that no unrelated integral source with only abstractly isomorphic unmarked layers could produce that pair.

\section{The genuine marking boundary}\label{the-genuine-marking-boundary}

\subsection{A genuine nonzero marking boundary by moving one point}\label{a-genuine-nonzero-marking-boundary-by-moving-one-point}

This construction uses the general labelled model of \cite{LLMarked} and the fixed-support result from \cite{LLRoots}. It supplies a geometric witness that a newly created even two-torsion output on a quotient can really be reported by a bounded-pole presentation, yet fail to come from any raw retraction on its original basic algebra. All systems run on one pointed curve. They differ only in one lift of a fixed special point. The named product of largest degree has degree 20.

\subsubsection{Data and conclusion}\label{data-and-conclusion}

Use the genus-nine curve \(C:w^3=u^{10}+u^6+u\) over \(R=\mathbf Z_2\), with normalization point \(y=\infty\), \(x=(0,0)\), and section \(b\) at \(u=1\), \(w\equiv1\bmod2\). These curve and differential facts are established in Appendix G. Write \(s=u-1,\ \Delta'=(s)_0\). The latter is étale of degree three. The basic label \(V\) has bound \(4\Delta'\), \(V(y)=1\), \(V^2=1\), with augmented algebra \(A=R\oplus N\). Let \(D=[s^{-4}]V\) at \(b\). The fixed support formula gives \[
 8N=0,\qquad V_1=1+zs^{-2}+\delta s^{-4},\qquad V_2=1+\delta s^{-4},
\] with \(J_1(A)=k\langle z,\delta\rangle\), \(J_2(A)=k\langle\delta\rangle\), and \([D]_1=[D]_2=\delta\). Here \(k=\mathbf F_2\), and variables in angle brackets square to zero. In particular \(4N=k\,4D\ne0\) as a \(k\)-space, and \(4D\) annihilates \(N\). These follow by \(8N=0\) and the \(A\)-module identification \(4N\simeq\mathfrak m_{J_2}\).

We construct a standard common short output \(1+\xi G\) with independent coordinate algebra \[
 C_0=A[\xi]/(2\xi,\xi^2),
\] and three actual presentations over it.

\begin{longtable}[]{@{}rll@{}}
\toprule\noalign{}
Lift parameter \(\epsilon\) & Basic quotient & Report of \(\xi\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\) & \(A\) & \(0\) \\
\(4\) & \(A\) & \(4D\) \\
\(2\) & \(X=A/(4D)\) & \(2D\,u_*\bmod(4D)\), \(u_*\in A^\times\) \\
\end{longtable}

The pushout of the first two over \(C_0\) is \(X\) with its zero output. The third has the identical basic quotient \(X\), and every map on every positive layer, as well as modulo two, agrees with the zero-output quotient. But its boundary in \[
 E(X)\longrightarrow (4D)\cap4N,\qquad e=\bar z\longmapsto 2z,\quad z\in2N
\] equals \(4D\,u_*=4D\ne0\). Hence it admits no lift to a retraction on \(A\) with this common basic marking and short label. In fact no preimage killed by two exists, since changing a representative by \((4D)\) cannot change its double. The third presentation is a genuine quotient arm, distinct from a pushout of retractions fixing \(A\). This is an obstruction for the prescribed integral output on an already attainable quotient.

\subsubsection{The low divisors}\label{the-low-divisors}

Retain \(P_8\) from the genus-nine example, and choose \(P_4\) on the special fibre with field polynomial \(T^4+T+1\), \(u=8,\ w=1\) in binary polynomial masks. It has degree four and admits a finite étale lift by lifting \(u\) and Hensel lifting \(w\). We use the same notation for the lift. Set \[
 F=b+P_8,\qquad F_0=4b+x+P_4,\qquad F_1=5b+P_4 .
\] All have degree nine, only constants, and zero \(H^1\) on the special fibre. To verify the claim use the nine regular differential numerators \(1,u,\ldots,u^5,w,uw,u^2w\) relative to \(du/w^2\). Their entries at \(P_4\), at \(x\), and in the five-jet at \(b\) are respectively \[
 (1,8,12,10,15,1,1,8,12),\quad
 (1,0,0,0,0,0,0,0,0),\quad
 (1,3,5,15,17,19,31,1,3).
\] At \(b\) one has \(w=1+s+s^2+s^3+s^4\bmod s^5\) over \(k\). Combining the first two lists with the first four binary digits of the third gives rank nine. Combining the first list with the third gives rank nine. The analogous rank for \(F\) was checked in the genus-nine example. These finite ranks follow by binary row reduction on the displayed columns. Riemann--Roch gives the assertions. Nonspeciality supplies free normalized principal-part inverses with arbitrary base change at these and larger bounds.

Use the independent common short output \(K=1+\xi G\) of bound \(F+x\), where \(G(y)=0\) has simple pole coefficient one at \(x\), which follows from the low bound \(F\). Its root equation is exactly \(\xi^2=2\xi=0\) by the two leading rows at \(x\). Introduce a private normalized root \(Z\) of bound \(7b+x+P_4\). Its independent linear coordinates before imposing the root equations are its three \(b\)-principal rows \(c_5,c_6,c_7\) by \(F_0\). Denote the associated normalized basis by \(G_5,G_6,G_7\), with the selected rows forming the identity. Each \(G_i\) has pole order at most \(i\) at \(b\). The simple pole coefficient of \(G_5\) at \(x\) is an integral unit. Otherwise its reduction would be a nonconstant normalized section in \(F_1\), contradicting the verified rank.

For \(\epsilon=0,2,4\), let \(b_\epsilon\) be the section through the same special point as \(b\), with \(s=\epsilon\). It exists by Hensel lifting with \(w\equiv1\bmod2\). The two named bounded products are \[
 \begin{array}{c|c}
 VZ&4\Delta'-b+b_\epsilon+x+P_4\\
 ZK&7b+P_4+F
 \end{array}
\] of degrees \(17,20\) respectively. The individual bounds for \(V,Z,K\) have degrees \(12,12,10\). Their common presentation contains only \(V,K\). The two new labels with the displayed word equalities impose exactly the specified bounds, with no additional choice of output.

\subsubsection{Exact equations, including every higher row}\label{exact-equations-including-every-higher-row}

Near \(b\), membership of \(VZ\) in the declared bound means that \((1-\epsilon/s)VZ\) has no pole rows of order above four. Indeed \(s^3(s-\epsilon)\) is the local denominator clearing the required bound there. This test is an equation of principal parts supported on a fixed thickening of \(b\), since the two factors \(V,Z\) have fixed bounds before imposing the word. Away from \(b\) the product already has the required bound by addition of its individual bounds. These equations extend to every test ring.

In the selected rows of orders \(5,6,7\), write \[
 B_\epsilon c=\epsilon D\,e_5,\qquad
 (B_\epsilon)_{ij}=[s^{-i}]\big((1-\epsilon/s)V G_j\big).
\] The matrix at augmentation reduces to the identity modulo two, so it is invertible in the universal local algebra \(A\). In particular \(c_5=\epsilon D\) times a unit. In any solution \(2dZ=0\) by the root equation and invertibility of the root wherever the functions are regular. Taking the differential principal row of order six gives \(2\cdot5c_5=0\). Thus the system necessarily factors through \[
 B=A/(2\epsilon D).
\] This step uses invertibility of 5 over the base. It gives \(B=A\) for \(\epsilon=0,4\) and \(B=X\) for \(\epsilon=2\).

Conversely set \(e=\epsilon D\) in \(B\). It belongs to \(E(B)=2N_B\cap B[2]\), so all products of two coefficients in this ideal vanish and its scalar action factors through \(J_1(A)\). On this ideal the factor \(1-\epsilon/s\) acts as one, and \(V\) acts by \(1+P\), \(P=zs^{-2}+\delta s^{-4}\). We also have \(\delta e=0\), since \(D^2=0\) by the order-eight row of \(V^2=1\). Let \(M\) denote multiplication by \(P\) on the three normalized basis functions followed by extraction of the selected rows. All its entries lie in \((z,\delta)\). Then \(M^2 e=0\) entrywise, since \(z^2=\delta^2=0\) and \(\delta e=0\). The exact solution of the selected rows is \[
 c=e(1+M)e_5.
\] Here the matrix operations over \(J_1(A)\) act only on the ideal generated by \(e\).

To check all other high rows, the term \((1-\epsilon/s)V\) alone has order at most five. Multiplication of \(eG_5\) by \(1+P\) has order at most seven because the part \(\delta s^{-4}\) kills \(e\). The remaining increment from \(eMe_5\) uses only \(G_5,G_6,G_7\), and multiplication by \(P\) kills it because every entry already lies in \(e(z,\delta)\). All products with \(-\epsilon/s\) and a solved increment vanish identically. Thus no row above seven occurs. The increment is killed by two and its square is zero, hence \(Z^2=1\). This proves sufficiency over \(B\) without leaving any higher row unverified.

\subsubsection{Exact short output and the marking contradiction}\label{exact-short-output-and-the-marking-contradiction}

The simple pole coefficient of the solved \(Z-1\) at \(x\) has the form \(\sigma=e u_*\), with \(u_*\) a unit. Indeed \(G_5\) has unit simple coefficient and the remaining corrections are in the augmentation ideal after factoring out \(e\). The word \(ZK\) must be regular at \(x\). Its order-one row is \[
 \sigma+(1+\eta)\xi=0,\qquad \eta\in E(B).
\] Since \(E(B)^2=0\) and \(2\sigma=0\), the unique solution is \(\xi=\sigma\). The order-two row then vanishes. The root equation for \(K\) also holds, and all bounds away from \(x\) already hold by construction. This proves every claimed algebra and output in the table, since \(4D\) is killed by the augmentation ideal and by two. Every inverse and every solution above was computed over the appropriate universal coefficient algebra. Necessity of the factorization and uniqueness of the solutions therefore hold also for nonflat test algebras.

Agreement of the first two reports imposes exactly \(4D=0\) while retaining the basic label. Their pushout is thus \(X\) with output zero. The third report has the same quotient and gives a genuine output killed by two, neutral modulo two, whose boundary is nonzero. No common raw retraction at the fixed \(A\) can map to this third marked object by an arrow fixing the basic label, even though the quotient itself occurs by a joint of such retractions. A lift from a different unrelated basic source is outside this conclusion.

\section{Two-layer arrows and exact joins}\label{two-layer-arrows-and-exact-joins}

\subsection{A single linear calculation with exact join conditions at two layers}\label{a-single-linear-calculation-with-exact-join-conditions-at-two-layers}

For the genuine source (P8) and the full \(E\) from (P9), a finite prescribed quotient diagram has the following more direct test. At vertex \(v\) choose ideals \(L_v\subset U,\ H_v\subset V\). Require each arrow to be the canonical quotient and check its two ideal inclusions. In the basis (P10), write the lift as \(K_{t_v}\) and the retained outputs as \((p_{v,\nu},q_{v,\nu})\) modulo \(K_{t_v}\), for \(\nu=1,\ldots,b\).

When the low offset is not prescribed, choose \(p_{v,\nu}\) in a fixed complement of \(L_v\) in \(U\), enumerating these choices. A prescribed low representative need not be complementary. In that case the corresponding high coefficient is relative to the supplied representative. For an unspecified high offset use unknowns in a fixed complement of \(H_v\subset V\). For \(t_v\) use unknown high values on a \(k\)-basis of \(L_v\), also in this complement. These choices count each marked object once. Impose the linear equations (P11), including \(T\)-linearity, for every \(v\). An arrow \(u\to v\) requires precisely \[
 t_u(l)=t_v(l)\bmod H_v\quad(l\in L_u),\qquad
 p_{u,\nu}-p_{v,\nu}\in L_v,\qquad
 q_{u,\nu}-q_{v,\nu}=t_v(p_{u,\nu}-p_{v,\nu})\bmod H_v.
\] Indeed inclusion of the pure high submodules was already checked. All remaining equations are affine linear in the unknowns after fixing the low representatives.

For a required nonempty join \(v=\bigvee_{i\in Q}i\) include all the incoming arrows. Fix \(i_0\in Q\), and form the following columns in \(U\oplus V\).

\begin{itemize}
\tightlist
\item
  For each \(i\in Q\) include \((l,t_i(l))\) on a \(k\)-basis of \(L_i\).
\item
  For each \(i\in Q\setminus\{i_0\}\), output coordinate and squarefree monomial in \(S\), include its product with the corresponding offset difference, using (P10).
\end{itemize}

Denote the low rows by \(P\), the high rows by \(Q'\). All entries of \(P\) are known and all high entries are affine expressions. The candidate join direction is precisely the column span plus \(H_0=\sum_{i\in Q}H_i\). Its low projection is \(\mathrm{im}P\) and high intersection is \(Q'(\ker P)+H_0\). The arrow equations force containment in \(K_{t_v}\). Equality is therefore equivalent to \[
 \operatorname{im}P=L_v,\qquad
 Q'(\ker P)\longrightarrow H_v/(H_0+\mathfrak m_TH_v)
 \text{ spans the quotient.}
\] The last equivalence uses Nakayama on the quotient of \(H_v\) by the candidate high intersection, which is \(T\)-stable. This high test depends on the same unknowns as the arrow and section equations. Low-column elimination gives a generating list of the high residuals as affine expressions. The subspace inversion (P18) applies to these quotient spaces directly, even for overlapping join requirements. Thus for prescribed low offsets one can obtain the exact count without listing any of the integral kernel sections one by one. For free low offsets sum over the indicated low representatives. Successively forcing one bit and counting recovers one witness when the count is positive.

For example, take \(n=b=1\) and three labelled vertices \(u,v,w\). All three low ideals are \((a_1d_1)\); the high ideals at \(u,v\) are zero and that at \(w\) is \((d_1)\). Fix all output marks to zero and require the integral join of \(u,v\) to equal \(w\). There are exactly two indexed lifts: the two distinct graphs over the low line must be chosen at \(u,v\), in either order. Overlapping joins and nonmonomial ideals are governed by the same simultaneous equations and high residual spans above.

\section{Finite marked joins and counts}\label{finite-marked-joins-and-counts}

\subsection{Exact joins with liftable output markings}\label{exact-joins-with-liftable-output-markings}

At a leaf choose unknown offsets \(\eta_v\in(F/K_v)^b\), using fixed \(k\)-linear representative maps. For each arrow \(u\to v\) impose \(\eta_u-\eta_v\in (K_v)^b\). A fixed output class, a specified leading coefficient of a marking after choosing the reference section, or a prescribed projection on a fixed linear quotient gives further affine equations. When higher-layer offsets are specified through successive subtraction of known lower digits, test that the residual belongs to \((F_j+K_v)/K_v\) before taking its new initial class. These refinements must be read with the specified common trivialization. For a supplied output on \(A/K_v\), (P6) and the image of \(F\) test whether a representative in \(F\) is available. A raw-arm vertex requires \(K_v=0\). An anchor additionally fixes its tuple.

Suppose the requirements contain a join \(v=\bigvee_{i\in Q}i\) with \(Q\ne\varnothing\). The edge tests give \[
 W_Q=\sum_{i\in Q} K_i+\sum_{i\in Q,\nu} S(\eta_{i,\nu}-\eta_{i_0,\nu})
 \subset K_v.
\] The equality required by (P4) holds if and only if the differences span the \(k\)-space \begin{equation*}
 Z_Q=K_v/\left(\sum_{i\in Q}K_i+\mathfrak m_1K_v\right). \tag{P17}
\end{equation*} The equivalence follows from Nakayama on \(K_v/W_Q\). It is independent of representatives, as each change lies in one of the \(K_i\). This test uses the actual integral join and catches new high kernels created by cancellation of equal low rows. Taking the sums of the individual initial submodules would omit such kernels.

There is an exact count needing only linear solves over \(k\). For each join choose \(U_Q\le Z_Q\). Let \(N((U_Q)_Q)\) be the number of solutions to the edge and marking equations and the affine conditions that the displayed differences project into \(U_Q\). It is zero or a power of two determined by the affine system. The number realizing all joins at this leaf is \begin{equation*}
 \sum_{(U_Q)_Q}
 \left(\prod_Q (-1)^{c_Q}2^{c_Q(c_Q-1)/2}\right)
 N((U_Q)_Q),\qquad c_Q=\dim Z_Q-\dim U_Q. \tag{P18}
\end{equation*} For a fixed tuple the contribution factors over the joins. If its difference span has codimension \(t\) in \(Z_Q\), the corresponding factor is \(\sum_{c=0}^t\genfrac{[}{]}{0pt}{}{t}{c}_2(-1)^c2^{c(c-1)/2}
=\prod_{\ell=0}^{t-1}(1-2^\ell)\). This identity follows by expanding the product or by induction using the Gaussian binomial recurrence. It is one for \(t=0\) and zero otherwise. Thus (P18) holds also for overlapping join requirements without any independence assumption between their tuples. Sum over the kernel leaves. A positive sum is necessary and sufficient, and one can recover a witness by successively fixing coordinates to values that leave positive count. Direct enumeration of at most \(2^{bv_0m}\) offset assignments per leaf is another finite bound.

The resulting family is realized by (P3)--(P5) on a single curve using the common set of raw tuples. The entire menu has \(2^{bm}\) arms. If only the indicated vertices are needed, take the union of their individual minimal presentations. Its size is at most \(\sum_v(1+\lceil\mu_S(K_v)/b\rceil)\). Arrows are the actual canonical maps, whether or not those particular minimum lists are nested. For literal nested lists one can instead take the full cosets. If vertices are defined from a prescribed list of raw arms, require these joins explicitly and use the chosen common list.

A basic warning about sums already occurs on the genuine two-layer source with \(n=1\). Write \(s=2XY\) and \(w=4Y\). Both singleton-generated submodules \(ks\) and \(k(s+w)\) have the same pair \((L,H)=((ad),0)\). Their sum has high kernel \((d)\) because the low terms cancel. They and their sum all arise from the same anchor and the two indicated single-output arms. Thus even when the individual graph equations split, a claimed join with high kernel zero would be false for those specified integral markings.

\section{Whole graphs and all nonempty subfamilies}\label{whole-graphs-and-all-nonempty-subfamilies}

\subsection{A chromatic obstruction for actual marked quotient diagrams}\label{a-chromatic-obstruction-for-actual-marked-quotient-diagrams}

This result uses the two-layer moving-label construction of Appendix R and (P7)--(P12), not the higher-layer specialization.

\subsubsection{Neutral integral outputs}\label{neutral-integral-outputs}

Use the same real source \(A_n\) as in (P7)--(P9), \(n\ge2\). Write \(S=k\langle a_1,\ldots,a_n,d_1,\ldots,d_n\rangle\), \(T=k\langle d_1,\ldots,d_n\rangle\), \(U=(a_i)\subset S,\ V=(d_i)\subset T\). Fix \[
 H=(d_2,\ldots,d_n)\subset V,\qquad V/H=k\,d_1.
\] Choose \(s\) different squarefree monomials of degree \(n\) touching at least one \(a_i\), with \(1\le s\le\binom{2n}n-1\). Let \(L\) be their ideal in \(S\), so \(L\subset U\) and \(\mu_S(L)=s\). Every carry in (P11) lies in \(\mathfrak m_T^2\subset H\) since \(n\ge2\). The direction extensions are precisely \begin{equation*}
 K_t=\{(l,h):l\in L,\ h\bmod H=t(l)\},\qquad
 t\in\operatorname{Hom}_S(L,V/H)
       =\operatorname{Hom}_k(L/\mathfrak m_1L,k)d_1\cong k^s.
 \tag{P22}
\end{equation*} Each is an actual integral comparison kernel. Put \(K_*=L\oplus V\), the unique kernel above \((L,V)\). Uniqueness also holds among arbitrary ideals \(K\subset2N\) with these initial data. Indeed when \(8N=0\) and \(L\subset U\), every \(2x\in K\) has \(4x\in8N=0\) by the transition of \([x]_1\). Thus \(K\subset E\) follows from the initial data alone.

Given a finite simple graph \(G\), prescribe a marked quotient with comparison pair \((L,H)\) at each vertex and a quotient of pair \((L,V)\) at each edge. Require each edge object to be the actual join of its endpoints over the common marked source. Give all vertices and edges neutral integral output marks. All indicated arrows are the canonical basic quotient maps. For any two extensions, \begin{equation*}
 K_t+K_{t'}=
 \begin{cases}
 K_t,&t=t',\\
 K_*,&t\ne t'.
 \end{cases} \tag{P23}
\end{equation*} In the second case subtracting two lifts of an element on which \(t\) and \(t'\) differ gives the missing high direction modulo \(H\). Once all high terms lie in the sum, its low projection is \(L\), proving equality. The converse and the equality case are immediate.

\textbf{Theorem.} The marked quotient diagram lifts on the single genuine curve exactly when \(G\) admits a proper \(2^s\)-colouring. Its number of distinct marked integral lifts, counting vertices and arrows at the given labels and ignoring repeated arm presentations of a quotient, is \(P_G(2^s)\), where \(P_G(q)\) counts proper colourings using \(q\) named colours. Indeed (P22) supplies the colours and (P23) makes a join requirement exactly a colour inequality. The integral arrows are unique, so no additional multiplicity occurs. All positive witnesses use the same basic labels, the same curve and the same common output presentation. A shared zero anchor and differing private arm sets generate all \(K_t\) and \(K_*\) in that single presentation. Every join is computed by the actual common-source pushout.

At \(n=2\), take \(L=(a_1d_1)\), \(H=(d_2)\), so \(s=1\). Every odd cycle gives a diagram with these properties.

\begin{itemize}
\tightlist
\item
  The entire first-layer diagram has a genuine simultaneous realization. Choose every vertex to be \(K_0\), whose every nonempty self-join still has low ideal \(L\).
\item
  The entire second-layer diagram has a genuine simultaneous realization in the same \(A_2,C\). Replace just the hidden lower ideal by \(L'=(a_1d_1,a_2d_2)\), so there are four named maps \(t'\). Choose a proper colouring of the odd cycle with three of these. All vertices have high ideal \(H\) and every edge has high ideal \(V\).
\item
  The given transition and basic markings commute since \(\pi L=0\). At individual vertices and edges, as well as on any proper subset of the edge requirements, the prescribed \emph{two-layer} diagram has a lift, since the remaining graph is bipartite. All declared outputs remain neutral.
\item
  The full diagram has no lift since a proper two-colouring of an odd cycle is impossible. This is a deletion-minimal obstruction in the list of edge joins, on a fixed curve and fixed algebra \(A_2,C\), with no bound on the number of necessary edge tests. It concerns simultaneous choices of quotient kernels. It differs from the Helly problem for one common witness to a family of already fixed integral quotients.
\end{itemize}

\subsubsection{All nonempty subfamilies at once}\label{all-nonempty-subfamilies-at-once}

Choose \(s+1\le\binom{2n}n-1\). On \(2^s+1\) labelled vertices prescribe the same singletons \((L,H)\), and at every subset of size at least two prescribe \((L,V)\). Take the full diagram of inclusions and all unions as declared joins, with neutral integral outputs. The two separate layers have actual simultaneous realizations by the preceding construction using repeated \(K_0\) for the first layer and \(s+1\) independent minimal monomial generators for the hidden lower ideal in the second layer. The latter supplies at least \(2^s+1\) distinct colours, so all nonsingleton subsets have high ideal \(V\). All arrows and unions are correct in the observed layer. Each deletion of a vertex leaves a genuine simultaneous two-layer lift by assigning the remaining vertices the \(2^s\) distinct maps of (P22). A joint lift of the original family is impossible since all pairs would require unequal colours. Thus the failure persists when all finite subfamily joins are part of the input. The construction can use one and the same curve as \(s\) grows, increasing only the number of independent labels and words.

\subsubsection{Outputs invisible at the prescribed positive layers}\label{outputs-invisible-at-the-prescribed-positive-layers}

Assume that the common presentation has \(b\) output labels as in (P3), and allow their integral coefficients to vary subject to neutrality modulo 2. Positive layers do not see these coefficients. For a vertex kernel \(K_t\) the image in \(A/K_*\) must agree with that of every adjacent vertex. Choose one common representative \(z\in(2N)^b\) for this image in each connected component, including isolated vertices by considering their projection to \(A/K_*\). With liftable offsets one can take \(z\in E^b\). For arbitrary such marked quotients, possibly with the newly created coefficients of (P6), the condition that all outputs be killed by two is \(2z_\nu\in H\). Indeed \(2K_*=0\) and \(K_t\cap4N=H\) for every \(t\). Conversely that condition on \(z\) suffices, since the square of any even element killed by two in the target is zero.

For each vertex the remaining choices are in \((K_*/K_t)^b\). The map \(V/H\to K_*/K_t\) induced by the pure high submodule is an isomorphism. With the common \(z\) fixed, the \(b\) residues \(\gamma\in(V/H)^b\) therefore represent all additional choices. Two vertices with distinct \(t\) already generate \(K_*\). If \(t=t'\), their join generates \(K_*\) exactly when at least one \(\gamma\) differs. The colours are now the pairs \((t,\gamma)\) and their number is \(2^{s+b}\). The edge output is forced to be the chosen common image in \(A/K_*\).

For outputs lifted from the raw arms this gives precisely \begin{equation*}
 |U/L|^{b c(G)} P_G(2^{s+b}) \tag{P24}
\end{equation*} marked lifts, where \(c(G)\) is the number of connected components and \(|U/L|\) denotes cardinality. The factor is the number of possible common low images in \(E/K_*=U/L\) for each slot and component. If counting all algebraic even, 2-killed outputs as above, (P6) at \(K_*\) gives \((|U/L|\,|H|)^{b c(G)} P_G(2^{s+b})\). No claim of geometric attainability of each individual extra output is needed for the existence threshold. The lower direction uses only liftable markings, so the necessary and sufficient colouring condition for existence is unchanged even if such extra markings are permitted.

Thus the complete nonempty-subfamily obstruction with unspecified neutral-modulo-2 outputs starts at \(2^{s+b}+1\) vertices, and still has individual full-layer realizations with \(s+1\) hidden lower generators in the second layer. Choose a common low offset zero and assign distinct \((t,\gamma)\) pairs. Every positive kernel and output arrow required of that layer is then correct.

The neutrality modulo 2 or the prescribed raw-arm condition matters. No classification of maps with arbitrary visible level-zero differences, a change of common basic source, or extra fixed equations on the outputs is implicit in (P24).

\subsubsection{Literal geometric presentations and the anchored convention}\label{literal-geometric-presentations-and-the-anchored-convention}

Here is how to implement the preceding diagrams without choosing an abstract source anew for any vertex. Keep the smooth covering curve of Appendix R at \(r=2\), whose base is \(w^3=u^{10}+u^6+u\), with bound \((u^4-2w^2)_x+\ell\) pulled back to the cover and the same chosen basepoint over infinity. The degree-two point in (R.14) specializes to \((u,w)=(\alpha,1)\) with \(\alpha^2+\alpha+1=0\). Use the \(n\) independent normalized moving roots and \(b\) common output roots \(1+y_\nu G_1\) of Appendix C. Thus the integral basic map is literally fixed and the common presentation is \(C=A_n[y_\nu]/(2y_\nu,y_\nu^2)\). Neutral \emph{integral} output means the coefficient is zero in \(A_n/K\), so that the output root is one. All free outputs counted in (P24) instead have representatives in \(E\), whose reductions modulo two are zero.

Write \(m_1,\ldots,m_s\) for the chosen monomial generators of \(L\), with \(m_i=a^{B_i}d^{D_i}\), and \(t_i\in k\) for the coefficient of \(d_1\) in \(t(m_i)\). A generating list of \(K_t\) in the actual algebra is \[
    2X^{B_i}Y^{D_i}+t_i\,4Y_1\quad(1\le i\le s),
       \qquad 4Y_j\quad(2\le j\le n).
\] Indeed every displayed vector belongs to \(K_t\). The first group projects onto generators of \(L\). Subtracting their multiples from a general vector leaves a pure high element of \(H\), generated by the second group. All these are readings on the fixed cover. In the first group use a seed \(2X_h\) for any \(h\in B_i\), multiply by the remaining \(X\)'s and \(Y\)'s via the first-layer gates of (R.23), and add the term \(t_i(2X_1)X_1\). The second group uses the same product \((2X_j)X_j\). The common output transfer and uniqueness over arbitrary coefficient rings are the ones proved in Appendix C. No extra constraint binds a seed to a short-root coordinate. The same formulas with one additional low generator suffice for the separate second-layer realization.

For fixed neutral marks use a \emph{shared} zero raw tuple. For each vertex append at most \(\lceil(s+n-1)/b\rceil\) raw tuples containing those generators in blocks, padded by zeros. For free marks with a representative \(f\in E^b\) use an anchor \(f\) at that vertex and append the translated blocks. For every required joint take the union of the input lists. Equality on the basic labels identifies the copies of \(A_n\). Equality on each output root is exactly equality of its coefficient because the principal coefficient of \(G_1\) at \(b_+\) is a unit. Thus these unions give precisely (P23) and the offset-difference rule in Section K.1.2. In particular all unions are formed in the one genuine common presentation. Each indicated word has the uniform pole-degree bound of Appendix C. The count \(P_G(2^s)\) or (P24) ignores different presentations of the same marked quotient.

In Sections K.1.1--K.1.2, if \(b\ge s+n\), even the separate second-layer construction with \(s+1\) lower generators needs only a single appended tuple per vertex. Pad with zeros throughout to retain the fixed width. Hence one obtains the full-subfamily counterexample with the permanent zero arm and exactly one further arm per vertex, as in the anchored convention of the public article. The empty subset is the permanent arm alone. When \(b\) is smaller, the statements concern the indicated quotient vertices, each presented by a block of raw arms. For Section K.1.3 a common permanent zero arm would force the output in every quotient to be zero and remove all the additional colours, so its variable-output count uses separate anchors. A singleton raw arm by itself always has the basic algebra, and is never being assigned a nontrivial singleton kernel.

\section{Finite-height extension lifting}\label{finite-height-extension-lifting}

\subsection{All finite layers and compatible arrows}\label{all-finite-layers-and-compatible-arrows}

The first construction classifies all candidate integral ideals at a supplied actual source \(A\). Its specialization to a geometrically readable \(M\subset E\) is necessary and sufficient in the raw-arm category (P3). Keep these scopes distinct.

For each requested vertex \(v\), specify ideals \(L_{v,j}\triangleleft S_j\), contained in \(\mathfrak m_j\). Maps between quotients of a fixed marked source, if present, must be the canonical quotient maps. Reject any different maps. Include arrows \(i\to v\) whenever \(v\) is declared the join of a list containing \(i\). At each height the arrows require \(L_{u,j}\subset L_{v,j}\) for \(u\to v\). Quotient transitions require \(\pi_jL_{v,j}\subset L_{v,j+1}\). These checks alone do not suffice.

Start at \(K_{v,r+1}=0\), and proceed in decreasing order \(j=r,\ldots,1\), retaining every successful family of nested lifts. For one fixed previous choice put \[
 B_{v,j}=\{z\in D_j:\operatorname{in}_j(z)\in L_{v,j}\}/K_{v,j+1},
 \qquad B'_{v,j}=B_{v,j}[2].
\] The map \(q_{v,j}:B'_{v,j}\to L_{v,j}\) need not be onto. Its kernel is \(W_{v,j}=(D_{j+1}/K_{v,j+1})[2]\). The source is killed by \(2A+A[2]\), since it is 2-torsion in a quotient of \(2N\). Thus \(B'_{v,j}\), \(L_{v,j}\) and \(W_{v,j}\) are \(S\)-modules. Reject a nonsurjective \(q_{v,j}\). In the other cases take a \(k\)-linear section \(s^0_v\) and solve for a \(k\)-linear \(h_v:L_{v,j}\to W_{v,j}\) using the simultaneous equations \begin{equation*}
 h_v(x l)-x h_v(l)=x s^0_v(l)-s^0_v(xl),\qquad
 x\in\{\text{algebra generators of }S\}. \tag{P15}
\end{equation*} For every edge \(u\to v\), impose also \begin{equation*}
 \rho_{uv}(s^0_u+h_u)=(s^0_v+h_v)|_{L_{u,j}},
 \tag{P16}
\end{equation*} where \(\rho_{uv}:B'_{u,j}\to B'_{v,j}\) is induced by the previous inclusion of the higher kernels and the inclusion \(L_{u,j}\subset L_{v,j}\). These are simultaneous linear equations on bases of the \(L_{v,j}\). Lift the image of each section back under the quotient by \(K_{v,j+1}\) to get \(K_{v,j}\subset D_j\).

A prescribed input family of ideal inclusions is realizable in the integral source if and only if this finite procedure has a leaf. Indeed any actual kernel yields its unique \(K_{v,j}=K_v\cap D_j\). The quotient \(K_{v,j}/K_{v,j+1}\) is uniquely the image of an \(A\)-linear section, and the section lands in \(B'_{v,j}\) since its domain is killed by two. It obeys (P15) and (P16). Conversely each section has stable image and intersects \(W_{v,j}\) trivially. Its inverse image has exactly the desired initial submodule and exactly the preceding higher intersection. Equation (P16) gives the prescribed inclusions. This proves both directions and one-to-one counting of labelled kernel families. For a single vertex with \(q_{v,j}\) onto, the obstruction is the class of the extension in \(\operatorname{Ext}^1_S(L_{v,j},W_{v,j})\). If it vanishes the set of sections is a torsor for \(\operatorname{Hom}_S(L_{v,j},W_{v,j})\). At the next step this extension can depend on the chosen section, so retaining every branch matters.

At \(r=2\), for general ideals \(K\subset2N\), the top kernel is \(K_2\leftrightarrow H\triangleleft S_2\). Then \(B_{1}\) is already killed by two exactly when \(\pi_1L\subset H\). After this check a single splitting problem suffices. The obstruction works even when an integral kernel is not generated by two-torsion output differences.

For the raw-arm category take \(F=M\subset E\), \(F_j=F\cap D_j\) and replace every \(D_j\) in the construction by \(F_j\), with the initial map \(F_j/F_{j+1}\subset\mathfrak m_j\). First require \(L_{v,j}\subset\mathrm{in}_j F_j\). Here \(B'_{v,j}=B_{v,j}\) and \(W_{v,j}=F_{j+1}/K_{v,j+1}\), and \(q_{v,j}\) is automatically onto. This is an exact geometric criterion whenever all retractions in \(F^b\) have been geometrically constructed on the designated common source. For \(m=\dim_k F\) and \(v_0\) vertices the total number of branches at full depth is at most \[
 2^{\sum_{v,j}\dim L_{v,j}\dim F_{j+1}}\le 2^{v_0m^2/2}.
\] The choices at each stage lie in the displayed linear map spaces and \(\dim L_{v,j}\le\dim(F_j/F_{j+1})\). The bound is for kernel choices only.

\section{Exact layers of the moving main root}\label{exact-layers-of-the-moving-main-root}

\subsection{Moving main label and exact positive layers at arbitrary finite height}\label{moving-main-label-and-exact-positive-layers-at-arbitrary-finite-height}

The source and readout construction in Appendix R, particularly (R.12)--(R.23), uses the single-root layer and nonspecial-divisor results of \cite{LLRoots}. We use these proved geometric inputs to determine the complete intermediate layers of the actual moving root.

\subsubsection{The inherited main label}\label{the-inherited-main-label}

Let \(r\ge2\), \(R=\mathbf Z_2\), \(k=\mathbf F_2\), and put \[
 q=2^{r-1},\quad L=2q,\quad M=q+1,\quad N=2M+4.
\] On the smooth projective curve \(C/R\) with affine equation \[
 w^M=u^N+u^6+u
\] take \(x=(0,0)\), \(y=\infty\) as normalization point, \(\Delta=Mx\), \(T=u^{-1}\), \(\rho=w/u^2\). Use the original main label \(U\) with bound \(\mathcal D=(u^L-2w^q)_x+\ell\), with the finite étale divisor \(\ell\) of Appendix R (R.14). The subscript refers to the horizontal component defined in the completed chart at \(x\). Put \(\psi=1-2\rho^q\) so that \(u^L\psi=u^L-2w^q\).

Denote its augmented coordinate algebra by \(P\), its augmentation ideal by \(N_P\), and \(\mathfrak m_j=\ker(J_j(P)\to k)\). A truncated algebra on a set of variables means their commutative polynomial algebra over \(k\) with the square of each variable zero.

The following pieces of Appendix R and \cite{LLRoots} are used.

\begin{itemize}
\tightlist
\item
  At \(x\), \(u,w\) have zero orders \(M,1\), at \(y\) they have pole orders \(M,N\). The regular section basis of \(H^0(d\Delta-y)\) consists of \(w^i/u^l\) with \(0\le i<M,\ 1\le l\le d,\ Ni<Ml\). The polar orders \(Ml-i\) at \(x\) are distinct. The basis is valid over \(R\) for the fixed bounds and over the special fibre. One obtains it by multiplying by \(u^d\), using the monic affine presentation off \(y\), then the distinct orders at \(y\). A coefficientwise proof also works over arbitrary coefficient rings because the leading coefficients at \(y\) are units.
\item
  The special bound \(\overline{\mathcal D}\) is nonspecial and adding \(\ell\) introduces no extra section beyond \(L\Delta\). The moving-layer upper bound gives \[
   U|_{J_j(P)}
  =1+\sum_{f\in B_j} a_{j,f} f^{2^j},
   \quad
   B_j=\{w^i/u^l:0\le i<M,\ 1\le l\le 2^{r-j},\ Ni<Ml\}.
  \] Each \(a_{j,f}^2=0\), and these coefficients generate \(J_j(P)\). All \(B_1\) variables are independent truncated coordinates by the congruence modulo four. We have \(2^{r+1}N_P=0\) and \(J_{r+1}=k\).
\item
  With \(c_\ell\) the simple polar coefficient of \(U\) at \(\ell\), \(2c_\ell=0\) follows from \(2dU=0\). At the same point the coefficient is even, since \(\ell\) gives no new special sections. Appendix R (R.19) defines a geometrically readable \(S=2X_1\) whose class after division by two in \(J_1(P)\) is \(a_{1,T}\) times an augmentation-one unit. Appendix R (R.20) constructs \(X_i\in N_P\) with \(X_i^2=2X_{i+1}\), \(2^{i+1}X_i=0\), and \([X_i]_i=a_{i,T}\) for \(i\ge2\). Only the nonvanishing of the last variable required the moment correction in Appendix R, (R.16)--(R.18). We strengthen that correction below.
\end{itemize}

\subsubsection{Exact layer theorem}\label{exact-layer-theorem}

Write \(f=w^i/u^l=T^a\rho^i\) with \(a=l-2i\). Then \(Ma-4i>0\) and \(a\ge1\). Define \[
 G_1=B_1,\qquad
 G_j=\{f\in B_j:a\ge2\ \text{or}\ f=T\}\quad (j\ge2).
\]

\textbf{Theorem M.1 (exact layer theorem (17)).} For all \(1\le j\le r\), \[
 \boxed{J_j(P)=k\langle a_{j,f}: f\in G_j\rangle.}
\] The equality gives the actual indicated generating coordinates. The coefficients indexed by \(B_j\setminus G_j\) vanish in the algebra itself. In particular writing \(a_j=[X_j]_j\), there exists a truncated polynomial subalgebra \(R_j\) with \[
 J_j(P)=R_j\oplus a_j R_j,\qquad a_j^2=0.
\] No compatibility of the chosen complements \(R_j\) under transition is asserted.

\paragraph{The exclusion at the second layer}\label{the-exclusion-at-the-second-layer}

Work at precision eight in \(P/8P\). The function \(Y=2(U-1)\) has no pole at \(\ell\), has \(dY=0\), vanishes at \(y\), and has bound \(2L\Delta\) at \(x\). For the last assertion multiply by \(\psi\), which leaves a pole of order at most \(LM\), then use \(\psi^{-1}=1+2\rho^q+4\rho^{2q}\) modulo eight. The coefficient \(Y\) is even and \(\rho^q\) has pole order \(q(2M-1)<LM\).

Choose a special-fibre basis of \(H^0(q\Delta-y)\) containing every distinct square \(g^2\) with \(g\in B_2\). Such squares are independent. Lift that part by the actual integral squares. Write the basis as \(f\) and its lifts as \(\widehat f\). First-layer expansion gives \[
 Y=2\sum_f\widetilde a_f \widehat f^{\,2}+4H
              \pmod {8P}.
\] Here \(H\) is a section with coefficients in \(J_2(P)\) and bound \(2L\Delta\), and \(4H\) means the canonical additive inclusion via \(4P/8P\). The lifts \(\widetilde a_f\) represent the first-layer coefficients in that basis. The \(J_1\to J_2\) transition kills their classes unless \(f=g^2\) in the designated part of the basis. On each such square the image is \(a_{2,g}\). This follows by comparing the two expansions of \(U\) on the affine complement and using independence of the squares of the basis elements. The expansion of \(Y\) can equally be obtained by working on that complement and then using the free fixed-bound basis.

Differentiation of the displayed expression gives in the layer \(4P/8P\) \[
 0=\sum_f [\widetilde a_f]_2 f\,df + dH=dH,
\] since the surviving \(f\)'s are squares. A function on a smooth curve over the perfect field \(k\) with zero derivative is a square in the function field, as also follows from the uniformizer argument of \cite{LLRoots}. Applying this coordinatewise on the finite-dimensional coefficient space and checking pole orders gives \(H=\sum b_h h^2\) with \(h\) in a basis of \(H^0(L\Delta-y)\). Powers here and in all layer substitutions act on functions, leaving the coefficients fixed.

The bound on \(\psi Y\) now gives, modulo terms with \(x\)-pole order at most \(LM\), \[
 \sum b_h h^2 = \sum_{g\in B_2} a_{2,g}\rho^q g^4 .
\] Indeed the first summand of \(Y\) is already bounded by \(L\Delta\). Dividing the polar exponents by two, the combination \(\sum_{g\in B_2}a_{2,g}\rho^{q/2}g^2\) must agree with a member of \(H^0(L\Delta-y)\otimes J_2(P)\) through all orders strictly greater than \(qM\).

For \(g=w^i/u^l\) in \(B_2\), the resulting root is \[
 h_g=w^{2i+q/2}/u^{2l+q}.
\] The numerator exponent is less than \(M\). In fact \(2i\le l-1\) and \(l\le q/2\). Its denominator exponent is at most \(L\), and its \(x\)-order is strictly greater than \(qM\). Its order at \(y\) is \(2(Ma-4i-q)\). This is positive for \(a\ge2\) and for \(g=T\), and negative when \(a=1,\ i>0\). For \(a\ge2\) use \(4i\le q-4\). Distinct pairs of exponents with numerator exponent in \([0,M-1]\) give distinct pole orders at \(x\). Thus the latter terms with a pole at \(y\) cannot be cancelled by the allowed basis or by each other. Their coefficients are zero, proving the exclusion in \(J_2(P)\).

\paragraph{Propagation to cotangent spaces}\label{propagation-to-cotangent-spaces}

For an augmented element define \[
 \Theta_i([z]_i)=[z^2/2]_{i+1}.
\] Here \(z^2\in2P\) follows from the truncated special algebra. Changing \(z\) by an even element changes the square by a multiple of four. Changing it by an element killed by \(2^i\) changes the square by an element killed by \(2^i\). Choices of the half differ by a two-torsion element. These observations prove well-definedness. The addition error is a product of augmentation elements, and the divided square of a product of two augmented elements is zero in the target layer. Thus \(\Theta_i\) induces a linear map on augmentation cotangent spaces.

For \(f\in B_{i+1}\) we claim \[
 \Theta_i(a_{i,f})= a_{i+1,f}\pmod{\mathfrak m_{i+1}^2}.
\] At precision \(2^{r+1}\), all actual functions lie in a sufficiently large fixed pole bound at \(x,\ell\), since \(\psi^{-1}\) is a finite series there. Use a free normalized section basis \(h_\nu\) extending the linearly independent lifts \(\widehat f^{\,2^i}\) for \(f\in B_i\). This is possible after taking a large enough bound with base change. Write \(Z=U-1=\sum z_\nu h_\nu\). The \(z_\nu\) belong to the augmentation ideal and lift uniquely into \(N_P\) because \(2^{r+1}N_P=0\). Expand \(Z^2=-2Z\) in a sufficiently large product space. Every coefficient is augmented, so the equality at this precision is an exact equality in the integral augmented module. Divide the diagonal coefficients by two using any choices, then take \(J_{i+1}\). All mixed terms disappear modulo \(\mathfrak m_{i+1}^2\). The remaining equality is \[
 \sum_\nu \Theta_i([z_\nu]_i)\,\overline h_\nu^2
    \equiv \sum_{f\in B_{i+1}} a_{i+1,f} f^{2^{i+1}}
                  \pmod{\mathfrak m_{i+1}^2}.
\] The squares of the independent special functions are independent. This proves the claim. Since each bad root at a later layer also occurred as a bad root at layer two, all such coefficients vanish in the respective cotangent spaces. The remaining good roots generate the algebra by nilpotence. This proves the upper bound \(\dim_k J_j(P)\le2^{|G_j|}\).

In fact we obtain exact vanishing, by retaining the mixed terms in this identity. Use the integral monomial lifts in the basis above. For \(f,g\in B_{i+1}\) the product \(fg\in B_i\) has \(\rho\)-exponent strictly less than \(M\), because the individual \(\rho\)-exponents are each less than \(q/4\) for \(i\ge1\). Its \(T\)-exponent is the sum of two positive integers and is therefore at least two. This includes \(f=g\). In \(J_{i+1}\) the only nonzero coefficients \([z_\nu]_{i+1}\) correspond to the labels \(h_\nu=f^{2^{i+1}}\) for \(f\in B_{i+1}\). Thus every mixed term lies along \((fg)^{2^{i+1}}\) with \(T\)-exponent of the root at least two. Independence of the special basis squares gives, for any root \(h\in B_{i+1}\) of \(T\)-exponent one, \[
                 \Theta_i(a_{i,h})=a_{i+1,h}
\] exactly. Induction from the second-layer exclusion above proves the stated vanishing in all later algebras.

\paragraph{Surviving all squarefree moments}\label{surviving-all-squarefree-moments}

We extend Appendix R from the single top moment to every squarefree product of the good roots at every height \(j\ge2\). This step checks all products of the defining equations.

Fix \(j\), set \(R'=R/2^{j+1}\), \(h_s=2^{j-s}\). For formal variables \(T,\rho\) with weights \(1,2\), and symbols \(A_g\) indexed by monomials \(g=T^a\rho^i\), the \(l\)-slot moment of a polynomial \(P_*\) is \[
 \mathcal M_l(P_*)=P_*\left(\left(\sum_{\nu=1}^l
                      g(T_\nu,\rho_\nu)\right)_g\right).
\] For each nonempty subset \(E_0\subseteq G_j\), choose a polynomial \(Q\) over \(k\) whose moment is the sum over injections of \(E_0\) into the slots, putting its roots once each in distinct slots. Such \(Q\) exists. Start with \(\prod_{g\in E_0} A_g\), group assignments according to which indices lie in the same slot, and subtract the injective sums corresponding to proper partitions. If two block products coincide, their injective sum vanishes by the involution exchanging the blocks. The other terms use fewer distinct indices, giving a finite induction. It works simultaneously for all slot counts. The initial polynomial is \(P_*=\widetilde Q^{\,2^j}\), with \(2dP_*=0\) in \(R'\). Every slot mod two has weight at most \(L\).

The correcting symbols at step \(s\) lie in the multiplicatively closed cone \[
 \mathcal C_s=\{T^a\rho^i:a\ge1,\ i\ge0,\
          i/a\le q/(2h_s),\ a=1\Longrightarrow i=0\}.
\] All good roots lie in \(\mathcal C_0\). For \(a\ge2\), use \(a+2i\le L/2^j\), giving \(i/a\le q/2^{j+1}-1/2\) when such an \(a\) exists. Products arising in the injection formula remain in the same cone.

For \(s=1,\ldots,j-1\), assume that all symbols lie in \(\mathcal C_{s-1}\), and in every slot the terms of weight \(>L\) after multiplication by that slot's \(\psi=1-2\rho^q\) vanish modulo \(2^s\). In a moment polynomial first treat every symbol in every slot as independent. The equation \(2dP_*=0\) implies that each exponent in any term of coefficient valuation at most \(s\) is divisible by \(h_s\), and by \(2h_s\) at valuation at most \(s-1\). Substituting the monomials preserves the assertion. In a slot multiplied by \(-2\rho^q\), an otherwise empty monomial has weight \(L\), hence is never an excess term. Otherwise its \(h_s\)-th root changes from \(g^2\) to \[
 T^{2a}\rho^{2i+q/h_s}\quad(g=T^a\rho^i\in\mathcal C_{s-1}).
\] If \(a=1\), its new slope is \(q/(2h_s)\). If \(a\ge2\), its new slope is at most \(q/(4h_s)+q/(4h_s)=q/(2h_s)\). Thus every nonconstant slot in every surviving excess term is the \(h_s\)-th power of a monomial in \(\mathcal C_s\).

For clarity we give the algebra used to make a single correction for all slot counts. Choose a uniform bound \(D_*\ge(j+1)L\) for all single-slot weights at this stage, increasing it as necessary. Such a bound exists because \(P_*\) has finite degree and finite symbol set. Work in the coefficient algebra over \(R'\) of \[
 Z=1+\sum_{0<\operatorname{wt}(b)\le D_*} x_b b,
                        \qquad Z^2=1 ,
\] including pure \(\rho\)-powers in the monomial list. The coefficients of \(\mathcal M_l(P_*)\) give a linear functional \(\Lambda(x_{b_1}\cdots x_{b_l})\) on this algebra. Indeed \(2dP_*=0\) implies invariance under even translations by expansion of each monomial using \(2^{t-1}\binom{a'-1}{t-1}/t\in R\) for \(1\le t\le a'\). Setting two slots equal thus removes both, proving annihilation of the root equation and all its monomial multiples. Empty slots are removed by evaluation at zero.

Write \(y_b=[b](\psi Z)\) and let \(I\) be generated by the excess \(y_b\) of weight \(L<\operatorname{wt}(b)\le D_*\). The higher \(y_b\) also lie in \(I\). Modulo \(I\) the coefficient recursion determines \(Z\) through weight \(D_*\) as the truncation of \(\psi^{-1}(\psi Z)_{\le L}\), whose weight is at most \((j+1)L\). From \((\psi Z)^2=\psi^2\) the \(b^2\) row gives \(y_b^2\in2I\) for each excess \(b\), since every other split of \(b^2\) has at least one excess term. Likewise all \(x_b^2\) lie in twice the algebra. The special algebra is freely truncated in the \(x_b\).

By induction \(\Lambda(I)\subseteq2^sR'\). On each squarefree monomial containing a high variable \(x_b\), replace one such factor by \(y_b\), evaluate \(\Lambda\), divide by \(2^s\) and take its binary digit. This is independent of the chosen high factor since \(y_bx_c-y_cx_b\in2I\) for high \(b,c\). Repeated factors give zero because \(y_bx_b\in2I\) and \(x_c^2\) is even. Set the value on monomials with no high variable to zero. This defines a functional \(\lambda_s\) on the special algebra whose restriction to reductions of all \(z\in I\) is \(\Lambda(z)/2^s\bmod2\). The slot calculation proves that each nonzero dual monomial uses indices that are \(h_s\)-th powers of distinct roots in \(\mathcal C_s\). Apply the same injection construction to those roots and sum the resulting polynomials over \(k\), obtaining \(Q_s\). The moments of \(Q_s^{h_s}\) equal precisely the moments of \(\lambda_s\), with no new terms beyond the bound. Replace \[
            P_*\ \longleftarrow\ P_* +2^s\widetilde Q_s^{\,h_s}.
\] Modulo \(2^{s+1}\), the corrected excess terms vanish since \(\psi\) acts as one on the last digit. Also \(2\cdot2^s h_s=2^{j+1}\), so the differential condition is preserved. This completes the induction.

The last cone satisfies \(i/a\le q/4\). Upon substituting the actual functions on \(C\), each correcting root has order \(Ma-4i\ge a>0\) at \(y\) and pole order \(Ma+(2M-1)i\le M(a+2i)\) at \(x\). The actual moments therefore specialize at a basepoint slot to deletion of the slot and satisfy the true moving bound through precision \(2^j\). Choose a sufficiently large effective bound \(E\ge\mathcal D\), supported after reduction on \(x,\ell\), to contain all moment terms at precision \(2^{j+1}\). Such a bound can be made by adding large fixed multiples of \(x,\ell\) to \(\mathcal D\). Pairing with the actual section coordinates gives a functional on the single-label large-bound algebra \(A_E\), since the same coincident-slot identity proves the root equation with all its multiples. Extraction of arbitrary other-slot coefficients proves it takes the ideal \(I_E\) cutting out \(\mathcal D\) into \(2^jR'\).

For the last digit use the free splitting of normalized sections from \(\mathcal D\) to \(E\), with extra variables \(z_i\) for complementary sections. Nonspeciality gives base change for both and for their doubles. The squares of the complementary functions are linearly independent modulo the smaller doubled space on the special fibre, because taking a square root of a relation and comparing all pole orders would put a complementary combination in the smaller space. Lift the extracting rows integrally. The root equation then gives \(z_i^2\in2I_E\) since every other term after extraction involves a complementary coordinate and a factor of two. Therefore \(I_E\cap2A_E=2I_E\). Indeed any element of \(I_E\) reduces modulo \(2I_E\) to a sum of squarefree monomials containing a complementary variable. These monomials are linearly independent modulo \(2A_E\). Consequently the binary functional \(\Lambda|_{I_E}/2^j\bmod2\) extends to the entire special algebra. Subtract its \(2^j\) multiple. The resulting functional descends to \(P\) at precision \(2^{j+1}\) and has the same mod-two moments.

Its mod-two reduction factors through \(J_j(P)\), because a functional to \(R'\) takes elements killed by \(2^j\) into \(2R'\). By construction its moments are the injective assignments of the actual \(f^{2^j}\) with \(f\in E_0\). These functions are independent. In the expansion of \(U|_{J_j(P)}\) this is exactly the dual functional extracting the squarefree product indexed by \(E_0\). The empty product is detected by augmentation. This proves independence of all the good squarefree products, completing Theorem M.1.

At level one the new generator \(a_1=[X_1]_1\) differs from \(a_{1,T}\) by multiplication by a unit with augmentation one. At later levels \(a_j=a_{j,T}\). In a truncated algebra the corresponding cotangent basis again generates, and comparing dimensions gives the direct factor asserted in Theorem M.1.

\paragraph{A closed dimension check}\label{a-closed-dimension-check}

For \(j\ge2\) and \(d=2^{r-j}\), there is the root \(T\) and, for each \(2\le l\le d\), precisely \(\lfloor l/2\rfloor\) roots with \(a=l-2i\ge2\). All satisfy the order condition since \(l\le q/2\). Consequently \[
 |G_j|=1+\lfloor d^2/4\rfloor,\qquad
 \dim_k J_j(P)=2^{1+\lfloor d^2/4\rfloor}.
\] In level one keep the finite count \(|B_1|=\sum_{l=1}^q(1+\lfloor(Ml-1)/N\rfloor)\). At \(r=2\) the two positive layers have dimensions \(4,2\), and at \(r=3\) they have dimensions \(2^{|B_1|},4,2\). The first missing higher-layer generators occur for \(r=4\), at the second layer.

\section{Exact saturation and every column lift}\label{exact-saturation-and-every-column-lift}

\subsection{A closed finite-height lifting theorem with all marked fibres}\label{a-closed-finite-height-lifting-theorem-with-all-marked-fibres}

This result uses the free square-zero factor of the moving main label in Appendix M and the geometric signals of Appendix C. The subclass specified below allows arbitrary height, arbitrary ideals in the full coefficient-layer algebras, including the unit ideal, and arbitrary mixtures of depths within each column.

\subsubsection{A common coefficient system and a single distinguished moving label}\label{a-common-coefficient-system-and-a-single-distinguished-moving-label}

Use one distinguished main label with coordinate algebra \(P\), and on the same curve take any number of independent further main labels and fixed labels of heights \(\le r\) as in Appendix C. Denote the coordinate algebra of those further labels by \(B\), allowing \(B=R\), and write \[
 A=P\otimes_R B,\qquad F_j=J_j(B),\qquad
 \tau_j:F_j\twoheadrightarrow F_{j+1}.
\] The tensor product represents the independent choices of precisely these labels on the one curve. All assertions below concern that geometric family.

Put \(a_j=[X_j]_j\), \(D_j=2^jX_j\) for \(1\le j\le r\). The coefficient descriptions and the chain give \[
 J_j(A)=(R_j\oplus a_jR_j)\otimes_k F_j,\quad
 a_j^2=0,\quad 2D_j=0,\quad
 D_j X_j=D_{j+1}\ (j<r),\quad D_t X_j=0\ (t>j).
\] Here \(R_j\) is a truncated polynomial algebra, possibly \(k\). At \(j=r\) the rule \(D_rX_r=0\) follows from the square-zero class of \(X_r\) and \(2^{r+1}N_A=0\). Set \[
 V=\bigoplus_{j=1}^r e_j F_j,\qquad V_{\ge j}=\bigoplus_{t=j}^r e_tF_t,
 \qquad \eta(v)=\sum_{j=1}^r D_j\widehat v_j .
\] Each \(\widehat v_j\) is an arbitrary lift in \(B\). The map \(\eta\) is well defined because \(D_j\) kills \(2A+A[2^j]\). It is injective by looking at the first nonzero layer, where the map \(v_j\mapsto a_j\otimes v_j\) is injective. The \(B\)-action factors through \(F_1\), acting on each \(F_j\) via the transitions. All vectors are geometrically reportable since \(D_j=S X_1\cdots X_{j-1}\), and all \(J_1(A)\)-multipliers and sums are attained by Appendix C. Restrict the output signals to \(\eta(V)\) and allow the full ideal they generate in the ambient algebra \(A\).

\subsubsection{Saturation carries precisely the full ambient multiplier constraints}\label{saturation-carries-precisely-the-full-ambient-multiplier-constraints}

Let \(W\) be the \(F_1\)-span of any list of columns in \(V\), and \(K=A\eta(W)\). Define \[
 W_1=W,\qquad
 H_j=\operatorname{pr}_j W_j,\qquad
 W_{j+1}=(W_j\cap V_{\ge j+1})+e_{j+1}\tau_j H_j
       \quad (j<r).
\] Each \(H_j\) is an ideal of \(F_j\). Put \(W_{r+1}=0\). Then \[
 \boxed{
 K\cap 2^jA=A\eta(W_j),\quad
 I_j=a_jR_j\otimes H_j,\qquad
 \eta^{-1}(K)=W^{\rm sat}:=W+\sum_{j<r}e_{j+1}\tau_j H_j .}
\]

Proof. The initial step holds since all signals are even. For a given step write a typical element of \(A\eta(W_j)\) as \(\sum_i t_i\eta(w_i)\) with \(\operatorname{pr}_j w_i=f_i\). Write \([t_i]_j=b_i+a_j c_i\) in the free square-zero factor, where \(b_i,c_i\in R_j\otimes F_j\). Terms in \(2A+A[2^j]\) kill the entire tail \(V_{\ge j}\), so any chosen lifts suffice. Its leading term is \(a_j\sum_i b_i f_i\), which gives the formula for \(I_j\).

If this term vanishes, then \(\sum_i b_i f_i=0\). Expand \(b_i=\sum_\lambda r_\lambda b_{\lambda i}\) along a \(k\)-basis of \(R_j\) with \(b_{\lambda i}\in F_j\). Each \(\sum_i b_{\lambda i} f_i=0\). Lift the \(b_{\lambda i}\) to \(B\). Multiplying the omitted tail coordinates uses precisely the higher transitions from \(F_j\). Hence the contribution of each such row is a lift of \(r_\lambda\) times \(\eta\) of a column in \(W_j\cap V_{\ge j+1}\). The contribution of \(a_j c_i\) at \(j<r\), using \(X_j\) as an actual lift of \(a_j\), is exactly a multiple of \(D_{j+1}\widehat{\tau_j f_i}\). This is because \(X_j\) kills every higher column and \(X_j D_j=D_{j+1}\). The corresponding term is zero at \(j=r\). Conversely at \(j<r\) these last columns are obtained by multiplying the original columns by \(X_j\), and the cancelled rows are already in \(A\eta(W_j)\). This proves the recursion for the intersections. No multiplier was discarded. Each \(W_j\) belongs to \(\eta^{-1}(K)\). Their sum equals the displayed \(W^{\rm sat}\) by the recursion. If \(v\in V_{\ge j}\) has image in \(K\), its \(j\)-coordinate belongs to \(H_j\). Indeed its leading term is \(a_j\otimes v_j\) and one can apply the augmentation on \(R_j\) after removing the free factor \(a_j\). Subtract a member of \(W_j\) with this coordinate, and proceed to \(j+1\). This proves equality and yields \(\eta^{-1}(K)\cap V_{\ge j}=\sum_{t\ge j}W_t\). In particular saturation is idempotent and order preserving. It is characterized on an \(F_1\)-submodule \(W\) by \[
   v\in W\cap V_{\ge j}\ \Longrightarrow\
                e_{j+1}\tau_j v_j\in W\qquad(j<r).
\] This also shows that the actual ambient ideals generated by the columns are in order-preserving bijection with saturated submodules.

\subsubsection{An intrinsic condition for a single prescribed quotient}\label{an-intrinsic-condition-for-a-single-prescribed-quotient}

Specify any list of ideals \(H_j\subseteq F_j\), including zero and the unit ideal. The requested quotients have precisely the kernels \(a_jR_j\otimes H_j\) in the given common source. The following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  They are the comparisons of one actual marked joint quotient formed from the specified columns.
\item
  They are the kernels of one augmented quotient of the given \(A\), even if its kernel is allowed to be an arbitrary integral ideal.
\item
  The prescribed ideals satisfy \(\tau_j H_j\subseteq H_{j+1}\) for every \(j<r\).
\end{enumerate}

Indeed, for 2 to imply 3 take \(h\in H_j\) and any kernel element with leading class \(a_j\otimes h\). This element is \(D_j\widehat h+2^{j+1}z\). Multiplication by the same integral \(X_j\) gives \(D_{j+1}\widehat h\) exactly, since \(2^{j+1}X_j=0\). Thus \(\tau_j h\in H_{j+1}\) by the next free factor. Conversely 3 makes \(\bigoplus_j e_j H_j\) a saturated space of columns. Section N.1.2 gives the exact comparison kernels, and Appendix C gives the actual marked arms. The first assertion implies the second directly.

All ordinary adjacent layer squares commute for every choice of these ideals because \(a_j\mapsto0\). The extra inclusion in 3 is therefore independent of that elementary compatibility. For example \(r=2\), \(B=R\), \(H_1=k\), \(H_2=0\) is impossible. Each layer is individually realized on the same curve with the same basic marks, by the columns \(S\) and zero respectively. The raw maps agree modulo two, and the entire adjacent square of layer quotients commutes. Yet \(X_1 S=4X_2\) enforces the second-layer diagonal obstruction. This necessity applies to any quotient of this actual source.

\subsubsection{Every integral lift and every marked joint diagram of columns}\label{every-integral-lift-and-every-marked-joint-diagram-of-columns}

Assume condition 3 of Section N.1.3, put \(\tau_0H_0=0\). All saturated submodules with prescribed leading ideals are obtained from \(j=r\) down to \(1\). Starting with \(W_{>r}=0\), choose independently at the current step a map \[
 \boxed{\quad
 \varphi_j\in \operatorname{Hom}_{F_1}\left(
 H_j/\tau_{j-1}H_{j-1},\
 V_{\ge j+1}/W_{>j}\right).
 \quad}
\] Set \[
 W_{\ge j}=
 \{e_jh+v:h\in H_j,\ v\in V_{\ge j+1},\
       v\bmod W_{>j}=\varphi_j(h\bmod\tau_{j-1}H_{j-1})\}.
\] Then use \(W_{>(j-1)}=W_{\ge j}\). This is the inverse-image graph at each step. It gives an \(F_1\)-submodule by linearity, with the prescribed tail kernel and leading image. Its inclusion of the pure vectors \(e_j\tau_{j-1}H_{j-1}\) is exactly the vanishing on the displayed denominator. Hence the output is saturated. Conversely any saturated \(W\) gives these maps uniquely by taking the tail class of a lift of each \(h\), independent of the lift. This proves a bijection. Distinct choices give different ideals in the actual \(A\) by Section N.1.2. A given tail affects the next Hom space, so this recursion does not presume a constant product of dimensions.

For a fixed \(W\), the common marks are precisely \[
                 f+W^{\times b}\subseteq V^{\times b}.
\] The corresponding integral quotient is \(A/A\eta(W)\), with \(y_\nu\) mapped to \(\eta(f_\nu)\) modulo \(A\eta(W)\). This accounts for \[
           2^{\,b\sum_j(\dim_kF_j-\dim_kH_j)}
\] marks for each integral ideal, counting as distinct the augmented objects with different fixed common maps. The augmentation index is \[
         |N_A|/|N_{A/A\eta(W)}|=
                      2^{\,\sum_j(\dim_k R_j)(\dim_kH_j)}.
\] Indeed \(\eta^{-1}(A\eta(W))=W\), and Section N.1.2 computes every graded dimension.

For a marked arrow, test \(W\subseteq W'\) and \(f-f'\in (W')^{\times b}\). For a joint diagram of specified objects with a nonempty set of inputs, choose any input \(i_0\). Its joint saturated submodule is \[
 \left(\sum_i W_i+
        \sum_{i,\nu}F_1(f_{i,\nu}-f_{i_0,\nu})\right)^{\rm sat}
\] and its mark is the class of \(f_{i_0}\). These formulas follow from the actual common source, since the integral joint kernel is the sum of its integral input kernels and the differences of all reports. Equality of the resulting saturated modules is equivalent to equality of the original ambient kernels. Thus the downward graphs, the allowed mark cosets, and the displayed containment and saturation tests constitute a terminating necessary and sufficient test for arbitrary finite collections of prescribed layer quotients, actual marked inclusion arrows and joins in this class. All tests take place in the one specified module diagram. A positive result gives raw arm tuples and the simultaneous bounded-pole realization by Appendix C. The list of raw arms can be restricted in advance, and constraints on which raw indices belong to each specified joint can be tested by the same formula. This classification of the entire fibre is relative to the column choice. The statement in Section N.1.3 testing one list of layer ideals even against arbitrary ambient ideals has the wider quantifier explicitly indicated there.

\subsubsection{Exact generator count from the columns}\label{exact-generator-count-from-the-columns}

Let \(W\) be saturated and \(K=A\eta(W)\). With \(\mathfrak n=\ker(F_1\to k)\), define \[
 W_{\rm rad}
   =\mathfrak n W+\sum_{j<r}e_{j+1}\tau_j H_j .
\] Then \[
 \boxed{\ \mu_A(K)=\dim_k(W/W_{\rm rad})\ } .
\] Indeed multiplication by integral \(X_j\) obtains every pure propagated column from its lower witness, and \(\mathfrak n W\) lifts to products by augmentation elements of \(B\). This shows \(\eta(W_{\rm rad})\subseteq\mathfrak m_AK\), where \(\mathfrak m_A=2A+N_A\). Conversely write \(\mathfrak p=N_PA\), the ideal coming from the distinguished factor. Since \(2K=0\), every element of \(\mathfrak m_AK\) lies in \(\eta(\mathfrak n W)+\mathfrak pK\) by decomposing coefficients according to \(A=B\oplus\mathfrak p\).

Put \(K_j=A\eta(W\cap V_{\ge j})\). If \(v\in W\cap V_{\ge j}\) and \(\eta(v)\in\mathfrak pK_j\), the \(j\)-th coefficient of \(v\) is zero, since the leading terms in \(\mathfrak pK_j\), after removing the factor \(a_j\), have zero projection under the augmentation of \(R_j\). In the cancellation proof of Section N.1.2, the non-\(a_j\) rows then involve only the augmentation basis of \(R_j\), which can be lifted in \(\mathfrak p\). The remaining \(a_j\)-rows are multiples of \(D_{j+1}\tau_jH_j\). Splitting each of their multipliers into its \(B\)-part and \(\mathfrak p\)-part gives \[
   \eta(v)\in\mathfrak pK_{j+1}+\eta(e_{j+1}\tau_jH_j).
\] At \(j=r\) the second term is zero. Subtract these pure propagated columns in turn. Injectivity of \(\eta\) at the final step proves that every element in \(W\) mapping into \(\mathfrak m_AK\) belongs to \(W_{\rm rad}\). The map of \(W\) onto \(K/\mathfrak m_AK\) is surjective since its image generates the ideal. This proves the formula.

Consequently the minimum number of \(b\)-slot arms for \((W,f)\) is \(1+\lceil\dim_k(W/W_{\rm rad})/b\rceil\). A basis of that quotient supplies actual generators after applying \(\eta\), by Nakayama. Its lifts in \(W\) can be used as differences of reports in successive blocks. The converse holds since each arm after the first contributes at most \(b\) generator columns.

\subsubsection{Width and the sharp number of tests for a common witness}\label{width-and-the-sharp-number-of-tests-for-a-common-witness}

Suppose the \(F_j\)'s have truncated nested variable sets \(B'_1\supseteq\cdots\supseteq B'_r\), with \(\tau_j\) keeping the surviving variables and setting the rest to zero. This always holds after a compatible choice of variables for the coefficient systems of Section N.1.1. Indeed all their layers are truncated algebras by the single-label theorem for fixed poles and Appendix M for moving labels. Starting at \(r\), lift a cotangent basis along the surjective maps, then complete it by cotangent classes in the kernel. A class in the cotangent kernel may be represented by an actual kernel element by subtracting a lift of its decomposable image. Each coordinate squares to zero and a cotangent basis generates the finite local algebra. Its dimension gives independence of the resulting squarefree monomials.

Form the finite ordered set \[
  \mathcal P=\{(j,S):1\le j\le r,\ S\subseteq B'_j\},
 \qquad (j,S)\le(k,T')\quad\Longleftrightarrow\quad
                         j\le k,\ S\subseteq T'.
\] Write \(w\) for its width, the maximum size of an antichain. Then \[
 \boxed{\begin{gathered}
 \max_{W=W^{\rm sat}}\mu_A(A\eta(W))=w,\\
 \mathrm{Helly\ number\ of\ the\ marked\ column\ objects}=w+1.
 \end{gathered}}
\]

Indeed order the basis of \(V\) by lower layer index first, then by a fixed lexicographic monomial order restricted to the layer. Use the first nonzero coordinate as leading term. The number of distinct leading terms is the dimension by elimination. Leading terms of a saturated \(W\) are upward closed. Multiplication by a fresh surviving variable preserves the leading monomial order on all nonzero products. If the leading monomial survives one further transition, saturation includes the column \(e_{j+1}\tau_j v_j\) with that same leading monomial in the next layer. The same arguments put all strict descendants of the leading terms of \(W\) in the leading terms of \(W_{\rm rad}\). Indeed every same-layer increase is a multiple by the augmentation of \(F_1\), and every vertical step is a forced pure propagated column. It follows from Section N.1.5 that \(\mu_A\) is bounded by the number of minimal leading terms, at most \(w\). The monomial span of the upward closure of any maximum antichain attains equality, since its radical in Section N.1.5 is precisely the span of all strict descendants.

A common witness retaining the whole basic algebra and allowed reports exists exactly when the affine sets \(f_i+W_i^{\times b}\) have a common tuple. For a deletion-minimal empty family of size \(l\), take \(x_i\) satisfying all requirements except the \(i\)-th. For \(i<l\) choose a coordinate \(v_i\) of \(x_i-x_l\) outside \(W_i\). That coordinate belongs to every \(W_j\) with \(j<l,\ j\ne i\). By saturation and Section N.1.2, \(\eta(v_i)\) lies outside the ambient ideal generated by the others. Thus \(\eta(v_i)\), \(i<l\), minimally generate their ideal. By Nakayama and the maximum just proved, \(l-1\le w\). Conversely take \(W\) attaining the bound. Every inverse image of a linear subspace of \(W/W_{\rm rad}\) is an \(F_1\)-submodule containing the forced propagation columns, hence saturated. In a fixed basis of this quotient, impose \(w\) coordinate-zero equations and the affine equation that the sum is one on the first coordinate of the output tuple. Use the corresponding inverse-image direction in every output and translate only the first output. These cosets are deletion-minimal empty and realized on the single curve by Section N.1.4. This also proves the exact maximum \(1+\lceil w/b\rceil\) for the minimum number of raw arms.

When \(d_j=|B'_j|\) satisfy \(d_j\ge2d_{j+1}\) and \(d_r\ge1\), the width has the closed value \[
                w=\sum_{j=1}^r \binom{d_j}{\lfloor d_j/2\rfloor}.
\] The upper bound follows by restricting an antichain to the individual Boolean lattices. For equality select the middle subsets of size \(\lceil d_j/2\rceil\) at \(j<r\) and \(\lfloor d_r/2\rfloor\) at \(r\). Their sizes strictly decrease. To verify this, \(\lceil d_j/2\rceil\ge d_{j+1}>\lceil d_{j+1}/2\rceil\) if \(d_{j+1}\ge2\). The case \(d_{j+1}=1\) occurs only at the final step, when the chosen final size is zero. The hypotheses hold for any combination of the further basic labels in Section N.1.1 with at least one of height \(r\). For a fixed label the number of roots is a partial sum of a nondecreasing sequence, with the upper index halved for the next layer. For a moving label, use the dimensions in Appendix M and the inclusion of the analogous good-root list at layer one.

\subsubsection{A uniform persistent coefficient algebra and an explicit central coefficient}\label{a-uniform-persistent-coefficient-algebra-and-an-explicit-central-coefficient}

As a second choice use \(n\) long fixed basic labels for \(B\). The final layer \(F=J_r(B)=k\langle z_1,\ldots,z_n\rangle\) has one generator per label. Choose actual augmentation lifts in \(B\) of these generators. At each preceding layer these lifts give a copy of \(F\) split by transition to the final layer. Truncatedness makes the assignments homomorphisms, and the retraction ensures injectivity. Choose the remaining truncated generators at each layer in the kernel of this retraction, by the cotangent argument of Section N.1.6. Restrict the permitted columns to \(V=F^r\).

The proofs of Sections N.1.2--N.1.4 apply verbatim with each \(F_j=F\), all \(\tau_j\) the identity, and the extra spectator variables absorbed in \(R_j\). To check the ambient multipliers in that argument, each layer is free over the selected \(F\). A coefficient in \(F\) used in a syzygy is lifted by evaluating a squarefree representative at the fixed lifts. Its action on every higher column is exactly the original element of \(F\) through the selected copies, regardless of the choice of representative at integral precision. In Section N.1.5 replace \(\mathfrak p\) by the kernel of \(A\to B\to J_r(B)=F\) using augmentation on \(P\). This ideal has in each \(J_j(A)\) exactly the kernel of the chosen projection to \(F\), because the projection factors through \(J_j(A)\). Splitting any coefficient into a chosen \(F\)-lift and a term in \(\mathfrak p\) gives the same cancellation argument. Its \(\mathfrak p\)-part involves only augmentation monomials of \(R_j\) after removal of the \(a_j\) term. Thus there is no loss of information from the nonselected coordinates of the ambient source.

The exact ideals now satisfy \(H_1\subseteq\cdots\subseteq H_r\) in a single truncated coefficient algebra. The poset \(\mathcal P\) is the product of an \(r\)-element chain and the Boolean lattice on \(n\) symbols. Its width and the corresponding Helly number are \[
 \boxed{\ 
 w=[z^{\lfloor(n+r-1)/2\rfloor}]
             (1+z+\cdots+z^{r-1})(1+z)^n,\qquad \operatorname{Helly}=w+1 .
 \ }
\] For completeness, an \(a\)-by-\(b\) product of two finite chains decomposes into symmetric chains by taking the bottom edge and the right edge as one chain and applying the same construction to the remaining rectangle. The midpoint rank is unchanged. Applying the rectangle step to products of the chains already obtained gives a symmetric chain decomposition of the entire poset. Each chain intersects a middle level once, giving both the upper bound on antichains and the matching middle level. Only this combinatorial step invokes the classical product-of-chains phenomenon. The equality in this note concerns the actual marked column category on the single curve.

The single-height marked category in \cite{LLMarked} prescribes kernels inside the top slice \(2^sN_A\), which changes only layer \(s\). Here columns can mix different integral orders and the successive intersections with powers of two retain all carry-generated constraints.

\section{The readable module in every finite height}\label{the-readable-module-in-every-finite-height}

\subsection{Multiple principal directions and explicit multiplication}\label{multiple-principal-directions-and-explicit-multiplication}

The algebraic argument first assumes the stated truncated-layer hypotheses. The precise moving-source theorem in Appendix M establishes the indicated geometric specialization. The abstract splitting procedure and the two-layer result do not require the higher-height specialization.

Let \(A\) consist of \(n\) independent main labels on the same covering curve of the cross-layer source at height \(r\ge2\). Assume \(S_j=J_j(A)\) is truncated polynomial on \(d_j\) variables. The marks \(X_{j,i}\in N\), \(1\le j\le r,\ 1\le i\le n\), satisfy \[
 2^{j+1}X_{j,i}=0,\qquad X_{j,i}^2=2X_{j+1,i}\quad(j<r),
 \qquad a_{j,i}=[X_{j,i}]_j.
\] The \(a_{j,i}\) have independent cotangent classes and die in \(S_{j+1}\). These last assertions and the readouts \(D_{1,i}=2X_{1,i}\) are proved in Appendix R. Put \(D_{j,i}=2^jX_{j,i}\). The module \(M=\sum_i AD_{1,i}\subset E\) is geometrically readable by the transfer and multiplier proof (R.19), (R.21) and (R.23) in Appendix R. Each \(D_{j+1,i}=D_{j,i}X_{j,i}\) is available. Private words report every tuple in \(M^b\) on this curve with common \(C=A[y_\nu]/(2y_\nu,y_\nu^2)\).

Choose \(Z_\rho\in N\) of heights \(h(\rho)\in[1,r]\), including \(Z_{(j,i)}=X_{j,i}\), so that \(2^{h(\rho)+1}Z_\rho=0\) and \(\{[Z_\rho]_j:h(\rho)\ge j\}\) is a full coordinate set for \(S_j\). Start at \(r\) and descend. The higher variables have independent images in the cotangent space. Add a basis for the cotangent kernel of \(S_j\to S_{j+1}\), including the independent \(a_{j,i}\). Such classes can be represented in the actual kernel since the square of the maximal ideal maps onto the square of the next maximal ideal. For their lifts, membership in \(2A+A[2^{j+1}]\) permits subtracting an even augmented element to get a lift killed by \(2^{j+1}\). The resulting generators are truncated coordinates by nilpotence and dimension. No compatible complements are presupposed.

Let \(P_j=\{(j,i):1\le i\le n\}\). The following elements form a basis of \(M\). \begin{equation*}
 e_{j,B}=2^j\prod_{\rho\in B}Z_\rho,\quad
 B\subseteq\{h\ge j\},\quad B\cap P_j\ne\varnothing. \tag{P19}
\end{equation*} Independence follows by taking the least height in a relation and reading distinct squarefree monomials in \(S_j\). All the elements are multiples of \(D_{j,i}\), and they include the generators \(D_{1,i}\). Stability under \(Z_\rho\) follows from the rules below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(h(\rho)<j\), the product is zero.
\item
  If \(h(\rho)\ge j\) and \(\rho\notin B\), insert \(\rho\).
\item
  If \(\rho\in B\setminus P_j\), the product is zero because a factor \(D_{j,i}\) remains and kills \(Z_\rho^2\in2A+A[2]\).
\item
  If \(\rho=(j,i)\in B\), remove it and insert \(X_{j+1,i}\) at height \(j+1\) by \(D_{j,i}X_{j,i}=D_{j+1,i}\). Any remaining variable below the new height forces zero. If the arriving factor is already present, repeat the rule on the same index \(i\). An overflow beyond \(r\) is zero because \(2^rX_{r,i}^2=0\) by its square in \(S_r\) and the augmentation exponent.
\end{enumerate}

The rules prove spanning. A single multiplication can skip several heights. The initial monomial independence and \(D_{l,i}\in AD_{j,i}\) for \(l\ge j\) give \begin{equation*}
 M\cap2^jN=\sum_i AD_{j,i},\qquad
 \operatorname{in}_j(M\cap2^jN)=(a_{j,1},\ldots,a_{j,n}),\qquad
 \dim_k M=\sum_{j=1}^r(2^{d_j}-2^{d_j-n}).\tag{P20}
\end{equation*} These matrices supply all inputs for (P15)--(P18). At \(r=2\) this is all of \(E\). At larger \(r\), no impossibility for outputs outside the readable submodule follows from its restriction alone.

The geometric hypothesis used for (P19)--(P20) is precisely the truncatedness part of the moving-layer theorem (Appendix M) on each of the \(n\) basic factors. No simultaneous choice of complements \(R_j\) is used. Its explicit dimensions are needed for the numerical capacity simplification in Appendix P. The module \(M\) in (P20) is generated by the specified \(2X_{1,i}\); the theorem does not assert that every additional normalized label has all its differences in \(M\).

Indeed under those dimension formulas \(M\) is strictly smaller than \(E\) at every \(r\ge3\). We have \(d_2\ge2n\) and \(d_1\ge2d_2\), so \(d_1-n>d_2\). The leading image of \(E\) in the first layer has dimension \(2^{d_1}-2^{d_2}\) by (P2), while that of \(M\) has dimension \(2^{d_1}-2^{d_1-n}\) by (P20). This strict inequality distinguishes a genuine obstruction within the stated mark system from any conjectured obstruction for an enlarged mark system.

\section{Sharp finite-height capacity}\label{sharp-finite-height-capacity}

\subsection{Exact width in the readable module and uniform resource bounds}\label{exact-width-in-the-readable-module-and-uniform-resource-bounds}

Assume the hypotheses preceding (P19) and \(d_j\ge2d_{j+1}\) for \(1\le j<r\), \(d_r=n\). The numerical hypotheses follow from the exact geometric counts of Appendix M. For \(d=2^{r-j}, j\ge2\) the per-label count is \(1+\lfloor d^2/4\rfloor\), whose value at \(d\ge2\) is at least twice its value at \(d/2\). At \(j=1\), put \(q=2^{r-1}\). The list with \(l=1,i=0\) or \(2\le l\le q,\ 0\le i\le\lfloor(l-2)/2\rfloor\) is included in the first-layer list because \((q+1)(l-2i)-4i>0\). Its size is \(1+\lfloor q^2/4\rfloor\), proving the remaining inequality.

Set \(\ell_j=\lceil d_j/2\rceil\) when \(n\ge2\) and \(\ell_j=\lfloor d_j/2\rfloor+1\) when \(n=1\). Then \begin{equation*}
 \boxed{\delta(M)=\sum_{j=1}^r
 \left(\binom{d_j}{\ell_j}-\binom{d_j-n}{\ell_j}\right).}\tag{P21}
\end{equation*} Here \(\delta\) is the maximum of the minimum numbers of generators of submodules over \(S_1\).

For an upper bound filter any submodule \(K\) by intersections with the levels. A set of generators for each successive initial ideal lifts jointly to a generating set of \(K\) by descending induction. Its \(j\)-th initial ideal is an ideal in a truncated algebra on \(d_j\) variables contained in \((a_{j,1},\ldots,a_{j,n})\). Passing to an initial monomial ideal does not decrease the minimal number of generators, by the initial-ideal argument in (P14). Its minimal supports are an antichain in \((\mathcal B_n\setminus\{\varnothing\})\times\mathcal B_{d_j-n}\), where \(\mathcal B_m\) denotes the Boolean lattice. For \(n\ge2\) take a symmetric chain decomposition of \(\mathcal B_n\) and remove its empty set. This leaves chains with centres \(n/2\) or \((n+1)/2\). Multiply with a symmetric chain decomposition of the second lattice. A rectangle made of two chains decomposes into saturated chains with centre the sum of their centres by peeling off its bottom side and right side and repeating. This rectangle procedure starting with one-coordinate chains also proves the symmetric decomposition used above. Every resulting chain crosses rank \(\lceil d_j/2\rceil\). For \(n=1\) the first factor is a singleton of rank one, hence all chains cross rank \(\lfloor d_j/2\rfloor+1\). The width of each poset is precisely its indicated rank count. Summing gives the upper bound.

For sharpness use the span \(K\) of all (P19) with \(|B|\ge\ell_j\). We have \(\ell_j>\ell_{j+1}\). For \(n\ge2\) this follows from \(d_j/2\ge d_{j+1}\ge2\), and for \(n=1\) from \(\lfloor d_j/2\rfloor+1\ge d_{j+1}+1\). Each nonzero product that stays at \(j\) raises the size by one. A product passing from \(j\) to \(j+k\) removes \(k\) marked factors and inserts one, so the new size is \(|B|-k+1\ge\ell_{j+k}+1\). Thus \(K\) is stable and \(\mathfrak m_1K\) has no contribution in the threshold ranks. Conversely every larger-rank basis vector is obtained by inserting one variable into a smaller support still containing one marked factor. Hence \(K/\mathfrak m_1K\) has exactly the threshold bases. This proves (P21). The sharp Helly number in the actual readable category is \(1+\delta(M)\) by the module-coset argument of (P14). The worst minimum number of raw arms at width \(b\) is \(1+\lceil\delta(M)/b\rceil\).

For clarity about the geometry, let \(D=2^r(2^{r-1}+1)\) be the original main pole degree at \(x\), \(s_1=d_1/n\), and \(g=g_X\). The basic bound has degree at most \(2(D+4)\) since \(\deg\ell\le4\). The multiplier high index is at most \((s_1+1)D\). Each transfer label has degree \(g+1\), a seed auxiliary at most \(g+4\), and a long multiplier label at most \(g+s_1D\). Each named word can use the sum of at most three such bounds, so \(3\max\{2(D+4),g+4,g+s_1D\}\) is a sufficient individual degree bound. Expanding in the \(d_1\) first-layer multiplier generators takes \(O(bn(d_1+1)2^{d_1})\) labels per arm. Private word choices can vary across arms. Uniformity is in \(n,b\) and the number of arms at a fixed finite \(r\).

\section{Geometric details and marked leading-jet transport}\label{independent-geometric-audit-and-leading-jet-transport}

\subsection{Additional proof details for the genus-nine obstruction and marked-jet transport}\label{additional-proof-details-for-the-genus-nine-obstruction-and-marked-jet-transport}

We give additional details for the explicit example and for the use of the single-root fixed-support theorem, moving upper bound and nonspecial-divisor congruence of \cite{LLRoots}.

The first five subsections establish the geometric and arithmetic assertions used in Theorem 3. The sixth proves the negative conclusion even for other integral sources preserving the indicated normalized-root leading terms.

\subsubsection{The curve and the small divisor}\label{the-curve-and-the-small-divisor}

Write \(v=1/u,\ H=1+v^4+v^9,\ \xi=w^2/u^7\). On the overlap where \(v,H\) are units the inverse is \(w=\xi^2u^4/H\). Thus the two finite free cubic charts glue. At \(v=0\) the derivative of \(\xi^3-vH^2\) in \(v\) is a unit. On the affine special chart the derivative in \(u\) is a unit. Properness and flatness give smoothness over \(\mathbf Z_2\). The order-one zero at \(u=0\) gives geometric irreducibility on either fibre. The special differential \(\omega=du/w^2=dw\) has no zeros or poles on the affine chart. Its order at \(y\) is \(20-4=16\), and the nine displayed differentials have distinct orders there. The genus is nine.

At \(x\), \(w\) is a parameter and \(u/w^3\) is a unit with value one, so \(u=z_0^3\) in a new parameter. The local equation \(u^4-2w^2\) gives a distinguished factor of degree twelve. Powers \(1,w,\ldots,w^{11}\) span its completed finite quotient by Nakayama, giving algebraization on the affine chart. The finite subscheme is closed in the proper curve. The Cartier condition at the special support follows by faithfully flat completion, and any non-Cartier locus on this finite subscheme would meet the special fibre. At \(\ell\), the coordinates \(\zeta,1\) specify the \textbf{special} point. For example lift \(u=\widehat\zeta\) with \(\widehat\zeta^2+\widehat\zeta+1=0\), then Hensel lift \(w\equiv1\) with \(w^3=1+2\widehat\zeta\).

The orders at \(x\) of the nine differential numerators are \(0,3,6,9,12,15,1,4,7\). Evaluation of \(u^4,u^5\) on \(\ell\) has rank two, so \(H^1(\overline{\mathcal D})=0\). Both \(H^0(12x)\) and \(H^0(\overline{\mathcal D})\) have dimension six. The congruence lemma at \(j=1\) identifies the mod-four algebras for the moving bound and \(12x+\ell\), inducing the common reduction. This determines \(J_1\) by the additive isomorphism \(J_1\to2A/4A,\ [t]\mapsto 2t\) with induced action. The smaller special bounds at heights two and three are \(3x,x\). Only \(T_0\) in the first and no normalized nonconstant section in the second survive the upper estimate. The need for a separate nonvanishing certificate at height two is genuine.

\subsubsection{All moments at precision eight}\label{all-moments-at-precision-eight}

The functions \(T_0\) and \(h=T_0^2\rho=w/u^4\) vanish at \(y\) and have pole orders \(3,11\) at \(x\). Each factor in any slot of \(M_m\) belongs to the fixed bound \(22x\), hence to \(E_0=\mathcal D+22x\). The zeroth moment is zero, allowed for a linear functional. Slot deletion at \(y\) and deletion of two coincident slots are exact modulo eight. Indeed the binomial coefficients of the difference at degree four are \(8,24,32,16\) after inserting \(2t\), and the coefficients for twice the square are both multiples of eight. Contracting the other slots with coordinate rows checks every monomial multiple of every coefficient of \(U^2-1\).

Modulo four the term \(2h^2\) cancels \(-2\rho^2 T_0^4\) in that slot. Twice a product of distinct \(T_{0,\nu}^2\) gets no correction, and multiplying a term constant in that slot introduces order at most ten. Remaining orders are at most twelve. This is the true small condition since multiplication by \(u^4\psi\) clears the local denominator. No other point contributes excess poles. Splitting \(H^0(\mathcal D)\) inside \(H^0(E_0)\) respects normalization and arbitrary base change by nonspeciality and a full-rank minor on reduction. Consequently \(\Lambda(I)\subset4(\mathbf Z/8)\) for the entire complement ideal.

Choose normalized complementary sections \(h_i\) with variables \(z_i\). The \(\bar h_i^2\) are independent modulo \(H^0(2\overline{\mathcal D})\). A dependence over \(\mathbf F_2\) would give a combination \(\sum c_i\bar h_i\) in the small space, by taking the pole bound of its square. Lift the extracting functionals to vanish on the integral smaller doubled space and pair to the identity on the \(h_i^2\). This is possible by the same minor argument. The remaining terms of the extracted root equations contain a complement variable and a factor of two. Thus \(z_i^2\in2I\). Other variables square into \(2A_{E_0}\). A monomial in \(I\) with any repeated variable vanishes in \(I/2I\), and the remaining squarefree monomials are independent in \(A_{E_0}/2\) by the special root equation. This gives \(I\cap2A_{E_0}=2I\), also in the precision-eight algebra.

The linear form \(\Lambda|_I/4\bmod2\) now extends through the special algebra. Subtracting four times the extension kills the whole ideal while fixing the first moment modulo two. A four-torsion element evaluates into the even subgroup of \(\mathbf Z/8\), so the reduction factors through \(J_2\). Its first moment \(T_0^4\ne0\) proves \(d\ne0\).

\subsubsection{\texorpdfstring{Finite fields and the reading at \(b\)}{Finite fields and the reading at b}}\label{finite-fields-and-the-reading-at-b}

Polynomial remainders in the stated finite field, binary reduction of the displayed evaluation and jet columns, and the truncated cubic at \(b\) give the following exact certificates: the only nonzero relation at \(P_8\) is encoded by 454, both values of \(\eta\) are one, and both combined matrices have rank nine. The coordinates, field polynomials and column lists are given in Appendix G. By Riemann--Roch both low bounds \(F,E\) have exactly one section and zero \(H^1\).

To interpret the division at precision four take a fixed lift \(W\) of the special expansion, regular away from \(x\) with bound \(12x\). On the complement of \(x,\ell\), \(U-W=2H\) identifies \(H\) with a section with \(J_1\)-coefficients by flatness of the curve over the base. The expansions at \(x,\ell\) have finite polar tails in this precision. Multiplication by \(\psi\) at \(x\) gives the asserted bound on \(H-\rho^2 U_1\). The residues of \(Hu^4 G\omega\) at \(x\) equal those of \(U_1G\,du\), since \(u^4\omega\) vanishes to order twelve there. For \(G=1,u\) the residues are \(0,a\) by \(u=z_0^3\). At \(\ell\) writing \(q=[c/2]_1\) gives \(\operatorname{Tr}(\zeta q),\operatorname{Tr}(\zeta^2 q)\), respectively. Their required values \(0,a\) imply \(q=\zeta^2a\).

The principal-part map for \(K-1\) at \(\ell\) is invertible by the low bound \(F\). Its simple equation has invertible linear matrix, since the universal augmented algebra is local and the matrix reduces to the identity. As \(c\) is even and killed by two, \(p=-c/U_0\) kills the two cross terms \(cp,c\Gamma(p)\) and the root equation holds. The simple reading at \(b\) is the trace of \(p\) by applying the residue theorem with \(\eta\omega\) on the special fibre. The coefficients involved are killed by two, so the reduced row suffices integrally. Now \(T_0(\ell)=\zeta^2\) and \(\operatorname{Tr}(\zeta^2)=\operatorname{Tr}(\zeta)=1\), giving \([X]_1=a(1+d')\). The coefficient of \(z_0^{-12}\) in the root equation indeed gives the claimed divided square. The Laurent expansion is finite on the negative side at precision eight. Each nonconstant product in this row lies in the augmentation ideal, killed by eight, so the recovered equality there is integral. Section Q.1.6 gives a second check by regular jets at \(y\).

\subsubsection{The remaining labels, high rows and base change}\label{the-remaining-labels-high-rows-and-base-change}

The divisor \(\Delta'\) is finite étale as \(w^3=3\) over \(u=1\). The equality \(\operatorname{div}((u-1)/u)=\Delta'-3x\) gives the stated spaces including normalization. For the larger fixed bounds the monomial basis at \(3l x\) also works after arbitrary base change. Multiply by \(u^l\) and use the affine monic basis \(1,w,w^2\) over the polynomial algebra in \(u\), with distinct pole orders and unit leading coefficients at \(y\). The fixed-support theorem determines the layers of \(V\), and its order-eight polar row at \(b\) gives \(\widehat\delta^2=0\). Independence means that \(U,V\) may be chosen together on this one curve without any cross equation. Their tensor product represents exactly these choices. Cyclic summands tensor to the shorter length, proving the stated layer product.

The low bound \(E=4b+P_5\) gives the five normalized coordinates of \(Z-1\) and their inverse \(G_j\) even for nonflat test rings. Requiring \(KVZ\) to have no \(b\)-row of order above four yields an invertible square subsystem in orders \(5,\ldots,9\). Its constant vector is precisely \(\sigma\widehat\delta e_5\) in the active case and zero on the neutral arm. The solved ideal is therefore exactly \((\sigma\widehat\delta)\), contained in \(2N_A\cap A[2]\). On this ideal \(K-1\) acts by zero and \(V\) by \(1+P\), \(P=zs^{-2}+\delta s^{-4}\). Write \(M\) for the selected-row matrix of multiplication by \(P\). The product of any two entries with the external \(\delta\) vanishes in the squarefree algebra on \(z,\delta\). Thus the inverse on the inhomogeneous vector reduces to \(1+M\). The first resulting term uses \(G_5\), of pole order at most five, and multiplication by \(V\) raises it to at most nine. The second uses \(G_j\) of orders at most nine and its multiplication by \(P\) is zero by the same degree count. The remaining term \(KV\) alone has order at most five. This proves \textbf{all} orders above nine vanish. The square of the increment and its double vanish, proving the root equation too.

Outside \(b\) the product bound dominates the sum of individual bounds. All inverses and identities have been established in the universal integral algebra. Evaluation in a test algebra preserves them and gives the unique auxiliary solution. Equality of bounded words on the regular open extends as equality in the large containing bound because the effective relative Cartier denominators remain regular on every base change. This also verifies the claim when representing the named words as extra labels.

\subsubsection{Exact ideals and degrees}\label{exact-ideals-and-degrees}

The two choices agree modulo two on \(Z\) and are identical on the basic labels. Joint comparison with the neutral anchor adds just \((2X\widehat\delta)\) or the zero ideal. The first class is \((a\delta)\). The annihilator of \(a\delta\) in the first algebra is \((a,\delta)=([X]_1,\delta)\) by its squarefree basis. All multipliers act on the signal through the first algebra. Thus the entire intersection with \(4A\) is generated by multiplying by \(X,\widehat\delta\), giving \(4D_*\widehat\delta,0\). It contributes \((d\delta)\) at height two. In any integral quotient that kills \(a\delta\) on layer one, \(2X\widehat\delta\) becomes a multiple of four. Multiplying by \(X\), killed by four, forces \(4D_*\widehat\delta=0\), contradicting the neutral upper layer. Also \(\Theta_1\) vanishes on the whole lower ideal since its elements are products of two augmentation elements, both with even square.

The individual degree bounds are \(14,11,12,14\) for \(U,K,V,Z\). For \(UK\) they are \(12+9=21\) or \(14+9=23\). For \(KVZ\) the bound is \(12+8+2+5=27\). If only binary products are named one may also name \(KV\) with sum bound at most \(11+12=23\). The number 27 bounds each label or prescribed product separately.

\subsubsection{Additional result for any integral source with the marked leading terms}\label{additional-result-for-any-integral-source-with-the-marked-leading-terms}

The following test uses only the regular jets of a normalized binary root. Let \(Q\) be any commutative \(\mathbf Z_2\)-algebra, \(\pi:J_j(Q)\to J_{j+1}(Q)\), and \[
 U=1+\sum_{i\ge1} c_i t^i\in Q[[t]],\qquad U^2=1.
\] Suppose the upper increment has finite order \(m>0\) in \(J_{j+1}(Q)[[t]]\). Then \(m=2n\) is even and \[
 \boxed{\quad
 \pi\bigl(\operatorname{Ann}_{J_j(Q)}([c_n]_j)\bigr)
 \ \subseteq\
 \operatorname{Ann}_{J_{j+1}(Q)}([c_{2n}]_{j+1}) .
 \quad}
\] In particular \([c_n]_j\ne0\) and the order of the upper increment is at least twice the order of the lower one.

Indeed an odd leading order \(m\) is impossible. Its coefficient equation says \(2(c_m+\sum_{0<i<m-i}c_i c_{m-i})=0\), contradicting its leading term in the upper layer. For \(m=2n\) put \[
 D=c_{2n}+\sum_{0<i<n}c_i c_{2n-i}.
\] The integral equation gives \(c_n^2=-2D\) and the upper class of \(D\) is \([c_{2n}]_{j+1}\). For any lift \(B\in Q\) of an annihilator element write \(c_n B=2L+C\) with \(2^j C=0\). Multiply by \(c_n\) and then by \(2^j\). The result is \(2^{j+1}(DB+c_nL)=0\), which gives the asserted inclusion because \([c_n]_{j+1}=0\). There is no division in the test ring.

Apply this at \(y\) with \(t=\xi\). Since \(T_0=v=t^3/H^2\) has leading term \(t^3\), the prescribed first increment \(aT_0^2+d'T_0^4\) has leading term \(a t^6\) even after the quotient by \((a\delta)\). The prescribed upper increment \(dT_0^4\) has leading term \(d t^{12}\). The transition preserves \(\delta\), so \(a\delta=0\) forces \(d\delta=0\) by the boxed inclusion, impossible. This conclusion applies to \textbf{any} proposed integral realization carrying the indicated marked leading terms and transition, whether or not it is a quotient of the original \(A\). A basepoint parameter change preserves the orders and multiplies leading coefficients by units, leaving the annihilators unchanged. No claim is made for an unmarked pair of abstractly isomorphic rings with the labelled expansions forgotten.

\section{Geometric input: the moving source, all-slot moments and a uniform readout cover}\label{app:geometric-input}

Fix \(R=\mathbb Z_2\), \(k=\mathbb F_2\), and \(r\ge2\).
Write \(k\langle t_1,\ldots,t_m\rangle=k[t_1,\ldots,t_m]/(t_1^2,\ldots,t_m^2)\).
A label with bound \(D\) is a section of \(\mathcal O(D)\) taking the
value one at the base point and satisfying \(U^2=1\), also after change
to an arbitrary commutative test \(R\)-algebra. In the augmented
representing algebra \(A\) write \(N_A\) for the augmentation ideal and
\(J_i(A)=A/(2A+A[2^i])\), with \([a]_i\) the class of \(a\).
The additive identification of \(J_i(A)\) with \(2^iA/2^{i+1}A\)
is not a prescription for its multiplication: the latter is the
quotient multiplication on \(J_i(A)\). A normalized additive section
means one vanishing at the base point. We give the construction needed
for the divided-square chain and for multiplying its first readout by
arbitrary specified first-layer elements.

\subsection{A moving divisor at a totally ramified point}
We use the single-label theorem
\cite[Theorems 1.1 and 1.2, Corollary 1.3 and Sections 2,3,7]{LLRoots}.
As a module the representing algebra is \(R\) together with a finite
\(2\)-primary augmentation summand. Its special fibre is the full
square-truncated algebra on the normalized section coordinates. For
disjoint fixed finite \'etale support the \(j\)th layer is given by the
\(2^j\)th powers of a normalized basis for the bound obtained by
rounding down each multiplicity divided by \(2^j\), with independent
square-zero variables. For a moving bound there is only a surjection
from this algebra onto the layer. If the special \(H^1\) vanishes,
two bounds with the same special divisor give isomorphic single-label
algebras modulo four, compatibly with the special markings. This
identifies the first layers: their additive groups are the doubles
modulo four, with the action induced by the special algebra.

Here and below, for arbitrary base change one first embeds the sections
for a small bound in a sufficiently large free section space and imposes
the vanishing of the relative principal parts. The difference divisor
is finite flat, so its principal-part rows commute with base change;
one need not, and in general cannot, tensor a kernel with a nonflat
algebra and identify it with the new kernel. If the special \(H^1\) for
the smaller bound vanishes, its two-term free cohomology complex has a
split surjective differential. The small and enlarged section spaces
are then free and commute with arbitrary base change. If only constants
occur for the small bound, the added principal parts identify the
normalized enlarged sections with the added rows. We solve unit rows
in the representing algebra before imposing the remaining equations.
This algebra is finite as an \(R\)-module and local. Its augmentation
ideal is nilpotent, since it is nilpotent modulo two and is killed by a
power of two. Thus a matrix invertible at the augmentation is invertible.

Put
\[
 q=2^{r-1},\qquad L=2q,\qquad M=q+1,\qquad N=2M+4,\qquad
 C:\quad w^M=u^N+u^6+u .
\]
Use \(x=(0,0)\), the base point \(y=\infty\), and the section \(b\)
with \(u=1,\ w\equiv1\bmod2\). For \(s'=1/u\), put
\(h=1+(s')^{N-6}+(s')^{N-1}\). Since \((N,M)=1\), choose
\(1\le c<M\) with \(Nc+1=Ma'\). Over the open set where \(h\) is
invertible the second chart is
\(\xi=w^c/u^{a'},\ \xi^M=s'h^c\).
One recovers \(w\) on the overlap since \((c,M)=1\). These two monic
charts give a finite flat cover of the projective line. On the special
affine chart the derivative of the right-hand side with respect to \(u\)
is one; the infinity chart is smooth at \(s'=0\). Properness and
flatness now give relative smoothness, and Eisenstein at \(u=0\)
gives geometric integrality of both fibres. The pole orders of \(u,w\)
at \(y\) are \(M,N\). At \(x\) choose \(g(u)^M=1+u^5+u^{N-1}\),
\(g(0)=1\). Then
\[
 z=w/g(u),\qquad u=z^M,\qquad w=zg(z^M),\qquad
 \Delta=(u)_0=Mx,\quad T_0=u^{-1},\quad \rho=w/u^2 .
\]
On the special fibre \(\omega=du/w^q\) has no zero or pole on the
affine chart. Thus \(K_C=(\omega)=(qN-M-1)y\), and the genus is
\(g_C=q(N-1)/2\).

Give the main label \(U\) the bound
\begin{equation*}\label{eq:geo-input-12}
 \mathcal D=(\phi)_x+\ell,\qquad
 \phi=u^L-2w^q=u^L\psi,\qquad \psi=1-2\rho^q .
 \tag{R.12}
\end{equation*}
The first summand is only the horizontal divisor cut out in the
completed chart of \(x\). Its order modulo two is \(LM\).
Preparation gives a finite free quotient; the powers of \(w\) generate
it modulo two, hence the affine coordinate ring surjects onto it by
Nakayama's lemma. This finite source is proper, so its immersion in the
separated curve remains closed. The Cartier property is checked after
faithfully flat completion. The divisor already moves modulo four:
\(w^q\bmod2\) has order \(q<LM\).

The normalized basis for \(l\Delta\) is
\begin{equation*}\label{eq:geo-input-13}
 \frac{w^i}{u^j},\qquad 0\le i<M,\quad 1\le j\le l,\quad Ni<Mj .
 \tag{R.13}
\end{equation*}
After multiplication by \(u^l\) the sections are affine polynomials;
use the monic basis and the distinct orders at \(y\). Their pole
orders \(Mj-i\) at \(x\) are also distinct. On the special fibre the
differentials in \(H^0(K_C-L\Delta)\) are \(u^LG\omega\), where \(G\)
has pole order at most \(3q-2\) at \(y\) and no other pole. According as
\(r=2,\,3,\) or \(r\ge4\), the resulting bases of \(G\)'s are
\((1,u),\ (1,u,u^2),\ (1,u,u^2,w)\).

Take a closed point \(\ell\) of degree equal to the basis size, such
that evaluation of the displayed basis is a \(k\)-basis of \(k(\ell)\).
Use the parameter \(\nu=u-\widehat{u(\ell)}\) and write
\(\theta=(u^L/w^q)(\ell)\) on the special fibre. The masks below encode
coefficients in the power basis of the residue field, starting with
the constant coefficient in bit zero; the defining polynomials are
encoded in the same way.
\begin{equation*}\label{eq:geo-input-14}
\begin{array}{c|rrrrrr}
r&\text{polynomial}&u(\ell)&w(\ell)&\theta&\kappa&\lambda\\ \hline
2&7&2&1&2&3&1\\
3&11&2&7&4&1&1\\
4&19&8&3&2&8&1\\
5&19&2&14&12&4&2\\
6&19&8&6&4&5&2\\
7&19&2&9&15&6&2
\end{array}
\tag{R.14}
\end{equation*}
Reduction by the indicated polynomial checks \(w^M=u^N+u^6+u\ne0\)
and the basis condition. Summing the iterated squares gives
\(\operatorname{Tr}(\theta\kappa G(\ell))=[u]G\) and
\(\operatorname{Tr}(\lambda\kappa)=1\), where \([u]G\) denotes the
\(u\)-coordinate in the indicated basis. For \(r\ge4\) the four rows
repeat since exponents of nonzero elements may be taken modulo \(15\)
and \(2^4\equiv1\bmod15\). Lift the closed image \(u(\ell)\) on the base line first and
then lift the chosen \(w\) by Hensel's lemma. The evaluation isomorphism
and duality on the special curve give \(H^1(\bar{\mathcal D})=0\).
Riemann--Roch, with precisely the degree just added, gives
\(H^0(\bar{\mathcal D})=H^0(L\Delta)\). Comparing with
\(L\Delta+\ell\) modulo four identifies the first layer with the full
square-truncated algebra for \eqref{eq:geo-input-13} at \(l=q\).
For every \(1\le i\le r\) the actual layer has the expansion
\begin{equation*}\label{eq:geo-input-15}
 U_i=1+\sum_f a_{i,f}f^{2^i},
 \qquad f\text{ as in \eqref{eq:geo-input-13} with }l=L/2^i .
 \tag{R.15}
\end{equation*}
This is an upper bound on the generating coordinates, not an assertion
of their independence. At the last layer only \(T_0^L\) can occur;
higher layers contain constants only. Consequently \(2^{r+1}N_A=0\).
We now prove that \(a_{r,T_0}\ne0\).

\subsection{Removing excess weight in every slot}
Put \(R'=R/(2^{r+1})\). Temporarily regard \(T_0,\rho\) as independent
variables of weights \(1,2\). Use symbols \(A_g\) for finitely many
monomials \(g=T_0^j\rho^i\), \(j>0,\ i\ge0\). The \(l\)-slot moment of
a polynomial \(P\) over \(R'\) is
\[
 \mathcal M_l(P)=P\!\left(\left(\sum_{\nu'=1}^l
                  g(T_{\nu'},\rho_{\nu'})\right)_g\right);
 \qquad \mathcal M_0(P)=P(0).
\]
We seek \(P\equiv A_{T_0}^L\bmod2\), with \(2dP=0\), such that after
multiplication by \(\psi\) in any specified slot its weight in that slot
is at most \(L\) modulo \(2^r\), with all other slots unrestricted.
Controlling only the first moment would not control the multiples of the
defining equations.

Start with \(P=A_{T_0}^L\), which meets the bound modulo two. For
\(1\le s\le r-1\), put \(h_s=2^{r-s}\). Let \(\mathcal C_0\) consist
of the positive powers of \(T_0\), and put
\[
 \mathcal C_s=\{T_0^j\rho^i:j>0,\ i\ge0,\ i/j\le2^{s-2},
                              \ j=1\ \Longrightarrow\ i=0\}.
\]
These nested sets are closed under multiplication. Suppose the symbols
used have roots in \(\mathcal C_{s-1}\) and all moments meet the bound
modulo \(2^s\). After multiplying in the first slot by \(\psi\),
every term of weight exceeding \(L\) there modulo \(2^{s+1}\) is, in
each nonconstant slot, an \(h_s\)th power of a monomial of
\(\mathcal C_s\). Indeed, substituting sums of independent symbols
preserves \(2dP=0\). For a coefficient of valuation at most \(s\),
each exponent is divisible by \(h_s\); at valuation at most \(s-1\)
it is divisible by \(2h_s\). This proves the assertion for unmodified
terms. In the term multiplied by \(-2\rho^q\), an initially constant
first slot has weight precisely \(L\). Otherwise the old slot is
\((T_0^j\rho^i)^{2h_s}\), and the new \(h_s\)th root has exponent pair
\begin{equation*}\label{eq:geo-input-16}
 (2j,\,2i+2^{s-1}).
 \tag{R.16}
\end{equation*}
For \(j=1\) one had \(i=0\) and the new ratio is \(2^{s-2}\).
For \(j\ge2\) it is at most
\(2^{s-3}+2^{s-2}/j\le2^{s-2}\), taking the old ratio as zero at
the first step. The new first exponent is at least two.

Choose \(D_*\ge(r+1)L\) which also bounds the weight in a single slot
of every current moment. This is independent of the number of slots,
since \(P\) is a polynomial. Let \(\mathcal B\) be the \(R'\)-algebra
on \(x_b\), for all monomials \(b\) of weight \(0<\mathrm{wt}(b)\le D_*\)
(including pure powers of \(\rho\)), modulo all coefficients of
\[
 Z^2=1,\qquad Z=1+\sum_{0<\mathrm{wt}(b)\le D_*}x_b b.
\]
Define \(\Lambda(x_{b_1}\cdots x_{b_l})\) by extracting the coefficient
of \(b_\nu\) in slot \(\nu\) of \(\mathcal M_l(P)\), simultaneously in
all slots. Symmetry and deletion of slots set to zero make this
consistent. An even change in any input does not alter \(P\), by
\(2dP=0\) and
\[
 \frac{2^t\binom at}{2a}=
 \frac{2^{t-1}}t\binom{a-1}{t-1}\in\mathbb Z_2
 \qquad(a\ge t\ge1).
\]
Thus identifying two slots deletes them. Extracting arbitrary
coefficients in the remaining slots shows that every monomial multiple
of every coefficient of \(Z^2-1\) is killed: \(\Lambda\) is indeed an
\(R'\)-linear functional on \(\mathcal B\).

Write \(y_b=[b](\psi Z)\) and let \(I\) be generated by the \(y_b\)
with \(L<\mathrm{wt}(b)\le D_*\). All higher \(y_b\)'s also belong to
\(I\): modulo \(I\), recursion by weight gives \(Z\) as the truncation
of \(\psi^{-1}(\psi Z)_{\le L}\) through \(D_*\); the full product
already has weight at most \((r+1)L\) since
\(\psi^{-1}=\sum_{n=0}^r2^n\rho^{nq}\).
The \(b^2\) coefficient of \((\psi Z)^2=\psi^2\) gives
\(y_b^2\in2I\) for an excessive \(b\), since at least one factor
in every cross term is excessive. Likewise \(x_b^2\in2\mathcal B\)
for every available \(b\). The special algebra is exactly square-truncated
on the \(x_b\)'s and \(\bar y_b=\bar x_b\).

The induction hypothesis gives \(\Lambda(I)\subset2^sR'\).
On a squarefree monomial having an excessive index \(b\), replace
\(x_b\) by \(y_b\) and take the value of \(\Lambda/2^s\) modulo two.
Choosing another excessive factor changes the argument by an element
of \(2I\). Repeated indices give zero, by \(x_b^2\in2\mathcal B\)
and \(y_bx_b\in2I\) for excessive \(b\) (use \(y_b^2\in2I\) and
\(x_b-y_b\in2\mathcal B\)). Set the value to zero on squarefree
monomials having no excess. This defines a special-fibre functional
\(\lambda_s\) with
\[
 \lambda_s(\bar z')=\Lambda(z')/2^s\bmod2\qquad(z'\in I).
\]
Replacing \(x_b\) by \(y_b\) means first multiplying by \(\psi\) in
that slot. By \eqref{eq:geo-input-16}, every index in a squarefree
monomial with nonzero value is \(g^{h_s}\) for \(g\in\mathcal C_s\).

To realize this functional in all arities at once, for distinct roots
\(g_1,\ldots,g_e\) form the sum of assignments of these roots, once
each, to distinct slots. The product \(\prod_i A_{g_i}\) gives all
assignments. Subtract the contributions associated to the nondiscrete
partitions of the indices according to coincident slots. The product
within each block is still in \(\mathcal C_s\); if two block-products
coincide, swapping the blocks cancels the injective sum in
characteristic two. Otherwise use induction on the number of blocks to
subtract the shorter injective sums. The polynomial obtained works in
every arity. Summing these polynomials for the squarefree dual
coefficients specified by \(\lambda_s\) gives \(Q_s\).
The moments of \(Q_s^{h_s}\) are precisely those of \(\lambda_s\);
this is an identity slot by slot, with no unaccounted tail above
\(D_*\). Make the correction
\begin{equation*}\label{eq:geo-input-17}
 P\ \longleftarrow\ P+2^s\widetilde Q_s^{\,h_s}
 \tag{R.17}
\end{equation*}
using any integral lift. After division of the correction by \(2^s\)
only its moments modulo two matter, where \(\psi=1\). They cancel
every excessive term in the specified slot, with any other slots.
Moreover \(2\cdot2^sh_s=2^{r+1}\), so \(2dP=0\) is preserved.
This completes the induction.

\paragraph{Passage to the curve and the last bit.}
The final roots have \(i/j\le q/4\). The function \(T_0^j\rho^i\)
therefore vanishes at \(y\) to order \(Mj-4i\ge j>0\), and its only
possible pole is at \(x\), of order
\(Mj+(2M-1)i\le M(j+2i)\). No regularity at \(y\) of \(\rho\) by
itself is being assumed. Substitute the actual functions in each moment.
Choose a bound \(E\ge\mathcal D\) by enlarging the parts at \(x,\ell\)
so that all products in any one slot are bounded to precision
\(2^{r+1}\). Expand in the basis consisting of \(1\) and normalized
sections; coefficient extraction in different slots gives a functional
on the single-label ring \(A_E\) with values in \(R'\).
The base point deletes a slot, and the even-period identity for two
merged slots imposes the square-one equations and all their multiples.
At \(x\) the post-\(\psi\) weight bound says precisely enough to
ensure regularity after multiplication by \(\phi\), since multiplication
by \(u^L\) clears poles of order at most \(LM\). Elsewhere the original
functions meet the bound. Thus modulo \(2^r\) the actual
\(\mathcal D\) bound holds in each slot. Extracting arbitrary basis
coefficients in the other slots kills not merely the out-of-bound rows
but all their multiples.

Split a normalized basis for \(E\) into one for \(\mathcal D\) and a
complement \(h_i\), and write \(z'_i\) for the complementary
coordinates. They generate the ideal \(I_E\) cutting out the smaller
bound. Since the relevant special \(H^1\)'s vanish, the section
quotients for these two bounds and their doubles are free.
The \(h_i^2\) are independent in
\(H^0(2\bar E)/H^0(2\bar{\mathcal D})\): in characteristic two a
relation would, on taking the square root and inspecting its poles,
place a nonzero complementary combination in the smaller space.
One can consequently choose split integral rows annihilating all
smaller doubled sections and extracting each \(h_i^2\) separately.
In the square-one equation, all remaining terms involve both a
factor of two and a complementary coordinate. It follows that
\begin{equation*}\label{eq:geo-input-18}
 (z'_i)^2\in2I_E,\qquad I_E\cap2A_E=2I_E .
 \tag{R.18}
\end{equation*}
For the second assertion, monomials containing a complementary
coordinate and a repetition are in \(2I_E\), while the remaining
squarefree monomials are independent modulo two. Our functional on
\(I_E\) is already divisible by \(2^r\); divide by \(2^r\) and reduce
modulo two. By \eqref{eq:geo-input-18} the result extends linearly to
the whole special algebra. Subtracting \(2^r\) times this extension
annihilates \(I_E\) at precision \(2^{r+1}\); the first moment modulo two
remains \(T_0^L\). A functional from a finite \(R\)-module to \(R'\)
kills its \(2^r\)-torsion after reduction modulo two. Thus the resulting
functional factors modulo two through \(J_r(A)\), and
\eqref{eq:geo-input-15} shows it takes value one on \(a_{r,T_0}\).
We have proved \(d=a_{r,T_0}\ne0\) and \(J_r(A)=k\langle d\rangle\).

\subsection{Reading a divided-square chain at one simple pole}
Over the unramified extension corresponding to \(\ell\), write
\(U=c_\ell/\nu+U_0+\cdots\). Since the special bound adds no section,
\(c_\ell\) is an even augmentation element. Differentiating \(U^2=1\)
on the curve and multiplying by \(U\) gives \(2\,dU=0\), whence
\(2c_\ell=0\). Use \(2A/4A=J_1(A)\) additively and denote its class
by \([c_\ell/2]_1\).

On the complement of \(x,\ell\) write \(U=G_0+2K_0\bmod4\), lifting
\(U\bmod2\) by the fixed \(L\Delta\)-basis for \(G_0\). The coefficients
of \(K_0\) take values in \(J_1(A)\); this uses only flatness of the
open curve's coordinate algebra. At \(x\), multiplication by \(\psi\)
shows that \(K_0-\rho^qU_1\) has pole order at most \(LM\).
Apply the residue theorem to \(K_0u^LG\omega\) with \(G\) as in
\eqref{eq:geo-input-14}. Its residue at \(x\) may be computed from
\(U_1G\,du\), since \(\rho^qu^L\omega=du\).
In \eqref{eq:geo-input-13} every first-layer root has \(w\)-exponent
\(i<Mq/N<q/2\). After squaring and multiplying by \(G\) this exponent
is still less than \(M\). A strictly positive exponent has a nontrivial
character under \(w\mapsto\zeta w,\ \zeta^M=1\), after extending the
field. The residue at the fixed point \(x\) is invariant and hence
zero for such terms. For rational terms \(u=z^M\) contributes the
factor \(M=1\) in \(k\); only \(T_0^2\) times \(u\) contributes.
Writing \(a_0=a_{1,T_0}\), we obtain
\[
 \operatorname{Tr}\!\left(\theta G(\ell)[c_\ell/2]_1\right)
      =a_0[u]G,\qquad [c_\ell/2]_1=\kappa a_0 .
\]
Here the second equality follows because evaluation of the \(G\)'s is a
basis and the trace pairing is nondegenerate. With any integral lift
\(\widetilde\lambda\) of \(\lambda\), use the unramified trace to put
\begin{equation*}\label{eq:geo-input-19}
 S=\operatorname{Tr}\!\left(\widetilde\lambda(-c_\ell/U_0)\right)=2X_1,
 \qquad [X_1]_1=a_0\operatorname{Tr}\!\left(\lambda\kappa U_1(\ell)\right).
 \tag{R.19}
\end{equation*}
The augmentation of \(U_0\) is one; its inverse in the first layer is
itself. The trace factor on the right has augmentation one.
Moreover \(4X_1=0\).

Every augmentation square is even, so there is an operation on
augmentation classes
\[
 \Theta_i([Z]_i)=[Z^2/2]_{i+1}.
\]
Changing a lift by an even element changes its square by a multiple
of four. Changing it by an element killed by \(2^i\) changes its square
by another such element; any half of that difference is killed by
\(2^{i+1}\). The ambiguity in division by two is itself killed by two.
This proves well-definedness. Multiplying the input by a unit of
augmentation one does not affect the output since that unit squares
to one modulo two. The cross term from addition is the product of
the two transition images; the divided square of a product of
augmentation elements is zero in the target layer. Hence the operation
induces a linear map on augmentation cotangent spaces.

At precision \(2^{r+1}\) write \(U=\sum_j x_jz^j\).
There are finitely many negative powers since \(\psi^{-1}\) is a finite
sum at this precision. Coefficients of augmentation zero may be read
integrally since \(2^{r+1}N_A=0\). The coefficient \(x_{-M2^i}\)
has class \(a_{i,T_0}\) in layer \(i\): a root in
\eqref{eq:geo-input-15} with a positive \(w\)-exponent \(l<M\) has,
after raising to \(2^i\), all its exponents congruent to
\(2^il\not\equiv0\bmod M\). The \(z^{-M2^{i+1}}\) row of \(U^2=1\) is
\begin{equation*}\label{eq:geo-input-20}
 x_{-M2^i}^{\,2}=-2\!\!\sum_{\substack{j<k'\\j+k'=-M2^{i+1}}}x_jx_{k'}
 \qquad(1\le i<r).
 \tag{R.20}
\end{equation*}
Both sides are augmentation elements, so this is also an integral
identity. Read its right side after division by two in layer \(i+1\).
There the two roots' \(w\)-exponents have sum less than \(M\);
the congruence condition forces both to be zero. Among rational terms
the only ordered pair \(j<k'\) is \((-M2^{i+1},0)\).
Consequently \(\Theta_i(a_{i,T_0})=a_{i+1,T_0}\).
Starting at \eqref{eq:geo-input-19}, successively take
\(X_i^2=2X_{i+1}\); \(2^{i+1}X_i=0\) implies
\(2^{i+2}X_{i+1}=0\). The unit factor in the first step has no effect
on the output, and thereafter \([X_i]_i=a_{i,T_0}\). The top class
\(d\) is nonzero in the cotangent space, hence all the preceding
cotangent classes are nonzero. Each \([X_i]_i\) dies in layer \(i+1\).
In any nontrivial linear relation between \([X_i]_1\) in the first
cotangent space, transition to the layer of the largest index with
nonzero coefficient gives a contradiction. This gives the claimed
marked divided-square chain.

\subsection{One cover supplying all principal-part inverses}
Construct a single curve \(X\) for every \(e\in\{1,\ldots,LM+1\}\).
On it we require effective horizontal divisors \(F_e\), away from the
specified branches, such that both
\begin{equation*}\label{eq:geo-input-21}
 F_e+ex_+,\qquad F_e+(e-1)x_++b_+
 \tag{R.21}
\end{equation*}
have degree \(g_X\) and have only constant sections on the special
fibre. Here \(x_+,b_+\) are chosen branches of split fibres, and
\(F_1\) must give the trace weight in \eqref{eq:geo-input-19}.

Work first on \(C_k\), identifying \(V=H^0(K_C)\) with rational
functions by means of \(\omega\). Successively choose a closed point
\(P_e\) of large degree and a function \(p_e\) such that
\[
 L_e=\operatorname{div}(p_e)+P_e+(e-1)x-K_C
\]
is reduced and effective. Require all supports \(P_e,L_e\) to be
mutually disjoint and to avoid \(x,b,y,\ell\);
take \(\deg P_e>4g_C-4\). The pole at \(P_e\) must be simple,
\(p_e(b)=1\), and \(p_1(\ell)=(\omega/d\nu)(\ell)/\lambda\).

Here are details of the simultaneous conditions over the finite field.
The finite surjection onto the projective line supplies closed points
of arbitrarily large degree. Set \(D'=P_e+(e-1)x-K_C\),
\(d'=\deg D'\). Prescribe nonzero fibre values of its line bundle on
the already specified finite set, including the required value at
\(\ell\); also prescribe nonzero values at the remaining points of
degree at most a fixed \(B_0\). Let \(c_0\) be the total degree of the
conditions, independent of the subsequently chosen large \(P_e\).
For \(d'\) sufficiently large the restriction is surjective by
Riemann--Roch. Choose uniformly in the affine space of sections with
these values. At an unprescribed point \(P\) of degree \(a'>B_0\), if
\(d'-c_0-2a'>2g_C-2\) the probability of a double zero is
\(2^{-2a'}\). There are at most \(M(2^{a'}+1)\) points of degree
\(a'\), so \(B_0\) can first be chosen to make their total contribution
less than \(1/4\). For the other possible degrees \(2a'\le d'\) one has
\(2a'\ge d'-c_0-2g_C+2\). Using
\(h^0(D'-2P)\le d'-2a'+1\) bounds the probability for a given point
by \(2^{-2a'+c_0+g_C}\); summing over these remaining degrees tends
to zero as \(d'\to\infty\). Vanishing in the fibre at \(P_e\) also has
probability tending to zero because \(h^0(D'-P_e)\) stays fixed.
This produces the required reduced divisor and actual simple pole.
Adding the old supports to the avoidance set at each step gives all
the choices.

There is a functional \(\Lambda_0:H^0(2K_C)\to k\) for which
\((v,v')\mapsto\Lambda_0(vv')\) is nondegenerate on \(V\).
Choose a basis \(v_1,\ldots,v_{g_C}\) in order of strictly increasing
pole orders at the rational point \(y\). Among the products of the
first \(i\) basis functions, \(v_i^2\) uniquely has largest order.
Extend the functional already defined to the other products; then
choose its value at \(v_i^2\) to make the \(i\)th leading principal
minor one. Its coefficient is the preceding minor, starting with the
empty determinant one. Since \(\deg P_e>\deg(2K_C)\),
\(h'\mapsto\operatorname{res}_{P_e}(p_eh'\omega)\) is injective on
\(H^0(2K_C)\). By the finite-field trace pairing choose
\(v_e^*\in k(P_e)\) such that
\begin{equation*}\label{eq:geo-input-22}
 \Lambda_0(h')=\operatorname{Tr}_{k(P_e)/k}
       \!\left(v_e^*\operatorname{res}_{P_e}(p_eh'\omega)\right).
 \tag{R.22}
\end{equation*}

Let \(\mathcal B_0\) be the union of all the \(L_e\)'s and one further
closed point of sufficiently high degree disjoint from the specified
points and all \(P_e\). Choose a function \(f_*\) with simple poles
at precisely the points of \(\mathcal B_0\), satisfying
\[
 \operatorname{ord}_x(f_*)\ge LM+2,\qquad
 f_*(b)=f_*(y)=f_*(\ell)=0,\qquad f_*(P_e)=(v_e^*)^2+v_e^* .
\]
Indeed prescribe nonzero principal parts at the \(L_e\)'s and all the
stated finite data; then allow a simple pole at the additional point.
For large degree the restriction map is surjective by Riemann--Roch,
whereas the subspace of sections not using the last pole has bounded
dimension. Increase that degree so \(\deg\mathcal B_0>\deg\mathcal D\)
and \(H^1(\mathcal B_0)=0\). Lift the support to unramified horizontal
points, and lift \(f_*\) to an integral section \(\widehat f_*\).
Form the cover \(\pi:X\to C\) defined by
\[
 z'^2+z'=\widehat f_* .
\]
At a pole with parameter \(v\), take \(\zeta=vz'\); its equation is
\(\zeta^2+v\zeta=v^2\widehat f_*\). The right side has a simple zero
at \(v=0\), giving smoothness there and a horizontal ramification point
\((v,\zeta)=(0,0)\). Elsewhere on the special fibre smoothness follows
from the derivative one. Local Eisenstein at a simple pole, together
with properness and flatness, gives relative smoothness and geometrically
integral fibres. For \(D\le\mathcal B_0\) let \(R_D\) denote the sum
of the ramification points over \(D\), each with coefficient one.
The two local descriptions give
\[
 \pi_*\mathcal O_X=\mathcal O_C\oplus\mathcal O_C(-\mathcal B_0),
 \qquad g_X=2g_C-1+\deg\mathcal B_0 .
\]
For each basic bound \(\mathcal D\) or \(2^h\Delta\) (\(1\le h\le r\)),
twisting the second summand by the bound gives negative special
degree. The degree-zero differential in a free cohomology complex
is therefore injective modulo two, hence split injective over \(R\).
There are no such sections after any base change. Thus every basic
function on the pullback is uniquely a pullback, and faithful flatness
reflects the square-one equation. Either lifted branch over \(y\) may
be used as base point; the basic algebras and their markings are
unchanged.

At \(x,b\) the special branch with \(z'=0\) is forbidden poles; denote
the other branch by \(x_+,b_+\). At \(P_e\) the forbidden branch is
\(z'=v_e^*\) and the other is \(P_e^+\). Choose either branch
\(\ell_+\) at \(\ell\). All these split branches lift by Hensel's lemma.
Set \(F_e=P_e^++R_{\mathcal B_0-L_e}\). Since
\(\deg L_e=\deg P_e+e-1-(2g_C-2)\), both divisors in
\eqref{eq:geo-input-21} have degree \(g_X\).

On the special fibre write a section of either low bound as \(A'+z'B'\).
On unramified fibres the sum across the branches is \(B'\), whose pole
order is at most the larger permitted order. At a ramified point where
no pole is allowed, the basis \(1,\zeta\) forces \(B'\) to vanish.
Where a simple pole is allowed, pullbacks from the base have even
order while \(z'\) has a simple pole, so both \(A'\) and \(B'\) must
be regular. In the respective two cases this gives
\[
 \begin{aligned}
 B'&\in H^0(P_e+ex-L_e)=p_eH^0(K_C+x),\\
 B'&\in H^0(P_e+(e-1)x+b-L_e)=p_eH^0(K_C+b).
 \end{aligned}
\]
Both spaces equal \(p_eV\): a differential with at most one simple
pole at a rational point must be regular by the residue theorem.
Write \(B'=p_ev_0\). On the forbidden branches at \(x,b\) the product
\(z'B'\) is regular; at \(x\) use the zero of order at least \(LM+2\)
of \(z'\) on that branch. Thus the only possible pole of \(A'\) is a
simple one at \(P_e\), with principal part \(-v_e^*\) times that of
\(B'\). Taking residues of \(A'v'\omega\) for every \(v'\in V\) and
applying \eqref{eq:geo-input-22} gives \(\Lambda_0(v_0v')=0\).
Nondegeneracy gives \(B'=0\), and \(A'\) is constant. Riemann--Roch
gives vanishing special \(H^1\) for both genus-degree bounds in
\eqref{eq:geo-input-21}.

\paragraph{The initial readout.}
For the enlarged bound \(F_e+ex_++b_+\) there is a unique normalized
\(G_e\) whose \(w^{-e}\) coefficient at \(x_+\) is one. Its simple
pole coefficient at \(b_+\), in the parameter \(u-1\), is a unit.
These assertions use respectively the second and the first low bound
in \eqref{eq:geo-input-21}. For the current ring \(B'\) put
\(\mathfrak s=2B'\cap B'[2]\); then \(\mathfrak s^2=0\).
For a label whose increment has coefficients in \(\mathfrak s\) and
at most a simple pole at \(b_+\), the coefficient of this pole is its
\emph{readout}. Multiplication of such labels adds their readouts.

Introduce a label \(Y'\) of bound \(F_1+b_++\ell_+\), imposing
regularity of \(UY'\) at \(\ell_+\); elsewhere take the sum of the
bounds. The free coordinates of \(Y'-1\) are the simple principal
part \(p\) at \(\ell_+\); its regular constant coefficient there is a
linear function \(\Gamma(p)\). The simple-pole row is
\(c_\ell+U_0p+c_\ell\Gamma(p)=0\); its matrix at the augmentation
is the identity. Its unique solution is \(p=-c_\ell/U_0\):
all components of \(p,c_\ell\) are in \(\mathfrak s\), so the quadratic
pole row and the square-one equation also hold.

For the readout we need only the principal-part inverse modulo two.
On the special fibre write the inverse section for arbitrary \(p\) as
\(A'+z'B'\); as above \(B'=p_1v_0\), now with
\(v_0\in H^0(K_C+b+\ell)\). Summing across the two branches at \(b,\ell\)
shows that the simple-pole coefficients of \(B'\) there are respectively
the output and the input \(p\). The residue of \(v_0\omega\) at \(b\)
equals the output, since \((\omega/du)(b)=p_1(b)=1\); the residue
at \(\ell\) is \(\lambda p\) by the prescribed value of \(p_1(\ell)\).
The residue theorem in characteristic two gives output
\(\operatorname{Tr}(\lambda p)\). Since the integral inputs are killed by
two, the integral readout is precisely \(S\) in \eqref{eq:geo-input-19}.

\subsection{Multiplication words realizing first-layer multipliers}
For a length-\(h\) basic label take the pullback of \(2^h\Delta\).
At \(l=1\) the only normalized basis element in
\eqref{eq:geo-input-13} is \(T_0\). Thus the fixed-support single-label
theorem supplies its indicated top coordinate and earlier layers.
Arbitrarily many independent copies may be used without changing \(X\).

Suppose \(\sigma\) is an available readout. Multiply its label by a new
label of bound \(F_e+ex_++b_+\) and require the product to be regular at
\(b_+\). The simple-pole row has a unit coefficient; its unique solution
is \(K_e=1+\sigma G_e\), since the readout of \(G_e\) reduces to one
at the rational \(b_+\) and \(2\mathfrak s=\mathfrak s^2=0\).
The double-pole row and square-one equation hold as well. Every local
bound restriction below uses the sum bound away from the indicated
point.

Take \(Y=U\) or an independent basic label. At \(x_+\) its special
bound has degree \(D=LM\) or \(2^hM\), respectively.
Write \(P_Y=Y|_{J_1}-1\). Its coordinates multiply the squares of
the basis functions in \eqref{eq:geo-input-13}; their distinct pole
orders are in \(\{1,\ldots,D\}\). Let \(s_1\) be the size of
\eqref{eq:geo-input-13} for \(l=q\), an upper bound on the number of
first-layer variables for every such label. For a desired pole order
\(l'\), put
\[
 e=D+1-l',\qquad d_*=D+1,\qquad H_*=e+s_1D.
\]
In particular \(1\le e<d_*\le LM+1\).
Introduce a label \(Y''\) with bound \(F_{d_*}+H_*x_++b_+\), and
require \(K_eYY''\) to meet the \emph{actual} local bound of \(Y\) at
\(x_+\). By \eqref{eq:geo-input-21} the free coordinates of \(Y''-1\)
are the principal-part rows \(d_*,\ldots,H_*\). The \(i\)th inverse
basis function has pole order at most \(i\); the first is \(G_{d_*}\).

When \(Y=U\), take the rows above order \(D\) in \(K_e(\psi Y)Y''\).
Indeed \(\phi Y\) is regular and \(u^L\) is \(w^D\) times a unit:
these are the rows for the true denominator. For a fixed label use the
same rows of \(K_eYY''\). The matrix of the selected rows
\(d_*,\ldots,H_*\) in the unknown coordinates is the identity modulo the
maximal ideal. Let \(\mathcal L_*\) extract these rows and invert their
special principal-part map to recover a normalized section. Compute
first in the first layer of the chosen label:
\begin{equation*}\label{eq:geo-input-23}
 \begin{aligned}
 \mathcal A_Y(f)&=\mathcal L_*(P_Yf),&
 R_e&=\sum_{i=1}^{s_1}\mathcal A_Y^{\,i}(\bar G_e),&
 m_e&=[(u-1)^{-1}]_{b_+}R_e .
 \end{aligned}
 \tag{R.23}
\end{equation*}
The unique solution is \(Y''-1=\sigma R_e\): the first-layer action
here is its action on \(\mathfrak s\), and one lifts sections by the
integral principal-part inverse. Indeed terms without \(\sigma\)
already meet the bound. In terms with \(\sigma\) only the first layer
acts, so the even correction in \(\psi\) disappears. Since
\(\mathcal L_*(\bar G_e)=0\) and \(\mathcal A_Y^{s_1+1}=0\), we have
\[
 R_e=\mathcal L_*(P_Y\bar G_e+P_YR_e).
\]
This cancels the selected rows. Each multiplication by \(P_Y\)
increases pole order by at most \(D\), and the principal-part inverse
does not increase the maximal order. Including the last multiplication
by \(Y\), every nonzero term has augmentation degree at most \(s_1\):
a product of more than \(s_1\) variables contains a square. Its pole
order is therefore at most \(e+s_1D=H_*\). This kills \emph{all}
unselected higher rows as well. The increment is in \(\mathfrak s\),
so \(Y''\) satisfies the square-one equation.

Its readout is \(\sigma m_e\). In the linear part of the multiplier, a
coordinate of pole order less than \(l'\) cannot reach order \(D+1\).
One of order exactly \(l'\) reaches precisely that row, with leading
coefficient one; the corresponding inverse \(G_{d_*}\) has unit
readout. Ordering the distinct pole orders thus gives a unitriangular
matrix on cotangent spaces. The \(m_e\)'s generate the whole first
layer, by nilpotence of its augmentation ideal. We may apply the
construction repeatedly to the same label, as \(\sigma\) was never
cancelled, or successively to different labels. Reusing the input
readout for each monomial and adding by multiplication of labels gives
\(S\) times any prescribed element of \(J_1(T)\), where \(T\) is the
tensor product of the basic coefficient algebras in use. In particular
\(D_j=S X_1\cdots X_{j-1}\) is readable, as is \(Sf\) for each of the
required binary directions with \(f\in N_T\). No additional binding
of a short label has been imposed.

\end{document}